\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{tikz}
\usepackage[hidelinks,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={When does state feedback improve the rate of a linear switched system?},
 pdfauthor={Haibo Lu},
 pdfsubject={Stabilizability radius, lower spectral radius and decidability}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Exp}{\mathbb E}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\bal}{\mathcal P}
\newcommand{\bbone}{\mathbf 1}
\newcommand{\Tot}{\mathrm{Tot}}
\title[When does state feedback improve the rate?]
{When does state feedback improve the rate of a linear switched system?}
\author[Haibo Lu]{Haibo Lu}
\thanks{Shanghai Institute of Technology, Shanghai, China.}
\date{24 December 2026}
\begin{document}
\begin{abstract}
For a finite family of real matrices, let \(L\) be the infimum
of the exponential rates attainable by a single switching signal
for all initial states. Allowing the signal to depend on the initial state
gives the feedback rate \(F\). Jungers and Mason asked when
\(F=L\). We prove that equality holds precisely when there is a unit
vector whose image has norm at least \(L^n\) under every product
of length \(n\), for all \(n\ge1\). No algorithm decides equality, even
for two integer matrices of fixed order with \(F=1\) and just
one varying entry. For \(m\ge2\) modes in any dimension at least
two, the possible ratios \(L/F\) with \(L>0\) form exactly
\([1,m)\). For planar modes \(e^{tc_i}B_i\) with \(|\det B_i|=1\)
and fixed real \(c_i\), the set of \(t\ge0\) for which \(F<L\)
is empty or of the form \([0,t_*)\), possibly unbounded.
\end{abstract}
\maketitle

\section{Introduction}

Does observing the state allow a controller to stabilize a switched
system faster? Consider
\[
             x_{n+1}=A_{i_n}x_n,\qquad
       \A=\{A_0,\ldots,A_{m-1}\}\subset\R^{d\times d}.
\]
The controller chooses one matrix at each step. A signal fixed in
advance must work on an entire basis at once. A controller that sees
the state can use a different product for each direction. For a
planar pair with different rates see \cite[Example~1]{JM}.
Earlier work treats feedback through the choice of sampling
intervals \cite{Stanford}. Stanford and Urbano \cite{SU} study
pointwise and uniform convergence of matrix sets. Cohen, Rodman
and Stanford \cite{CRS} treat in particular triangular families
and pairs of planar matrices.

For a word \(w=i_0\cdots i_{n-1}\), put
\(A_w=A_{i_{n-1}}\cdots A_{i_0}\), \(|w|=n\). The lower spectral
radius, or joint spectral subradius, is
\begin{equation}\label{eq:open}
              L=\check\rho(\A)
                =\lim_{n\to\infty}\min_{|w|=n}\|A_w\|^{1/n}.
\end{equation}
It is the infimum of the exponential rates attainable by a single
signal for all initial states. By submultiplicativity, the limit
is an infimum. By repeating a finite word we can attain any rate
above its norm root. Conversely, bounds on a basis give a bound
in operator norm. The stabilizability
radius of Jungers and Mason \cite[Definition~2]{JM} is
\begin{equation}\label{eq:feed}
 F=\widetilde\rho(\A)=\sup_{x_0\ne0}\inf\bigl\{r>0\mid
       \exists\,(i_n)_{n\ge0},\ C>0,\quad
       \|x_n\|\le C r^n\|x_0\|\ \ \forall n\ge0\bigr\}.
\end{equation}
Here both the signal and \(C\) may depend on \(x_0\).
A signal that works for all initial states is admissible for
each of them, so \(F\le L\). In Section~\ref{sec:criterion} we show
that stationary feedback attains every rate strictly above \(F\)
with a uniform constant. Such a feedback law chooses the next mode
from the current state alone.

\subsection{Equality and decidability}

Jungers and Mason \cite[Section~7, Open Question~1]{JM} asked for
an algorithm or a characterization deciding whether \(F=L\).
Their Proposition~7 proves undecidability of testing \(F<1\).
Here the threshold \(L\) itself depends on the same family.
We give a characterization for real matrices and determine the
complexity of the decision problem for entries given as exact
fractions. A property of a finite input \(z\) is in \(\Pi^0_2\)
if it has the form \(\forall i\in\N\,\exists j\in\N\,R(z,i,j)\)
with \(R\) decidable. The complementary class is \(\Sigma^0_2\).
For completeness statements we use computable many-one
reductions. A reduction from \(P\)
to \(Q\) is a total computable map \(f\) such that
\(P(z)\iff Q(f(z))\). A problem is complete for a class if
it belongs to the class and every problem in the class reduces to it.

\begin{mainthm}\label{thm:decision}
For every finite real family and any norm, \(F=L\) if and only if
there is a unit vector \(x\) such that
\begin{equation}\label{eq:witness}
                      \|A_w x\|\ge L^{|w|}
                   \qquad\text{for every nonempty word }w.
\end{equation}
For rational input, equality is \(\Pi^0_2\)-complete and strict
improvement \(F<L\) is \(\Sigma^0_2\)-complete. The same classifications
hold for integer matrices with \(F=1\), both in dimension five with
a fixed number of modes and for two modes in a fixed dimension.
In each restriction all entries except a single integer in one
matrix can be fixed.
\end{mainthm}

Thus no algorithm decides equality in general. The difficulty
lies in testing the endpoint \(L\). For \(r>0\),
Lemma~\ref{lem:cover} gives
\[
 F<r\quad\Longleftrightarrow\quad
 \exists\,W\text{ finite}\quad\forall x\text{ with }\|x\|=1\quad
 \exists\,w\in W\quad \|A_wx\|<r^{|w|},
\]
where \(W\) consists of nonempty words.
At \(r=L>0\), a direction missed by all words gives
\eqref{eq:witness}. Given rational matrices and an algorithm
approximating \(L\) to arbitrary precision, we can search for
such a cover at a rational \(0<r<L\) (Section~\ref{sec:complexity}).
Even with \(F=1\) fixed, however, equality can encode whether
a program halts on every input.

Given a program index \(e\), a machine accepts a choice of \(n\)
if the program halts on its first \(n\) inputs. We encode each
accepting history by a word of length at least \(n\) over pairs
of strings. Acceptance corresponds to equality of the two
concatenations with prescribed boundary strings. Appending the
same return letter to each such word gives products of spectral
radius \(2\). If the lengths of the accepting words are bounded,
an estimate on two diagonal entries gives \(L>1\). To vary only one entry we
encode \(e\) by replacing an initial string. We prove that the
replacement occurs exactly once whenever the two encoded strings
are equal.

\subsection{The size of the advantage}

Dettmann, Jungers and Mason \cite[Theorems~2--3]{DJM} obtained
bounds on \(F\) for invertible modes using determinants and singular
values. Dettmann and Zhang \cite[Theorem~2.6]{DZ} proved
\(L/m\le F\le L\) for arbitrary matrices. For \(L>0\) we call
\(L/F\) the feedback advantage.

\begin{mainthm}\label{thm:range}
For \(m,d\ge2\) the possible feedback advantages of real families
are exactly \([1,m)\). Every value occurs for invertible upper
triangular matrices with \(L=1\), and rational matrices with \(L=1\)
give a dense subset. For \(d=2\) and \(|\det A_i|=1\) the supremum
is \(\sqrt m\). If \(m=1\) or \(d=1\) the only advantage is one.

There is an absolute dimension \(D\) such that for all \(d\ge D\)
and \(m\ge2\), on rational inputs with \(L=1\), the least uniform
absolute error of a rational-valued algorithm estimating \(L/F\) is
\((m-1)/2\). The constant \((m+1)/2\) attains this error.
\end{mainthm}

To prove \(L/F<m\) for \(m\ge2\), scale to \(L=1\). If \(F<1\),
the length-\(n\) products together can send every point of the
unit ball into a ball of exponentially small radius. How much of
the unit ball can any one product send there? We can append a
word contracting its leading output direction. The norm of the
concatenation is at least one, which gives a lower bound on the
second singular value of the original product. Keeping both
singular values in the volume estimate excludes the endpoint \(m\).

To approach \(m\), we use upper triangular matrices acting on
the direction coordinate \(t=x/y\) by affine maps. For each
\(\delta>0\) we can choose the maps so that for arbitrarily large
\(n\) at least \(m^{(1-\delta)n}\) words of length \(n\) have
linear coefficient \(m^n\). We can choose these words with
preimages of zero separated by at least \(c\,m^{-n}\), where
\(c>0\) is independent of \(n\) (Lemma~\ref{lem:X}).
We use the translation terms of shorter words to compensate for
gaps between these preimages. This
allows the controller to keep \(t\) bounded while shrinking \(y\).

To prove the error bound when \(L=1\) is given, we add a block
that admits a zero product exactly
when a specified program halts. Otherwise all products on this
block send a fixed vector to nonzero integer vectors. After a
zero product on this block, the plane keeps \(L=1\) while a scalar coordinate
fixes \(F\) at a prescribed rational \(c\in(1/m,1)\).
When both rates lie in a given interval with positive rational
endpoints, we also study the promise \(F=L\) or \(L\ge\gamma F\)
for a given rational \(1<\gamma<m\).
If an algorithm initially guesses equality, how many times must
it be prepared to change its answer before it converges?
Theorem~\ref{thm:changes} gives the exact worst-case number.

\subsection{The effect of relative scale}

The smaller supremum \(\sqrt m\) in Theorem~\ref{thm:range}
occurs under the restriction \(|\det A_i|=1\) in the plane.
Every invertible planar matrix is a positive scalar times a
matrix of determinant modulus one. Varying the scalar changes
the cost of choosing that mode while preserving its action on
directions.

\begin{mainthm}\label{thm:ray}
Let \(\A(t)=\{e^{tc_i}B_i\}\), where \(c_i\in\R\) and
\(|\det B_i|=1\) in dimension two. Write
\(\ell(t)=\log L(\A(t))\) and \(g(t)=\log(L(\A(t))/F(\A(t)))\).
On \(t\ge0\) the set where \(g>0\) is empty or has the form
\([0,t_*)\), allowing \(t_*=\infty\). If \(0\le s\le t\),
\(t>0\) and \(g(t)>0\), then
\begin{equation}\label{eq:ray}
       \ell(s)=\frac{s}{t}\ell(t),\qquad
       g(s)\ge\frac{1+s/t}{2}\,g(t).
\end{equation}
The coefficient is best possible for each \(s/t\) and each \(m\ge2\),
even for families rational at \(t\).
\end{mainthm}

The threshold can be expressed using products of the \(B_i\)
and the costs \(c_i\). For two modes, consider limiting
frequencies of letter \(1\) along words whose singular value
ratio grows subexponentially. At a parameter \(t\) with \(g(t)>0\),
\(\ell(t)\) is the smaller of the two averages of \(tc_i\) at
the extreme frequencies. When a plane and extra scalar coordinates share one signal,
these frequencies enter a linear program for the common cost.
By Theorem~\ref{thm:split}, strict improvement for the enlarged
system requires \(F(\{B_0,B_1\})<1\).
This is a feedback condition. Every normalized product has
operator norm at least one by its determinant.
If assigning all weight to the plane maximizes
the program, strict improvement at the original planar weights
is a further requirement.

\subsection{How many entries must vary?}

For an invertible upper triangular pair, write \(a_{ij}\)
for diagonal entry \(j\) of mode \(i\). At frequency \(p\)
of mode one the diagonal log rates are
\((1-p)\log|a_{0j}|+p\log|a_{1j}|\).
Minimizing their maximum gives \(\log L\), a computable real
for rational input. The off-diagonal entries can still make
\(F<L\) undecidable. Recall that a set is computably enumerable
(c.e.) if an algorithm accepts exactly its members, with possible
nontermination on the others.

\begin{mainthm}\label{thm:tri}
Using the four-exponentials result of \cite{FE}, one can
decide \(F=L\) for rational upper triangular pairs of order
three with positive diagonals. Among invertible rational
upper triangular matrices with fixed positive diagonals and \(L=1\),
strict improvement is c.e.-complete
both in dimension six with a fixed number of modes and with two
modes in a fixed dimension. In either case only two entries of one
matrix need vary. With two modes, varying a single rational entry
of a suitable fixed pair already gives undecidability.
\end{mainthm}

Suppose there is a unique interior minimum and exactly two
diagonal lines attain the maximum there, both nonconstant.
We reduce strict improvement to a sign condition on the coupling
between these coordinates. If their diagonal entries have opposite
signs within some mode, a finite span computation suffices.
For a planar pair with a common real invariant line this gives
an entrywise test. Adjoining even one scalar coordinate leads
to a comparison of two ratios of logarithms.

If two ratios of logarithms of positive rationals have a common
irrational value, their denominators must be linearly dependent
over \(\Q\). In Corollary~\ref{cor:algorithm} we deduce this
fact from the real case of the four-exponentials result and
use it to decide equality of the ratios. Theorem~\ref{thm:threepositive}
uses the four-exponentials result only to recognize a possible
three-way tie.

In dimension three, suppose only the first and last diagonal
lines attain the maximum at the unique interior minimum and
both are nonconstant. For positive diagonals, evenly distributed
zeros give one endpoint of the interval on which we test the sign of
an affine function. For an irrational optimal frequency we use
the Subspace Theorem to separate this endpoint from every
rational threshold (Appendix~\ref{sec:arithmetic}).

In higher dimensions the sign condition can detect solutions of an
integer polynomial equation. For a fixed invertible rational upper
triangular pair, suppose exactly two lines attain the maximum at
the unique interior minimum and both are nonconstant. As one
off-diagonal entry varies over the integers, the set of values
giving \(F<L\) is decidable. The integer bounds used in this
decision depend on the fixed entries.

\paragraph*{\textbf{Organization.}}
Sections~\ref{sec:criterion} and~\ref{sec:complexity} prove
Theorem~\ref{thm:decision}. The singular value estimates of
Section~\ref{sec:geometry} give the upper bounds in
Theorem~\ref{thm:range}. In Section~\ref{sec:planar} we use them
to prove the interval assertion and \eqref{eq:ray} of
Theorem~\ref{thm:ray}. Section~\ref{sec:split} treats a common
signal for several blocks. Sections~\ref{sec:triangular}
and~\ref{sec:trihard} prove Theorem~\ref{thm:tri}.
In Section~\ref{sec:range} one construction gives the full
range in Theorem~\ref{thm:range} and proves the coefficient
in \eqref{eq:ray} sharp. Its covering estimates are proved
in Appendices~\ref{sec:steer} and~\ref{sec:cover}.
Section~\ref{sec:accuracy} combines this construction with the
computational reduction to obtain the error and decision bounds.

\paragraph*{\textbf{Conventions and notation.}}
Families are nonempty and finite. We count distinct modes unless
we explicitly index them with repetitions. Words are chronological,
so \(A_{uv}=A_vA_u\) and \(A_\varnothing=I\). In a composition
the rightmost map acts first. Norms are Euclidean and induced unless specified.
Both rates are norm independent. We write \(\rho(P)\) for the
spectral radius of a single matrix, \(\N=\{0,1,\ldots\}\), and use
natural logarithms. Theorem numbers for cited works refer to the
linked author versions.

\section{A direction that no word can improve}\label{sec:criterion}

Fix a norm and its unit sphere \(S\). For a trial rate \(r>0\)
consider the open subsets of \(S\)
\[
                U_w(r)=\{x\in S:\|A_wx\|<r^{|w|}\},
                    \qquad |w|\ge1 .
\]
Preimage tests for stabilizability appear in
\cite[Theorem~1]{FJ} and \cite[Theorem~5]{FGJ}, both under
invertibility assumptions. Jungers and Mason
\cite[Propositions~1 and~9]{JM} treat pointwise stabilizability
and give a planar rate bound by concatenating words of bounded,
possibly different lengths. We use a strict threshold in arbitrary
dimension so that taking the complement at \(r=L\) gives
\eqref{eq:witness}.

\begin{lemma}\label{lem:cover}
One has \(F<r\) precisely when the sets \(U_w(r)\) cover \(S\).
In that case there are \(s<r\) and \(C<\infty\) such that each
state admits a signal satisfying
\(\|x_n\|\le C s^n\|x_0\|\) for all \(n\).
\end{lemma}

\begin{proof}
If \(F<r\), each unit vector admits a signal of rate below \(r\).
A sufficiently long prefix gives the required contraction.
Conversely, compactness gives a finite subcover with index set \(W\).
Choose
\[
        \max_{x\in S}\min_{w\in W}\|A_wx\|^{1/|w|}<s<r .
\]
At each successive endpoint choose a word reducing the norm by a
factor at most \(s^{|w|}\). For the intermediate times take
\(C=\max_{u}s^{-|u|}\|A_u\|\) over all prefixes of words in \(W\),
including the empty prefix.
\end{proof}

\begin{proof}[Proof of the characterization in Theorem~\ref{thm:decision}]
If \(L=0\), both rates are zero and every unit vector satisfies
\eqref{eq:witness}. Otherwise, by Lemma~\ref{lem:cover} at \(r=L\),
equality holds precisely when the cover fails. A point of the
sphere outside the union is exactly a vector satisfying
\eqref{eq:witness}.
\end{proof}

This also relates the comparison to the convergence questions
in \cite{SU,CRS}. For every \(r>0\), each initial state can be
driven to zero asymptotically by the modes \(A_i/r\) exactly when
\(F<r\). For each unit vector, convergence supplies
a prefix \(w\) with \(\|A_wx\|<r^{|w|}\). Lemma~\ref{lem:cover}
then gives \(F<r\), and its uniform bound gives the converse.
For the scaled family a single signal drives all states to zero
exactly when
\(L<r\), since convergence on a basis implies convergence in
operator norm and one strictly contracting product can be repeated.
Thus \(F<L\) precisely when the two convergence properties differ
at some common scaling.

The two rates differ in the order in which the direction and
the word are chosen. Lemma~\ref{lem:cover} at all \(r>0\) and
submultiplicativity in \eqref{eq:open} give
\begin{align}
 F&=\max_{\|x\|=1}\inf_{|w|\ge1}\|A_wx\|^{1/|w|},
 & L&=\inf_{|w|\ge1}\max_{\|x\|=1}\|A_wx\|^{1/|w|}.
 \label{eq:order}
\end{align}
The maximum on the left is attained by upper semicontinuity.
Repeating a word and using the spectral radius formula gives
\begin{equation}\label{eq:spectral}
 L=\inf_{|w|\ge1}\rho(A_w)^{1/|w|}.
\end{equation}
Indeed each term bounds \(L\) from above and is at most the
corresponding norm root.

At length \(n\) put \(b_n=\max_{\|x\|=1}\min_{|w|=n}\|A_wx\|\).
Jungers and Mason \cite[Proposition~8 and Algorithm~1, (8)]{JM}
consider this ball problem. Its optimum is the radius after
\(n\) steps. The corresponding rate per step is \(b_n^{1/n}\), and
\begin{equation}\label{eq:finite}
               F=\lim_{n\to\infty} b_n^{1/n}
                =\inf_{n\ge1} b_n^{1/n}.
\end{equation}
Indeed, for every \(r>F\), Lemma~\ref{lem:cover} gives
\(b_n\le Cs^n\) for some \(s<r\), so
\(\limsup_n b_n^{1/n}\le F\). Conversely \(F\le b_n^{1/n}\)
for every \(n\). At each block of length \(n\) we choose a
minimizing word for the current state, with a uniform bound on
intermediate products. If \(b_n=0\), one block suffices to reach
zero. As an infimum of continuous functions, \(F\) is upper
semicontinuous in the entries for a fixed number of indexed matrices.

Jungers and Mason \cite[Propositions~4--5 and Corollary~1]{JM}
relate pointwise and uniform feedback stabilizability via
control-Lyapunov functions. For a direct stationary feedback
construction at \(r>F\), put
\[
                V(x)=\inf_{(i_j)}\sum_{n\ge0}r^{-n}\|x_n\|,
                    \qquad x_0=x .
\]
By Lemma~\ref{lem:cover},
\(\|x\|\le V(x)\le C(1-s/r)^{-1}\|x\|\).
The function is absolutely homogeneous. Its lower semicontinuity
follows from compactness of the signal space and lower
semicontinuity of the sum in both arguments. Since
\(V(x)=\|x\|+r^{-1}\min_i V(A_ix)\), choosing the least
minimizing index gives a Borel feedback constant on lines off the
origin, with \(V(x_n)\le r^n V(x_0)\).

\subsection{Invariant sets and rank one}\label{sec:invariant}

At \(L>0\), equality is equivalent to a nonempty closed set
bounded away from zero and invariant under every \(A_i/L\).
One direction follows by closing the normalized orbit of the
vector in \eqref{eq:witness}. For the converse any point in the
set has rate at least \(L\) along every signal.

For example, suppose the closure of the normalized products
contains a matrix \(uv^{\mathsf T}\) of rank one. Write \(\|\cdot\|_*\)
for the dual norm on linear functionals. Every normalized product
has norm at least one by \eqref{eq:open}. Taking limits after
left multiplication by any normalized product \(P\) gives
\[
       1\le\|Puv^{\mathsf T}\|=\|Pu\|\,\|v^{\mathsf T}\|_* .
\]
Thus the normalized orbit of \(u\) stays away from zero and \(F=L\).
A rank-one product suffices, and a zero product gives \(F=L=0\). This recovers the rank-one and planar singular
cases of \cite[Proposition~3.1 and Corollary~3.2]{DZ}.

Another sufficient condition is a common invariant proper cone
\(K\), that is, a closed convex cone with nonempty interior and
\(K\cap(-K)=\{0\}\). For an interior point \(u\) choose \(\epsilon>0\)
with \(u\pm\epsilon x\in K\) for all unit \(x\). Since \(K\)
is closed and pointed, \(y\pm z\in K\) implies
\(\|z\|\le C_K\|y\|\). Otherwise normalize \(\|z\|=1\)
and take a limit to obtain a nonzero vector in \(K\cap(-K)\).
It follows that \(\|A_wu\|\ge(\epsilon/C_K)\|A_w\|\).
This includes all nonnegative families.

A single invariant line permits either answer. In the next example
the order of two successive letters controls the direction without
changing the multiplier of the second coordinate.

\begin{example}\label{ex:pair}
For \(1<s\le2^{1/3}\), the matrices
\[
       D_+=\begin{pmatrix}-s^2&s^{-4}\\0&s^{-4}\end{pmatrix},
       \qquad
       D_-=\begin{pmatrix}-s^{-1}&0\\0&s^2\end{pmatrix}
\]
have \(L=1\), \(F=s^{-1}\).
\end{example}

\begin{proof}
For a product containing \(u\) copies of \(D_+\) and \(v\)
of \(D_-\), the diagonal moduli are \(s^{2u-v}\) and
\(s^{-2(2u-v)}\). Their maximum is at least one and
\(\rho(D_-^2D_+)=1\). The first axis gives \(F\ge s^{-1}\).
For \(y\ne0\) put \(t=x/y\). The maps of \(t\) are
\(T_+(t)=1-s^6t,\ T_-(t)=-s^{-3}t\).
Iterate \(T_-\) until \(t\in[-1,s^{-3}]\). With \(a=s^3\)
the two orders of the next pair give
\[
               T_+ T_-(t)=1+at,\qquad
               T_- T_+(t)=at-1/a .
\]
We use the first composition for \(t\le(1/a-1)/a\) and the second
otherwise. In either case the chosen image lies in the interval
since \(a\le2\).
Each pair multiplies \(y\) by \(s^{-2}\). Since \(t\) stays
bounded at pair endpoints and the intermediate step has bounded
norm, the resulting rate is \(s^{-1}\).
On the first axis repeat \(D_-\).
\end{proof}

\section{The cost of deciding equality}\label{sec:complexity}

Each strict upper bound on either rate in \eqref{eq:order} has
a finite certificate. Finding a certificate can require searching
over arbitrarily long words. To see what can be decided at a
given length, fix the maximum norm and a positive rational \(r\).
Let \(C(r,N)\) mean that the sets \(U_w(r)\), \(1\le|w|\le N\),
cover the sphere. This predicate is decidable for rational inputs.
On each face of the unit cube, a point \(x\) lies outside the
union precisely when for each such \(w\) some signed row satisfies
\(\pm e_j^{\mathsf T}A_wx\ge r^{|w|}\). Trying all choices of
rows and signs gives finitely many rational linear feasibility
problems. Thus \(F<r\) is equivalent to \(\exists N\,C(r,N)\).
For \(L<r\) one word suffices by \eqref{eq:open}. Each search
runs forever when its strict inequality fails. In particular,
\begin{equation}\label{eq:hier}
 F=L\ \Longleftrightarrow\
 \forall r\in\Q_{>0}\ \forall N\ge1,\quad
 C(r,N)\ \Longrightarrow\
             \exists w\ne\varnothing,\quad \|A_w\|_\infty<r^{|w|}.
\end{equation}
A failure of the implication gives \(F<r\le L\). Conversely,
any strict gap contains a rational \(r\) in its interior.
This proves membership in \(\Pi^0_2\). If \(L\) is given as a
computable real, run a search for each rational \(r>0\) and
integer \(N\ge1\) in parallel. Decide \(C(r,N)\) and, if it holds,
wait for a certified lower bound on \(L\) exceeding \(r\).
The wait never ends for \(r\ge L\). Success for any one pair
\((r,N)\) certifies \(F<L\), which is therefore c.e.\ in this model.

For the matching lower bound we encode accepting computations
as words for which two strings coincide. The key question is
whether such words can be arbitrarily long. We first relate
their lengths to the open-loop rate.

\subsection{A return to a plane}

Let \(G_i\) be integer matrices of order four and \(f,g\) integer
columns with \(g^{\mathsf T}f=1\). For a word of these matrices
put \(\alpha_w=g^{\mathsf T}G_w f\), including
\(\alpha_\varnothing=1\). On \(\R^4\oplus\R\) use the modes
\(H_i=G_i\oplus[1]\) and three more modes \(J_D=\iota D\pi\),
where
\begin{equation}\label{eq:meter}
 \begin{gathered}
 \iota(x,y)=(xf,y),\qquad \pi(z,y)=(g^{\mathsf T}z,y),\\
 D\in\left\{C=\begin{pmatrix}1&0\\0&2\end{pmatrix},
          \ E_\pm=\begin{pmatrix}2&\pm1\\0&1\end{pmatrix}\right\}.
 \end{gathered}
\end{equation}
Since \(\pi\iota=I\), on the plane \(\operatorname{im}\iota\)
the return \(J_D H_w\) acts by \(D\diag(\alpha_w,1)\).

\begin{lemma}\label{lem:meter}
The family of the \(H_i\) and the three \(J_D\) in
\eqref{eq:meter} has \(F=1\). For every \(w\),
\[
                      L\le\max(2,|\alpha_w|)^{1/(|w|+1)}.
\]
If \(N\ge1\) and \(|\alpha_w|^N\ge2^{|w|}\) for every \(w\),
then \(L\ge2^{1/(N+1)}\).
\end{lemma}

\begin{proof}
The last coordinate never decreases in modulus, so \(F\ge1\).
One application of \(J_C\) sends every state to the plane. There
\(J_C\) fixes the horizontal axis pointwise. For \(y\ne0\),
each further application halves \(t=x/y\), so after finitely
many steps \(t\in[-1,1]\). We now use \(J_{E_-}\) for \(t\ge0\)
and \(J_{E_+}\) otherwise. The new coordinate is respectively
\(2t-1\) or \(2t+1\). Thus \(t\) stays in the interval and \(y\)
is constant. Every state admits a bounded trajectory. The upper bound on \(L\) follows from
\eqref{eq:spectral} since all nonzero eigenvalues of \(J_C H_w\)
occur on the plane.

For the lower bound, the absolute diagonal entries \(a,b\) of a
return are \((|\alpha_w|,2)\) or \((2|\alpha_w|,1)\). In either case
\(a^N b\ge2^{|w|+1}\). For an arbitrary product \(P\) of length
\(n\), the compression \(\pi P\iota\) is a product of these
triangular matrices and possibly a final factor
\(\diag(\alpha_v,1)\) for a run \(v\) without a return.
Its diagonal entries therefore satisfy \(a_P^N b_P\ge2^n\)
in modulus. Consequently
\((\|\pi\|\|P\|\|\iota\|)^{N+1}\ge2^n\).
Taking roots proves the bound.
\end{proof}

\subsection{From computations to coefficients}

Fix a standard numbering \((\varphi_e)_{e\in\N}\) of partial
computable functions on \(\N\), with universal simulation and
effective insertion of parameters into programs. The set
\[
     \mathrm{Halt}_0=\{e:\varphi_e(0)\text{ halts}\}
\]
is c.e.-complete. Given a test accepting a c.e.\ set and an input
\(z\), compile a program that ignores its own input and halts
when the test accepts \(z\). We will use this reduction for
single events. In particular, \(\mathrm{Halt}_0\) cannot be
decidable. Otherwise we could decide whether \(\varphi_i(i)\)
halts by inserting \(i\) as a parameter. A program halting
exactly on the negative answers would contradict its own answer
at its index. Hence the complement of \(\mathrm{Halt}_0\)
is not c.e., since two complementary searches would decide it.

For unbounded lengths we use
\(\Tot=\{e:\forall i,\ \varphi_e(i)\text{ halts}\}\),
which is \(\Pi^0_2\)-complete. A time bound gives the existential
witness. For hardness, given a decidable predicate \(R(z,i,j)\),
compile \(z\) into a program which on input \(i\) searches for
\(j\) satisfying \(R(z,i,j)\) and halts when it succeeds.

Given \(e\), a fixed machine chooses \(n\ge0\) by iterating a
loop \(n\) times and exiting. It then runs
\(\varphi_e(0),\ldots,\varphi_e(n-1)\) in order and accepts when
all halt. After the choice the simulation is deterministic.
Hence each successful \(n\) gives exactly one accepting history,
whose length includes the simulation and the final cleanup.
If some input fails to halt, only finitely many \(n\) succeed.
Thus accepting histories are unbounded in length precisely for
\(e\in\Tot\).

We give the string encoding to distinguish this assertion from
the existence of a single accepting computation. A tile is a pair
of nonempty strings. Write \(X(w),Y(w)\) for the two concatenations
along a list of tiles. With a fixed number of tiles we can arrange
that the solutions of
\begin{equation}\label{eq:history}
                       X(w)\,\#H=\#Z\,Y(w)
\end{equation}
correspond bijectively to accepting computations. Here \(Z,H\)
are distinct initial and final symbols and \(\#\) is a separator.

Indeed, represent a tape configuration between end markers, with
one state symbol just before the scanned symbol. Use a rule from
\(Z\) to the initial configuration carrying \(e\). For a transition
reading \(a\) in state \(q\), writing \(b\) and entering \(q'\),
the rules for a neighboring tape symbol \(c\) or an end marker are
\[
\begin{array}{lll}
 \text{right} & qac\to bq'c & qa\dashv\,\to bq'\Box\dashv\\
 \text{left} & cqa\to q'cb & \vdash qa\to\,\vdash q'\Box b\\
 \text{stationary} & qa\to q'b .
\end{array}
\]
Here \(\Box\) is blank. After acceptance the machine scans to the left end
and enters a fresh state \(q_f\). The only rules for this
state are \(q_f a\to q_f\) for each tape symbol \(a\) and
\(\vdash q_f\dashv\to H\). No rule starts at \(H\).
Use all rules as tiles, together with a copy tile for each nonstate
tape symbol and marker, and \((\#,\#)\). Only the second entry
of the initial rule \((Z,C_e)\) varies with \(e\).

A solution starts with the separator tile. Splitting the rest into
lists \(w_1,\ldots,w_t\) between separators, including the last
list, gives
\[
     X(w_1)=Z,\qquad X(w_{j+1})=Y(w_j)\ (j<t),\qquad Y(w_t)=H .
\]
Each configuration has exactly one state symbol, so each list
uses one rule tile and copies the other symbols. Each permitted
step therefore has a unique representation by tiles.
This proves the claimed correspondence, and the loop gives
solution length at least \(n\).

The three-dimensional encoding of two strings by digit values
and the use of boundary vectors to test equality appear in
Cassaigne et al.\ \cite[Lemma~7 and proof of Theorem~1]{CHHN}.
Here we must keep both vectors fixed and preserve the lengths
of all solutions while varying just one entry.
Use distinct digits in a fixed base \(B\), assigning \(Z\) one
more than \(H\). Write \([x]\) for the digit value of a string
and \(N(x)=B^{|x|}+[x]\). For ordinary tiles \((x_i,y_i)\)
and the two boundary vectors take
\begin{subequations}\label{eq:coding}
\begin{equation}\label{eq:tiles}
 M_i=\begin{pmatrix}
 B^{|x_i|}&0&[x_i]\\0&B^{|y_i|}&[y_i]\\0&0&1
 \end{pmatrix},\quad
 u=\begin{pmatrix}1\\N(\#Z)\\1\end{pmatrix},\quad
 v=\begin{pmatrix}B^2\\-1\\{[\#H]}\end{pmatrix}.
\end{equation}
Appending \(x\) replaces an integer \(a\) by \(B^{|x|}a+[x]\).
For the initial tile \((Z,C_e)\) we change just the second
row of \eqref{eq:tiles} to
\begin{equation}\label{eq:reset}
                    (0,0,z),\qquad z=N(\#Z\# C_e).
\end{equation}
This operation replaces the second string, including its boundary,
by \(\#Z\# C_e\). Thus only one matrix entry depends on the input.

To verify the replacement, write \(w'\) for the suffix after the
last initial tile. The encoded second string is now
\(\#Z\# C_eY(w')\), or \(\#Z Y(w)\) if there is no initial tile.
It contains exactly one \(Z\). Equality with \(X(w)\#H\) requires
exactly one initial tile, since no other first entry contains \(Z\).
The first two symbols show that the word begins with the separator
tile followed by the initial tile. Their second entries concatenate to \(\# C_e\),
so the replacement agrees with ordinary appending.
Conversely every solution of \eqref{eq:history} uses the initial tile
just there and only once. The leading digit one makes \(N\) injective.
Consequently
\begin{equation}\label{eq:scalar}
    v^{\mathsf T} M_w u=0\quad\Longleftrightarrow\quad
    X(w)\#H=\#Z Y(w),\qquad v^{\mathsf T}u=-1 .
\end{equation}
\end{subequations}

In \eqref{eq:meter} put \(G_i=4M_i\oplus[1]\),
\(f=(u,1)\), \(g=(v,2)\). Then \(g^{\mathsf T} f=1\) and
\[
                  \alpha_w=4^{|w|}v^{\mathsf T}M_wu+2 .
\]
A solution gives \(\alpha_w=2\). Every other nonempty word has
\(|\alpha_w|\ge4^{|w|}-2\ge2^{|w|}\).
Include also \(G_*=2I_4\), which doubles the coefficient at each
occurrence. Let \(N_*\) be the supremum of one and all solution
lengths in \eqref{eq:history}, without the extra letter. We obtain
\begin{equation}\label{eq:longest}
           F=1,\qquad L=2^{1/(N_*+1)},\qquad
           N_*=\infty\quad\Longleftrightarrow\quad e\in\Tot ,
\end{equation}
with value one at infinity. In fact if \(N_*<\infty\),
\(|\alpha_w|^{N_*}\ge2^{|w|}\) even after insertions of the extra
letter. A solution of length \(N_*\), or the single extra letter
if \(N_*=1\), has coefficient two. Both bounds in
Lemma~\ref{lem:meter} now agree. For infinite \(N_*\)
take successively longer solutions. This proves hardness in
dimension five. The tiles can be kept distinct by using a fresh
state for the initial rule. The lifts are distinct by their string entries.
The three returns are distinct and have rank two, whereas
the tile modes have rank at least four.

\subsection{Two matrices}\label{sec:bitcode}

For a list of \(k\ge3\) maps on a space \(X\), use the binary
prefix code of Rote \cite[Lemma~3]{Rote} with \(b=0,\ a=1\),
\begin{equation}\label{eq:code}
                   0,\ 10,\ 110,\ \ldots,\ 1^{k-2}0,\ 1^{k-1}.
\end{equation}
Take one copy of \(X\) for each unfinished prefix \(1^j\),
\(0\le j\le k-2\). The two bit matrices move a vector to the
extended prefix, applying the assigned map and returning to the
empty prefix on completion. Contributions with the same destination
are added. Thus \(0\) sends the whole space to the root copy.
A word starting in that copy gives the decoded product in a single
copy, since a final unfinished prefix just relocates the vector.

For \eqref{eq:longest}, assign the mode containing the variable
entry to a codeword ending in \(0\). We must control both rates,
including at intermediate bit positions. First restrict to the
root and take the unit
vector in \eqref{eq:order} at \(F=1\). Its norm stays at least one
even on unfinished prefixes. Conversely, after an initial zero bit,
encode a bounded trajectory from Lemma~\ref{lem:meter}. This
gives \(F_{\rm bin}=1\). If \(L>1\), at least
\(\lfloor n/(k-1)\rfloor\) maps are completed in \(n\) bits
from the root. Therefore \(L_{\rm bin}\ge L^{1/(k-1)}>1\).
If \(L=1\), prepend a zero to encodings of arbitrarily long
words with norm \(e^{o(n)}\) at original length \(n\).
The encoded length is at least \(n\), so \(L_{\rm bin}=1\).
The varying entry occurs in exactly one leaf block, so only
one entry in the pair depends on \(e\). Changing it to any integer
can change \(\alpha_w\), but leaves \(J_C,J_{E_+},J_{E_-}\)
and the action on the last coordinate unchanged. The bounded
trajectory argument and the lower bound on \(F_{\rm bin}\)
therefore still apply. This proves
Theorem~\ref{thm:decision}.

With \(F=1\) fixed and a given rational \(\epsilon>0\), suppose
we are promised \(L=1\) or \(L\ge1+\epsilon\). Equality is c.e.\
by searching for a word of norm root below \(1+\epsilon\).

To see why this still need not be decidable, return to the
five-dimensional family \emph{before} binary encoding. The machine
first simulates \(\varphi_e(0)\) and only after it halts chooses
an arbitrary finite number of loop iterations before acceptance.
If the program never halts, no word satisfies \eqref{eq:history}.
If it halts, arbitrarily long words satisfy \eqref{eq:history}. By
\eqref{eq:longest} the respective pairs \((F,L)\) are
\((1,\sqrt2)\) and \((1,1)\). Thus equality is c.e.-complete
for every fixed rational \(0<\epsilon\le\sqrt2-1\).
In the binary encoding the strict case gives
\(L_{\rm bin}\ge 2^{1/(2(k-1))}\), so equality is again
c.e.-complete for \(0<\epsilon\le 2^{1/(2(k-1))}-1\) rational.

\section{What a strict gap forces on products}\label{sec:geometry}

In the proof of Lemma~\ref{lem:meter} we compressed each product
\(P\) to the return plane in \eqref{eq:meter} and used the two
diagonal moduli of \(\pi P\iota\) to bound \(L\) from below.
For a general family, singular values give a way to
select two coordinates separately for each word. Suppose \(L>0\).
For \(n\ge1\) let \(p_n\) count length-\(n\) products up to
nonzero scalar multiples, and put
\[
         h=\lim_n p_n^{1/n},\qquad
         M=\lim_n\max_{|w|=n}\|A_w\|^{1/n}.
\]
Both limits exist by submultiplicativity. Here \(1\le h\le m\)
and \(M\) is the joint spectral radius. In each class keep a
representative \(P\) of least norm, so that \(\|Px\|\le\|Qx\|\)
for every \(x\) and every \(Q\) in that class.

\begin{prop}\label{prop:volume}
For \(d\ge2\) one has \(F\ge L/h\). If \(F<L\), then
\begin{equation}\label{eq:strict}
     L/F\le h^{D/(1+D)},\qquad
     D=\max\left\{1,\frac{\log(M/L)}{\log(L/F)}\right\}.
\end{equation}
Under the same strict inequality, for products \(P_j\) of lengths \(n_j\to\infty\)
with \(\|P_j\|^{1/n_j}\to L\), the second singular values satisfy
\(\sigma_2(P_j)^{1/n_j}\to L\).
\end{prop}

\begin{proof}
We scale to \(L=1\) and estimate how much of the unit ball
each product can contract. Let \(u\ge v\) be the two largest singular
values of a product \(P\), so \(u\ge1\). In right singular
coordinates the first two components of a vector with
\(\|Px\|\le z\) have moduli at most \(z/u,z/v\), respectively.
For normalized volume on the unit ball this gives
\begin{equation}\label{eq:slab}
       \mu\{x:\|Px\|\le z\}
             \le C_d(z/u)\min(1,z/v)
\end{equation}
with \(z/v=+\infty\) for \(v=0\) and \(z>0\). For \(z>b_n\)
in \eqref{eq:finite}, the \(p_n\) representatives cover the ball
by these sets. Thus \(1\le C_dp_nb_n\) and \(F\ge1/h\).

To sharpen the volume estimate, we need a lower bound on the
second singular value. Suppose \(F<1\) and take \(F<r<1\), \(M'<\infty\) with
\(M'>M\). Write \(P=u y x^{\mathsf T}+E\), with \(x,y\)
unit and \(\|E\|=v\). For each \(k\) there is a length-\(k\)
product \(Q\) with \(\|Qy\|\le C r^k\) and
\(\|Q\|\le C'(M')^k\), by Lemma~\ref{lem:cover} and the definition
of \(M\). Take \(C,C'\ge1\) and
\(k=\lceil\log(2Cu)/\log(1/r)\rceil\). Then
\[
            1\le\|QP\|\le\tfrac12+C'(M')^k v .
\]
In particular
\begin{equation}\label{eq:second}
      v\ge c u^{-D'},\qquad
      D'=\max\{1,\log M'/\log(1/r)\},
\end{equation}
with \(c>0\) independent of \(P\). Indeed,
\(k\le1+\log(2Cu)/\log(1/r)\).
If \(u^{1/n}\to1\) along the sequence in the statement,
then \(c u^{-D'}\le v\le u\) gives \(v^{1/n}\to1\).

For \(0<z\le1\), the bound in \eqref{eq:slab} is now at most
\[
              C''\min(z/u,z^2u^{D'-1})\le C''z^{1+1/D'} .
\]
We use the first term for \(u\ge z^{-1/D'}\) and the second
otherwise. Since \(b_n\to0\), covering the ball gives
\(1\le C''p_n b_n^{1+1/D'}\) for large \(n\).
We take roots and then let \(r\downarrow F\) and \(M'\downarrow M\).
\end{proof}

In particular, strict improvement requires \(h>1\), and then
\(L/F<m\) by \eqref{eq:strict}. If the modes commute, letter
counts determine the product, so \(p_n\le(n+1)^m\), \(h=1\)
and \(F=L\). This includes \(m=1\). In dimension one \(F=L\)
also follows by taking the minimum scalar modulus. These facts
give the upper endpoint and the degenerate cases in
Theorem~\ref{thm:range}.

For fixed \(m\ge2\), a sequence of families with \(L/F\to m\)
must satisfy \(M/L\to\infty\). In fact for
\(x=\log(L/F)>\frac12\log m\), \eqref{eq:strict} gives
\[
                 \log(M/L)\ge \frac{x^2}{\log m-x}.
\]

For invertible modes the same covering with \(m^n\) preimages
of the ball of radius \(b_n\), using their full volumes, gives
\(1\le b_n^d(\sum_i|\det A_i|^{-1})^n\).
Taking \(n\)th roots and using \eqref{eq:finite}, we recover
the bound \(F\ge(\sum_i|\det A_i|^{-1})^{-1/d}\)
of \cite[Theorem~2]{DJM}.
In dimension two a strict improvement imposes a further restriction.

\begin{cor}\label{cor:unit}
If \(|\det B_i|=1\) in dimension two, then \(F(\B)<L(\B)\)
if and only if \(F(\B)<1\). In that case \(L(\B)=1\) and
\(F(\B)\ge m^{-1/2}\).
\end{cor}

\begin{proof}
The determinant gives \(L\ge1\). Suppose \(F<L\) and choose a
product of least norm at each length. By Proposition~\ref{prop:volume},
the two singular values have the same limiting root \(L\).
Their product is one, so \(L=1\). Since each product preserves
area, \(1\le b_n^2 m^n\), hence \(F\ge m^{-1/2}\)
by \eqref{eq:finite}.
\end{proof}

\section{Planar contraction and the cost of each mode}\label{sec:planar}

Corollary~\ref{cor:unit} compares \(F\) with one when all
determinants have modulus one. We now scale the modes separately
and ask how the gap between the open-loop and feedback rates
varies along a ray of such scalings.
For an invertible planar family write
\[
      A_i=e^{c_i}B_i,\qquad c_i=\tfrac12\log|\det A_i|.
\]
Thus selecting mode \(i\) adds \(c_i\) to the log norm of
the normalized image. Let \(c(w)\) be the sum of these costs
along a word \(w\). For a unit vector \(x\) put
\[
           d_w=\log\|B_w\|,\qquad b_w(x)=\log\|B_wx\|.
\]
Here \(2d_w\) is the logarithm of the ratio of the singular values
of \(A_w\). Proposition~\ref{prop:volume} shows that in the
strict case \(d_w/|w|\) tends to zero along every sequence with
\(|w|\to\infty\) and \(\|A_w\|^{1/|w|}\to L\).

\subsection{Scalar cost and directional contraction}

For the open-loop rate we seek low average costs with
\(d_w/|w|\) arbitrarily small. For the feedback rate we use
only words that shorten the given direction at normalized scale.
Put
\begin{equation}\label{eq:HK}
 \begin{aligned}
 H(c)&=\lim_{\epsilon\downarrow0}\inf_{d_w\le\epsilon |w|}
                                    \frac{c(w)}{|w|},\\
 K(c)&=\max_{\|x\|=1}\inf_{b_w(x)<0}
                            \frac{c(w)+b_w(x)}{|w|}.
 \end{aligned}
\end{equation}
The infima range over nonempty words, with value \(+\infty\)
for an empty set. In \(H\) the limit is monotone, and we may
require arbitrarily long words by repetition. In \(K\) the
condition \(b_w(x)<0\) is open in \(x\), so the inner infimum
is upper semicontinuous and attains its maximum.

\begin{theorem}\label{thm:costs}
One has
\[
               F(\A)<L(\A)\quad\Longleftrightarrow\quad K(c)<H(c).
\]
On the strict side \(\log F(\A)=K(c)\) and \(\log L(\A)=H(c)\).
In particular some choice of positive multipliers on the \(B_i\)
gives strict improvement exactly when \(F(\B)<1\).
\end{theorem}

To detect normalized contraction along one trajectory, let \(w_j\)
be its prefix of length \(j\), \(P_j=B_{w_j}\) and \(P_0=I\).
For a unit \(x\) and \(C=\max_i\|B_i\|\) we have
\begin{equation}\label{eq:projection}
  \frac{\|P_n\|}{\|P_nx\|}
   \le 1+e^{-2b_{w_n}(x)}
       +C\sum_{j=0}^{n-1}e^{-b_{w_j}(x)-b_{w_{j+1}}(x)} .
\end{equation}
Indeed, given a unit \(y\), write
\(P_jy=\beta_jP_jx+z_j\) with \(z_j\perp P_jx\).
The area spanned by the images is at most one since
\(|\det P_j|=1\). Thus \(\|z_j\|\le e^{-b_{w_j}(x)}\).
Projection after the next letter gives
\[
 |\beta_{j+1}-\beta_j|\le C\|z_j\|/\|P_{j+1}x\|
 \le C e^{-b_{w_j}(x)-b_{w_{j+1}}(x)} .
\]
Summing from \(|\beta_0|\le1\) and taking the supremum over
\(y\) proves \eqref{eq:projection}.

\begin{proof}[Proof of Theorem~\ref{thm:costs}]
Write \(f=\log F,\ \ell=\log L\). Restricting the words in
\eqref{eq:order} gives \(f\le K\). For \(d_w\le\epsilon|w|\),
we have \(\ell\le(c(w)+d_w)/|w|\le c(w)/|w|+\epsilon\).
Taking the infimum and then letting \(\epsilon\downarrow0\)
gives \(\ell\le H\).

\textbf{Necessity.} Suppose \(f<\ell\). Take a unit \(x\) and a
signal with \(\|A_{w_n}x\|\le C_x e^{qn}\) on its prefixes,
where \(f<q<\ell\). Restoring the scalar factors leaves
the norm ratio in \eqref{eq:projection} unchanged. It is at
least \(e^{(\ell-q)n}/C_x\). If \(b_{w_j}(x)\ge0\) eventually,
the right side is \(O_x(n+1)\), contradicting the exponential
lower bound. Thus infinitely many prefixes satisfy
\[
       b_{w_n}(x)<0,\qquad
       \frac{c(w_n)+b_{w_n}(x)}{n}\le q+\frac{\log C_x}{n}.
\]
Taking the infimum for each \(x\) gives \(K\le q\). Letting
\(q\downarrow f\) gives \(K=f\).

For the open-loop rate, let \(v_n\) minimize \(\|A_w\|\) at length \(n\).
Proposition~\ref{prop:volume} gives \(d_{v_n}=o(n)\). Hence
\(c(v_n)/n\to\ell\) and \(H=\ell\).

\textbf{Sufficiency.} Suppose \(K<H\). To prove equality in
the open-loop bound, suppose for a contradiction that \(\ell<H\) and choose
\(\max(K,\ell)<q<H\). By compactness there is a finite list
of words such that for every unit \(x\) some word \(v\)
on the list satisfies
\[
                 \|B_vx\|\le\delta,\qquad
                 e^{-q|v|}\|A_vx\|\le\delta
                       \quad\text{with a common }\delta<1 .
\]
For a given word \(w\), choose the extension using the leading left
singular direction of its product. The two norm ratios satisfy
\[
         \max\left\{
          \frac{\|B_{wv}\|}{\|B_w\|},
          \frac{e^{-q|v|}\|A_{wv}\|}{\|A_w\|}
                   \right\}\le\delta+C_0 e^{-2d_w},
\]
where \(C_0\) bounds both operator norms on the list at their
respective scales. This follows by separating the two singular
terms of \(B_w\). As long as \(d_w\) exceeds a fixed bound, both
ratios are at most \((1+\delta)/2<1\).
Since \(\ell<q\), we may start from high powers of a word of
norm root below \(e^q\). Each extension decreases \(d_w\) by
at least \(-\log((1+\delta)/2)>0\) until the bound is reached.
This terminates since \(d_w\ge0\), and the second ratio keeps
\(\|A_w\|<e^{q|w|}\) throughout. The resulting words have
arbitrarily large lengths, bounded \(d_w\) and
\(c(w)=\log\|A_w\|-d_w<q|w|\), contradicting \(q<H\).
Thus \(f\le K<H=\ell\).

Finally, if some choice of multipliers gives a strict gap, then
\(K\) is finite, so \(F(\B)<1\) by Lemma~\ref{lem:cover}.
For the converse we may use \(\B\) itself.
\end{proof}

We will also need to approximate \(H\) from above. Assume only
\(F(\B)<1\). By Lemma~\ref{lem:cover}, a finite list of words
of length at most \(k\) gives \(\|B_vx\|\le\delta<1\) for some
listed \(v\) at each unit \(x\). For the leading output direction
of \(B_w\), the same singular value decomposition gives
\(\|B_{wv}\|/\|B_w\|\le\delta+e^{-2d_w}\max_v\|B_v\|\).
Hence whenever \(d_w\) is sufficiently large,
\[
      d_w-d_{wv}\ge-\log((1+\delta)/2)\ge(1-\delta)/2 .
\]
Thus we can reduce \(d_w\) to a fixed bound by appending at
most \(C_1d_w\) letters, where \(C_1=2k/(1-\delta)\). It follows that
\begin{equation}\label{eq:penalty}
 H(c)=\inf_{w\ne\varnothing}\frac{c(w)+D d_w}{|w|},
            \qquad D\ge 2 C_1\max_i|c_i| .
\end{equation}
Indeed, start from \(w^j\), for which \(d_{w^j}\le j d_w\).
The added letters change the average cost by at most
\(2\max_i|c_i| C_1 d_w/|w|\). Letting \(j\to\infty\) bounds
\(H(c)\) by each term of the infimum. Conversely, on words
approaching \(H(c)\) with \(d_w/|w|\to0\) the penalty tends to zero.
For algebraic \(B_i\), search for a finite cover and a rational
\(\delta<1\) by testing quadratic inequalities on the unit
circle. The assumed contraction guarantees that the search terminates.
For computable costs we can choose a rational \(D\) above the stated bound
and enumerate upper bounds in \eqref{eq:penalty} converging to \(H(c)\).

\subsection{A single transition on each ray}

Write \(f(t)=\log F(\A(t))\) in the notation of
Theorem~\ref{thm:ray}. Both \(f,\ell\) are Lipschitz with constant
\(\max_i|c_i|\), by comparing each product at the two parameters.
If \(F(\B)\ge1\), Theorem~\ref{thm:costs} gives equality for
all \(t\). Assume \(F(\B)<1\). Now \(H(c)\) is finite and
\(H(tc)=tH(c)\) for all \(t\ge0\). By \eqref{eq:HK}, the
inequality \(K(tc)<H(tc)\) holds precisely when for each
unit \(x\) some word \(w\) satisfies
\begin{equation}\label{eq:simultaneous}
              b_w(x)<0,\qquad
              b_w(x)+t\big(c(w)-|w|H(c)\big)<0 .
\end{equation}
Whenever these inequalities hold at \(t\), the same word works
at all smaller nonnegative parameters. By Theorem~\ref{thm:costs}
the simultaneous tests over all directions characterize \(F<L\).
More explicitly, put
\[
 \tau(x)=\sup_{b_w(x)<0}
   \begin{cases}
    -b_w(x)/(c(w)-|w|H(c)),& c(w)>|w|H(c),\\
    +\infty,&c(w)\le |w|H(c).
   \end{cases}
\]
Then \(t_*=\min_{\|x\|=1}\tau(x)\). The strict superlevel sets
of \(\tau\) are open by \eqref{eq:simultaneous}, so the minimum
is attained. A finite endpoint belongs to the equality side.

\begin{proof}[Proof of Theorem~\ref{thm:ray}, except sharpness]
The interval assertion and linearity of \(\ell\) follow from
Theorem~\ref{thm:costs} and \eqref{eq:simultaneous}. For the
gap bound rescale the parameter to \(t=1\) and subtract \(H(c)\)
from each cost after this rescaling. Thus \(\ell(s)=0\) on
\([0,1]\), with the gaps unchanged.
For \(s<1\) choose the maximizing direction in \eqref{eq:order}
at \(s\), denoted by \(x\). For \(f(1)<u<0\) take a signal
from \(x\) at parameter \(1\) with rate at most \(e^u\).
For all prefixes \(w_n\),
\[
     b_{w_n}(x)+s c(w_n)\ge nf(s),\qquad
     b_{w_n}(x)+c(w_n)\le nu+O(1).
\]
It follows that \(b_{w_n}(x)\ge n h_0-O(1)\) with
\(h_0=(f(s)-su)/(1-s)\). Since \(\ell(1)=0\), we have
\(\|A_{w_n}(1)\|\ge1\). Using \eqref{eq:projection} gives
\[
 e^{-nu-O(1)}
 \le \frac{\|A_{w_n}(1)\|}{\|A_{w_n}(1)x\|}
 = O\big((n+1)e^{n\max(0,-2h_0)}\big).
\]
Thus \(0\le u+\max(0,-2h_0)\), giving \(h_0\le u/2\).
Hence \(f(s)\le (1+s)u/2\). Let \(u\downarrow f(1)\).
The assertion at \(s=1\) is immediate.
\end{proof}

For an invertible pair, after common scaling, the change of
relative weight amounts to varying \(t\) with costs \(0,1\)
in one of the two orders. Thus the problem at the given weights
is a comparison with a single threshold. The formula for that
threshold still uses unbounded word lengths.

There is a direct formula when the cheaper normalized mode
\(B_0\) is an irrational rotation in some metric
\(G>0\). Write the pair up to common scaling as \(B_0,e^u B_1\),
\(u\ge0\), and use the norm induced by \(G\). Each product
\(P\) satisfies \(\|P\|_G\ge\sqrt{|\det P|}\ge1\), and
\(B_0\) is an isometry. Thus \(L=1\). Then
\[
       F<L\quad\Longleftrightarrow\quad
       u<\log\|B_1\|_G .
\]
Indeed, \(\sigma_{\min,G}(e^uB_1)=e^u/\|B_1\|_G\) since
\(|\det B_1|=1\). If this value is below one, every direction
can first be rotated into an open arc contracted by \(e^uB_1\),
so Lemma~\ref{lem:cover} applies. Otherwise neither letter
shortens any vector.

For rational \(A_0,A_1\) the threshold in this case is computable.
For \(\det A_0>0\) the rotation
hypothesis is equivalent to
\((\operatorname{tr}A_0)^2/\det A_0<4\) and this quotient
being nonintegral. In the elliptic case the quotient is
\(2+\zeta+\zeta^{-1}\) with \(\zeta=e^{2i\theta}\) and rotation
angle \(\theta\). If \(\theta/\pi\in\Q\), then \(\zeta\)
is a root of unity and the rational quotient is an algebraic
integer, hence an integer. Conversely the values \(0,1,2,3\)
all give rational multiples of \(\pi\).
For \(A_0=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
one can use
\[
  G=\operatorname{sign}(c)
          \begin{pmatrix}2c&d-a\\d-a&-2b\end{pmatrix}.
\]
Direct multiplication gives \(B_0^{\mathsf T}G B_0=G\)
and \(\det G=4\det A_0-(\operatorname{tr}A_0)^2>0\).
For rational input one can even decide the strict inequality
by comparing the algebraic numbers \(e^u\) and \(\|B_1\|_G\).

\section{A common signal for a planar and a diagonal system}\label{sec:split}

Suppose the same signal must also stabilize several scalar systems.
The best rates of the separate systems ignore the cost of using a
common signal. We give a formula for both rates under this constraint.
For two invertible planar modes we can test the scalar constraints
at two extremal frequencies. We combine these tests with rate
comparisons for the normalized and original planar systems.

\subsection{A formula for both rates}\label{sec:dual}

Let \(A_i\) be arbitrary square matrices of the same order and \(r_{ij}>0\)
for \(1\le j\le k\). Put
\[
        \mathcal D=\{A_i\oplus\diag(r_{i1},\ldots,r_{ik})\},
        \qquad b_{ij}=\log r_{ij}.
\]
Signs on scalar coordinates can be discarded. A coordinate with a
zero multiplier can be removed entirely. Restricting to the other
coordinates gives a lower bound. For the reverse bound, a fixed
prefix sets all the removed coordinates to zero.
Assume \(k\ge1\) after removal and set
\(\log 0=-\infty\), \(0\cdot(-\infty)=0\). For weights
\(\theta=(\theta_0,\ldots,\theta_k)\) in the probability simplex
\(\Delta\), let \(c_i(\theta)=\sum_{j=1}^k\theta_j b_{ij}\).
For \(R\in\{F,L\}\) put
\[
 P_R(\theta)=
 \begin{cases}
 \theta_0\log R(\{e^{c_i(\theta)/\theta_0}A_i\}),&\theta_0>0,\\
 \min_i c_i(\theta),&\theta_0=0 .
 \end{cases}
\]
Write \(b_j(w)\) for the sum of the \(b_{ij}\) along \(w\).
For a unit vector \(x\) the two cost vectors are
\[
  g_F(w,x)=(\log\|A_wx\|,b_1(w),\ldots,b_k(w)),\quad
  g_L(w,x)=(\log\|A_w\|,b_1(w),\ldots,b_k(w)).
\]
The second vector is independent of \(x\). By \eqref{eq:order},
\[
   P_R(\theta)=\max_{\|x\|=1}\inf_{|w|\ge1}
                 \frac{\theta\cdot g_R(w,x)}{|w|}.
\]

\begin{theorem}\label{thm:dual}
For either radius,
\begin{equation}\label{eq:dual}
                   \log R(\mathcal D)=\max_{\theta\in\Delta}P_R(\theta).
\end{equation}
\end{theorem}

\begin{proof}
\textbf{Attainment and lower bound.}
For each word the weighted cost per letter is upper semicontinuous
in \((\theta,x)\), even when the first cost is \(-\infty\).
Indeed it is the decreasing limit obtained by truncating that
cost from below at \(-h\), \(h\to\infty\).
Taking the infimum over words and then the maximum over the compact
sphere in \eqref{eq:order} preserves upper semicontinuity.
This gives attainment in \eqref{eq:dual}. The maximum of the costs
dominates every weighted average. For \(F\) use the initial state \((x,1,\ldots,1)\)
with the maximum of the block norms. This proves the lower bound in
\eqref{eq:dual}.

\textbf{Upper bound.} We choose successive words to control
the accumulated excess cost in every block.
Let \(q>\max_\theta P_R(\theta)\). Subtract \(q|w|\) from
each entry of \(g_R(w,x)\) and truncate the first difference
from below at \(-h\). Write \(g\) for this truncated vector.
For every \(\theta,x\) some word and finite \(h\) give
\(\theta\cdot g<0\). This inequality is open in \((\theta,x)\).
Compactness gives a finite list of words and a common \(h\),
taking the largest of the finitely many cutoffs.

Write \(z\in\R^{k+1}\) for the running sum of the truncated
vectors \(g\), starting at zero. At each step choose \(\theta\)
proportional to the componentwise positive part \(z^+\), or
arbitrarily in \(\Delta\) if \(z^+=0\). From the list choose
a word with \(\theta\cdot g<0\). For \(F\) take \(x\) in the
direction of the current state of the \(A_i\) block. If this
state is zero it stays zero, so any unit \(x\) will do. Then
\[
       \|(z+g)^+\|_2^2\le\|z^+\|_2^2
           +2 z^+\cdot g+\|g\|_2^2\le\|z^+\|_2^2+C .
\]
Here \(C\) is uniform by finiteness and truncation.
After \(j\) choices each accumulated excess is at most
\(\sqrt{Cj}\). The sums overestimate the actual excesses by
truncation and, for operator norms, submultiplicativity. Hence at total length \(n\) all blocks have grown
by factors at most \(\exp(qn+O(\sqrt n))\), since \(j\le n\).
Intermediate prefixes have bounded cost from above.
In the operator case the entire choice is independent of the
initial state. This gives the upper bound on letting \(q\)
decrease to the maximum.
\end{proof}

In particular, if every positive reweighting of \(\A\) gives
equality, then \(\mathcal D\) has equal rates. This covers any
planar family containing a singular matrix, regardless of the
number of scalar coordinates.

One special case needs no optimization. If the same scalar \(s>0\)
is adjoined to every mode, then
\begin{equation*}\tag{\theequation$'$}\label{eq:common}
 R(\{A_i\oplus[s]\})=\max\{R(\A),s\},\qquad R\in\{F,L\}.
\end{equation*}
In the maximum of the two block norms, adjoining this coordinate
replaces both \(b_n\) in \eqref{eq:finite} and the minimum product
norm in \eqref{eq:open} by their respective maxima with \(s^n\).
Taking \(n\)th roots and limits gives the formula.

\subsection{Two extremal frequencies}\label{sec:extremal}

Restrict to \(A_0,A_1\) invertible of order two. Let
\(a_i=\frac12\log|\det A_i|\), \(B_i=e^{-a_i}A_i\), and define
\[
       a(p)=(1-p)a_0+p a_1,\qquad b_j(p)=(1-p)b_{0j}+p b_{1j}.
\]
Let \(\bal\) consist of the limits \(p\) of frequencies of
letter \(1\) along words with
\[
                   |w|\longrightarrow\infty,\qquad
                   \log\|B_w\|/|w|\longrightarrow0 .
\]
Every \(B_w\) has determinant of modulus one and hence norm
at least one. If the feedback rate satisfies \(F(\B)<1\), then
\(\bal\) is a nonempty closed interval
\([p_-,p_+]\). Nonemptiness follows from Corollary~\ref{cor:unit},
and closedness by a diagonal choice. Concatenating repetitions
of two approximating words in any desired proportions proves
convexity by submultiplicativity and \(\|B_w\|\ge1\).
\begin{subequations}
Thus when \(F(\B)<1\), for any letter costs \(c=(c_0,c_1)\),
\begin{equation}\label{eq:endcost}
       H(c)=\min_{p\in\{p_-,p_+\}}\big((1-p)c_0+pc_1\big).
\end{equation}
Indeed, every sequence realizing the limit in \eqref{eq:HK}
has a subsequence with a limiting frequency in \(\bal\), and
each endpoint is realized as such a frequency.

The two frequencies define a concave piecewise linear function
\begin{equation}\label{eq:T}
 T(\theta)=\min_{p\in\{p_-,p_+\}}
                \Big\{\theta_0 a(p)+\sum_{j=1}^k\theta_j b_j(p)\Big\},\qquad
 V=\max_{\theta\in\Delta} T(\theta).
\end{equation}
\end{subequations}
Write \(e_0=(1,0,\ldots,0)\). The next test involves the face
opposite \(e_0\), the vertex \(e_0\) itself and two planar
comparisons.

\begin{theorem}\label{thm:split}
Let \(\mathcal D\) have two invertible planar modes and \(k\ge1\)
scalar coordinates with positive multipliers. If \(F(\B)\ge1\),
then \(F(\mathcal D)=L(\mathcal D)\). If \(F(\B)<1\), then
\(F(\mathcal D)<L(\mathcal D)\) if and only if
\begin{equation}\label{eq:split}
        \max_{\theta_0=0} T(\theta)<V,\qquad
       \bigl(T(e_0)<V\ \text{or}\ F(\A)<L(\A)\bigr),
\end{equation}
with \(T,V\) as in \eqref{eq:T}.
In the strict case \(\log L(\mathcal D)=V\).
\end{theorem}

\begin{proof}
If \(F(\B)\ge1\), all reweightings give equality by
Theorem~\ref{thm:costs} and hence \(F(\mathcal D)=L(\mathcal D)\)
by \eqref{eq:dual}. For invertible letters both functions
\(P_F,P_L\) are continuous on the whole simplex. Indeed all log
costs per letter defined before Theorem~\ref{thm:dual} are
uniformly bounded, so the weighted costs have a common Lipschitz
constant in \(\theta\). Now suppose \(F(\B)<1\). We have
\(P_F\le P_L\le T\), since words defining \(\bal\) give
upper bounds on \(P_L\). On the face \(\theta_0=0\) we have
\(P_F=P_L\). Thus \(\theta_0>0\) on the relatively open set
\(\mathcal U=\{P_F<P_L\}\), where Theorem~\ref{thm:costs}
gives \(P_L=T\).

Let \(E=\{\theta\in\Delta:T(\theta)=V\}\), a convex polytope.
We claim that the enlarged pair admits strict improvement exactly
when \(E\subset\mathcal U\).
To prove necessity, suppose the rates differ. Any maximizer of
\(P_L\) belongs to \(\mathcal U\) by \eqref{eq:dual}.
It is a local maximizer of \(T\), hence a global maximizer by
concavity. Thus \(\max P_L=V\). The nonempty set
\(E\cap\mathcal U\) is relatively open in \(E\) and also
relatively closed. At a limit point \(P_L=V\) by continuity,
and \(P_F\le\max P_F<V\) by strict improvement.
Since \(E\) is connected, \(E\subset\mathcal U\).
Conversely, if \(E\subset\mathcal U\), then \(\max P_L=V\)
and \(P_F<V\) on \(E\) and on its complement in \(\Delta\). Compactness and \eqref{eq:dual} give the claim.

The two tests in \eqref{eq:split} are therefore necessary.
For sufficiency, take a vertex \(\theta\) of \(E\). By the
first test \(\theta_0>0\). Suppose \(\theta\ne e_0\).
Then \(\theta\) lies in the relative interior of a face of
\(\Delta\) of positive dimension. If \(T\) were affine near
\(\theta\) in this face it would be locally constant there,
since \(\theta\) is a maximum. A segment in \(E\) would then
contain \(\theta\) in its interior. Thus the two affine
functions in \eqref{eq:T} are distinct and agree at \(\theta\).
In particular \(p_-\ne p_+\), so
\[
        \theta_0(a_1-a_0)+c_1(\theta)-c_0(\theta)=0 .
\]
Thus at every such vertex the two normalized modes carry equal
weights. If \(e_0\) is a maximizer, the second test gives strict
improvement there. On any convex combination of the maximizing vertices,
the relative log weight
\[
        a_1-a_0+\big(c_1(\theta)-c_0(\theta)\big)/\theta_0
\]
is a weighted average of the vertex values, with weights proportional
to their original coefficients times the corresponding \(\theta_0\).
These averages lie between zero and the relative log weight
of \(e_0\) if \(e_0\in E\), and are zero otherwise.
Theorem~\ref{thm:ray} therefore gives \(E\subset\mathcal U\).
\end{proof}

One scalar can create a strict advantage even when each block
alone admits none. The following example also illustrates why the
face condition in \eqref{eq:split} is strict.

\begin{example}\label{ex:split}
Take
\[
 B_0=\tfrac15\begin{pmatrix}4&-3\\3&4\end{pmatrix},\qquad
 B_1=\begin{pmatrix}0&-2\\1/2&0\end{pmatrix},\qquad
 A_0=B_0,\quad A_1=4 B_1 .
\]
Both \(A_i\) are noncontracting in Euclidean norm and \(A_0\)
is orthogonal, so \(F(\A)=L(\A)=1\). The rotation \(B_0\)
has infinite order since its trace \(8/5\) is not an algebraic
integer. Its powers move each unit vector into the open arc
contracted by \(B_1\), so \(F(\B)<1\) by Lemma~\ref{lem:cover}.
Since \(B_1^2=-I\), powers of either letter are bounded and
\(\bal=[0,1]\).

Adjoin multipliers \(4,4^z\) with \(z\ge0\). Writing
\(t=\theta_0\), we get
\[
             T/\log 4=\min\{1-t,\ t+z(1-t)\}.
\]
For \(0\le z<1\) the first line decreases and the second
increases, so the maximum is at their intersection
\(t=(1-z)/(2-z)\) (Figure~\ref{fig:envelope}).
Theorem~\ref{thm:split} gives \(F(\mathcal D)<L(\mathcal D)
=4^{1/(2-z)}\). For \(z\ge1\) both rates are four, by the scalar
lower bound and repetition of mode zero.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.35cm,y=1.83cm, font=\footnotesize]
  \definecolor{curve}{RGB}{0,99,157}
  \definecolor{peak}{RGB}{188,65,10}
  \foreach \h/\zz/\zval/\xx/\yy/\tick/\status in
    {0/0/0/0.5/0.5/{\frac12}/{F<L},
     1.51/0.5/{\tfrac12}/{1/3}/{2/3}/{\frac13}/{F<L},
     3.02/1/1/0/1/0/{F=L}}{
    \begin{scope}[shift={(\h,0)}]
      \draw[->] (0,0)--(1.13,0) node[right] {\(t\)};
      \draw[->] (0,0)--(0,1.16);
      \node[above] at (.53,1.12) {\(z=\zval\)};
      \node[below] at (1,0) {\(1\)};
      \node[left] at (0,1) {\(1\)};
      \node[below] at (0,0) {\(0\)};
      \draw[gray,densely dashed] (0,1)--(1,0) (0,\zz)--(1,1);
      \draw[curve,very thick,line join=round]
        (0,\zz)--({\xx},{\yy})--(1,0);
      \ifdim\h cm<3cm
        \draw[peak,dotted,thick] ({\xx},0)--({\xx},{\yy});
        \node[below] at ({\xx},0) {\(\tick\)};
      \fi
      \fill[peak] ({\xx},{\yy}) circle[radius=1.7pt];
      \node at (.5,-.46) {\(\status\)};
    \end{scope}
  }
  \node[rotate=90] at (-.34,.58) {\(T/\log 4\)};
\end{tikzpicture}
\caption{In Example~\ref{ex:split}, the optimal weight on the plane falls to zero.}
\label{fig:envelope}
\end{figure}

\subsection{What must be computed for rational pairs}

By Theorem~\ref{thm:split}, \(F(\mathcal D)<L(\mathcal D)\)
requires \(F(\B)<1\).
Given \(p_\pm\) and the letter costs, linear programs compute
\(V\) and \(V_0=\max_{\theta_0=0}T(\theta)\) by \eqref{eq:T}.
We need \(V_0<V\). When \(T(e_0)=V\), the vertex condition in
\eqref{eq:split} additionally requires \(F(\A)<L(\A)\).

The distinction matters when the data are given by approximations.
A real is uniformly computable on a promise if an algorithm,
given a promised input and \(n\), outputs a rational within
\(2^{-n}\) of the real. A semidecision for strict improvement
accepts precisely the strict instances and may run forever on equality.

\begin{prop}\label{prop:cuts}
On rational invertible planar pairs with \(F(\B)<1\), uniform
computability of \(p_-\) is equivalent to semidecidability of
strict improvement for rational pairs \(\mathcal D\) as in
Theorem~\ref{thm:split}, with no promise on \(F(\B)\).
It suffices in the latter assertion to consider one common
positive rational multiplier on the additional coordinate.
Either assertion implies semidecidability of strict improvement
for all rational planar pairs.
\end{prop}

\begin{proof}
\textbf{From the endpoint to a semidecision.}
Suppose \(p_-\) is uniformly computable on the stated promise.
We first search for a finite cover certifying \(F(\B)<1\).
If none exists, strict improvement is impossible and the search
does not halt. Once a cover is found, compute \(p_-\) and obtain
\(p_+\) by subtracting the lower endpoint for the swapped pair
from one. Now \(H(a)=T(e_0)\), \(V\) and \(V_0\) are computable.
For the maxima one can use a mesh with a computable Lipschitz
bound on the two affine functions in \eqref{eq:T}.

By Theorem~\ref{thm:costs}, \eqref{eq:split} now asks for
\[
           V_0<V\quad\text{and}\quad
       \big(T(e_0)<V\ \text{or}\ K(a)<H(a)\big).
\]
We search for all three strict inequalities in parallel and
accept as soon as this Boolean condition is certified. In
particular we never have to certify \(T(e_0)=V\).

For \(K(a)<H(a)\) we search in parallel over positive rationals
\(r\) and finite lists of words, seeking \(\log r<H(a)\) and a cover
of the unit circle by the sets
\[
       \{x:\|B_wx\|<1,\ \|A_wx\|<r^{|w|}\}.
\]
Both tests must hold for the same word at each \(x\).
This search succeeds precisely when \(K(a)<H(a)\), by
\eqref{eq:HK} and compactness. Each proposed cover is decidable
by quadratic inequalities with algebraic coefficients. If either
inequality is identically an equality on the circle, that word
contributes the empty set. For the remaining words test the
finitely many boundary points themselves and one point of each
complementary arc. With no boundary points one test point suffices.
The normalized cover search uses just the first inequality.
These searches also give the planar assertion, since a singular
planar mode implies equality.

\textbf{Recovering the endpoint.}
Conversely, suppose we have the semidecision with a common multiplier.
Given a promised pair, we search in parallel for a rational \(u>0\)
and a finite cover certifying the strict bound in
\[
       t=u e^{a_1-a_0}>1,\qquad F(B_0,t B_1)<1 .
\]
Such choices exist by continuity in the weights, density of
the rational \(u\) and Lemma~\ref{lem:cover}. Every length-\(n\)
product \(P\) of \(A_0,uA_1\) satisfies
\(\|P\|\ge\sqrt{|\det P|}\ge e^{na_0}\).
Since \(F(B_0,t B_1)<1\), rescaling gives
\(F(A_0,uA_1)<e^{a_0}\le L(A_0,uA_1)\).
By Theorem~\ref{thm:costs} and \eqref{eq:endcost} with costs
\((a_0,a_0+\log t)\), we obtain \(L(A_0,uA_1)=e^{a_0}t^{p_-}\).
By \eqref{eq:common}, adjoining a common scalar \(s>0\)
replaces each rate \(R\) by \(\max(s,R)\).
Since the planar rates differ, feedback strictly improves the rate
for the enlarged pair precisely when \(s<L(A_0,uA_1)\). Running the assumed
semidecision for all positive rational \(s\) enumerates this
lower cut. The upper cut \(L(A_0,uA_1)<s\) is enumerable by
\eqref{eq:open}. Approximating the radius from both sides gives
\(p_-=(\log L(A_0,uA_1)-a_0)/\log t\).
\end{proof}

\section{Coupling between two critical coordinates}\label{sec:triangular}

The scalar coordinates of Section~\ref{sec:split} were independent
of the plane. For upper triangular matrices intermediate coordinates
can transmit a contribution from one diagonal coordinate to another.
For two modes we identify which two coordinates can determine
the optimum and test the coupling between them. Under the hypotheses
of Theorem~\ref{thm:twocritical}, a finite test suffices if, in
at least one mode, the two diagonal entries have opposite signs.

\subsection{The two diagonal rates}

Let \(A_0,A_1\) be invertible upper triangular matrices of order
\(d\) with \(j\)th diagonal entries \(a_{0j},a_{1j}\). Define
\[
 l_j(p)=(1-p)\log|a_{0j}|+p\log|a_{1j}|,\qquad
                    l(p)=\max_j l_j(p).
\]
By \eqref{eq:spectral} and density of rational frequencies,
\begin{equation}\label{eq:uppertri}
     \log L=\min_{0\le p\le1}l(p),\qquad
     \log F\ge\max_j\min_{0\le p\le1}l_j(p).
\end{equation}
Indeed, starting on the \(j\)th coordinate axis, the \(j\)th
component evolves by its diagonal entries. Call an index critical
at a minimizer if its line attains \(l\) there. If \(l\)
is minimized at \(0\), some critical line has nonnegative slope
and hence is minimized at \(0\) as well. The two bounds in
\eqref{eq:uppertri} then give \(F=L\). The argument at \(1\)
is symmetric. A constant critical line also gives \(F=L\),
and such a line exists if \(l\) is constant on a nontrivial
interval of minima.

Suppose now that the minimum is unique and interior, with just two
critical indices and neither line constant. The slopes of the two
lines then have opposite signs. Take the consecutive principal block
between the two indices, inclusive. Denote its first and last
diagonal entries by \(h_i,d_i\) and the whole block by \(U_i\).
Relabel the letters so the line for \(h\) decreases. On dividing
both matrices by \(L\), we have
\[
           |h_0|,|d_1|>1>|h_1|,|d_0|.
\]
Write \(T_i=U_i/d_i\), \(H_i=h_i/d_i\), unchanged by the
division. For words use the same subscripts for products. The
two log rates vanish at the same frequency \(p_*\), so for some
\(0<\beta<1\) and every word \(w\),
\begin{equation}\label{eq:balance}
           |h_w|=|H_w|^\beta,\qquad |d_w|=|H_w|^{\beta-1}.
\end{equation}
Indeed take \(\beta=\log |h_0|/\log|H_0|\) and use the common
zero to get the identity for the other letter.

Let \(a_{Wj}\) be the \(j\)th diagonal entry for a word \(W\).
Choose words \(X,Y\) so that \(H_X>1\), \(0<H_Y<1\) and,
for every noncritical \(j\),
\begin{equation}\label{eq:dominance}
   |a_{Xj}|<\min(|h_X|,|d_X|),\qquad
   |a_{Yj}|<\min(|h_Y|,|d_Y|).
\end{equation}
They exist by using rational frequencies sufficiently close to \(p_*\)
on either side and squaring. Let \(e\) be the first basis vector of
the block and \(z^*\) its last coordinate functional. Define a row
\(\lambda\) and column \(v\) by
\[
          \lambda T_X=H_X\lambda,\quad\lambda e=1,\qquad
          T_Yv=v,\quad z^*v=1 .
\]
The respective eigenvalues are simple and strictly dominant, so
\begin{equation}\label{eq:limits}
           H_X^{-u}T_X^u\longrightarrow e\lambda,\qquad
           T_Y^n\longrightarrow v z^*
\end{equation}
as the two positive integer exponents tend to infinity.

\begin{theorem}\label{thm:twocritical}
Suppose exactly two nonconstant critical lines meet at the unique
interior minimizer and all other lines are strictly below. Take
\(X,Y\) satisfying \eqref{eq:dominance} with \(H_X>1\), \(0<H_Y<1\).
\(F<L\) if and only if
\begin{equation}\label{eq:signs}
         \{\lambda T_w v:w\text{ a word, possibly empty}\}
                   \quad\text{contains both signs}.
\end{equation}
If \(H_i=h_i/d_i<0\) for some \(i\), it suffices that one of these numbers be
nonzero. For rational upper triangular pairs with these two critical
indices, the comparison is decidable when some \(H_i<0\).
\end{theorem}

\begin{proof}
When the sign condition fails, we find an initial state whose
orbit stays bounded away from zero. With both signs we construct two products
whose translations have opposite signs, then use them to obtain
a rate below one in the normalization \(L=1\). We conclude by
describing the test for rational input.

\textbf{Step 1. An orbit bounded away from zero.}
If some \(H_i<0\) and \(\lambda T_wv\ne0\), then
\[
       H_X^{-u}\lambda T_iT_X^uT_wv\longrightarrow H_i\lambda T_wv
\]
has the opposite sign in the limit. Hence failure of
\eqref{eq:signs} in this case means that all coefficients vanish.
When both \(H_i\) are positive and \eqref{eq:signs} fails, choose
\(\sigma\in\{1,-1\}\) so that \(\sigma\lambda T_wv\ge0\)
for every \(w\). In the all-zero case use either sign. Then
\[
       |\lambda U_w(e+\sigma v)|\ge |h_w|,\qquad
       |z^* U_w(e+\sigma v)|=|d_w| .
\]
Their maximum is at least one by \eqref{eq:balance}.
Let \(\pi\) project onto the retained block and take \(x_0\)
equal to \(e+\sigma v\) there and zero elsewhere. The coordinates
after the block stay zero, so \(\pi A_wx_0=U_w(e+\sigma v)\).
Consequently
\[
  \inf_w\|A_wx_0\|\ge
    \frac{1}{\max\{\|\lambda\pi\|_*,\|z^*\pi\|_*\}}>0 .
\]
No signal can give this state a rate below one. Thus \(F=L=1\),
and Theorem~\ref{thm:decision} gives a unit vector satisfying
\eqref{eq:witness}.

That unit vector need not lie on the line through \(x_0\).
For example, take \(A_0=\diag(6/5,1/2)\), \(A_1=A_0^{-1}\).
The two lines cross at the unique minimum \(p_*=1/2\), with \(L=1\).
For \(X=0,\ Y=1\) we have \(\lambda=e_1^{\mathsf T}\), \(v=e_2\)
and all the pairings vanish. For either \(x_0=(1,\pm1)^{\mathsf T}\),
every word leaves at least one coordinate of modulus at least one,
yet \(\|A_0x_0\|_2^2=169/100<2=\|x_0\|_2^2\).

\textbf{Step 2. Opposite translations.}
Assume \eqref{eq:signs}. It suffices to retain \(U_i\) and all
outside diagonal entries, setting the remaining off-diagonal
entries to zero. Indeed this block diagonal pair is a limit of
simultaneous similarities. In the block ordering, with each outside
coordinate separate, conjugate by
\(\diag(\epsilon^{s-1}I,\epsilon^{s-2}I,\ldots,I)\) for \(s\)
blocks and let \(\epsilon\downarrow0\). Upper
semicontinuity in \eqref{eq:finite} bounds the original \(F\)
by that of the limit, and \eqref{eq:uppertri} preserves \(L\).

Use coordinates \((t,s,1)\) in the retained block after dividing
by the last component, with \(s\) the intervening vector, possibly
empty. The maps of \(s\) under \(T_X,T_Y\) have linear parts of
spectral radius less than one. By replacing \(X,Y\) by powers we
can ensure that both linear parts have norm below one without
changing \(\lambda,v\). We can then choose a closed ball \(B\)
for \(s\) that both affine maps send into its interior.
By the sign condition there are two products \(P_+,P_-\) of the
\(T_i\) with \(\alpha_+=\lambda P_+v>0>\lambda P_-v=\alpha_-\).
For a product \(P\) of normalized matrices write \(H(P)\) for
its first diagonal entry.

For any small \(\delta>0\) we can choose fixed products \(R_\pm\)
and arbitrarily large common integers \(u,n\) so that
\begin{equation}\label{eq:tune3}
       W_\pm=T_X^u P_\pm T_Y^n R_\pm,\qquad
                         1\le H(W_\pm)\le1+\delta .
\end{equation}
Indeed put \(\xi=\log |H_0|/\log(1/|H_1|)\).
Choose a large integer \(j\) with \(j\xi-\lfloor j\xi\rfloor\)
arbitrarily small, using multiples of the denominator for rational
\(\xi\) and density modulo one otherwise. Complete the counts in
each \(P_\pm\) to \(2j,2\lfloor j\xi\rfloor\) by the letters of
\(R_\pm\). The two counts are even and the resulting products
satisfy \(1\le H(P_\pm)H(R_\pm)\le\sqrt{1+\delta}\).
For both products use the same large \(u\) and
\(n=\lfloor u\log H_X/\log(1/H_Y)\rfloor\).
Taking \(u\) so the fractional part in this formula is sufficiently
small gives \(1\le H_X^uH_Y^n\le\sqrt{1+\delta}\)
by the same argument. Both exponents tend to infinity.

For \(s\in B\), the new value of \(s\) after applying \(W_\pm\)
lies in \(B\) for large \(u,n\). Indeed the two initial products \(R_\pm\) have
bounded images of \(B\), the iterates of \(T_Y\) on \(s\)
converge uniformly there, and the iterates of \(T_X\) send the
resulting bounded set into \(B\). The new first coordinate is
\begin{equation}\label{eq:steer3}
       H(W_\pm)t+H_X^u(\alpha_\pm+o(1))
\end{equation}
uniformly for \(s\in B\) and all real \(t\). For the constant
term apply \eqref{eq:limits} to \(R_\pm(0,s,1)^{\mathsf T}\),
whose last coordinate is one. The coefficient of \(t\) is exact
by triangularity.

\textbf{Step 3. Returns.}
Take \(0<c<C\) so that \(c<|\alpha_\pm|<C\).
Choose \(\delta\) with \(4\delta H_X C<c/2\), then fix the
products in \eqref{eq:tune3} sufficiently long. The two translations
in \eqref{eq:steer3} have opposite signs and moduli between
\(cH_X^u\) and \(CH_X^u\).
Put \(D=2CH_X^u\). From \(|t|\le D,\ s\in B\), first use \(X\).
This gives \(|t|\le2H_X D\) since its translation is bounded on
\(B\). While \(|t|>D\), use the product in \eqref{eq:tune3}
with opposite translation. No such step crosses zero, and each
reduces \(|t|\) by at least
\[
                   cH_X^u-2\delta H_X D>cH_X^u/2.
\]
At most \(\lceil 8H_X C/c\rceil\) corrections are needed, since
the initial excess is at most \(2H_XD\). With \(u,n\) now fixed,
let \(J\) bound the number of letters per return. By
\eqref{eq:balance}, \(X\) contracts the last component by the
fixed factor \(|d_X|<1\), and each correction has multiplier
of modulus at most one. The same two bounds hold for every
outside coordinate. Indeed, for the fixed \(P_\pm,R_\pm\)
the ratio to the last diagonal modulus tends to zero by
\eqref{eq:dominance} as \(u,n\to\infty\).
Since \((t,s)\) is bounded at each return and the possible
intermediate products form a finite set, the rate is at most
\(|d_X|^{1/J}<1\).

If the last coordinate of the retained block is nonzero,
repetition of \(Y\) brings \((t,s)\) into \([-D,D]\times B\) by
\eqref{eq:limits}. Indeed the middle part of the fixed point \(v\)
is interior to \(B\), and we take \(D\) larger than the modulus
of its first coordinate. If the last coordinate of the block
is zero, repeat \(Y\) forever. On this invariant subspace
the product for \(Y\) has spectral radius below one by
\eqref{eq:dominance} and \eqref{eq:balance}.
This proves strict improvement.

\textbf{Step 4. Rational input.}
For a rational pair with the stated promise, we search over the
\(\binom d2\) index pairs. For each pair we approximate the two
affine lines and test for opposite slopes, a crossing in
\((0,1)\) and strict separation above all other lines there.
We run the tests in parallel with increasing precision. A pair
passing them determines the unique minimum. We then enumerate
rational frequencies on either side of that crossing until
\eqref{eq:dominance} holds for the corresponding words. The
inequalities compare products of unscaled rational diagonal
moduli, and squaring gives \(H_X>1\) and \(0<H_Y<1\).
The search terminates by the strict separation, without an
a priori word-length bound.

The \(T_i\), \(\lambda\) and \(v\) are rational, so we can
search for both signs in \eqref{eq:signs}. If some \(H_i<0\),
the span of \(T_wv\) is computed by starting from \(v\) and
adjoining images under both letters until the dimension stops
increasing. Testing whether \(\lambda\) annihilates this span
decides the comparison.
\end{proof}

The sign condition can hold even when every eigenvalue of each
matrix is positive. In this case the intermediate coordinate can
supply the sign change.

\begin{example}\label{ex:positive}
Take
\[
 A_0=\begin{pmatrix}2&0&0\\0&1/4&1/2\\0&0&1/2\end{pmatrix},
 \qquad
 A_1=\begin{pmatrix}1/2&-8&3/2\\0&1/4&0\\0&0&2\end{pmatrix}.
\]
The critical indices are \(1,3\) at \(p_*=1/2\), with \(L=1\).
Use \(X=0\), \(Y=1\), \(\lambda=(1,0,0)\),
\(v=(1,0,1)^{\mathsf T}\). Then \(\lambda v=1\) and
\(\lambda T_1 T_0v=-9/4\). Thus \(F<1\). Both consecutive
two-dimensional blocks have equal rates by \eqref{eq:uppertri},
since their minima occur at endpoints.
\end{example}

\subsection{The planar test and one arithmetic obstruction}

Suppose the planar pair has a common invariant real line.
In a basis starting on it, write
\[
               A_i=\begin{pmatrix}h_i&u_i\\0&d_i\end{pmatrix}.
\]
These pairs belong to both classes studied in
\cite[abstract]{CRS}, triangular families and pairs of planar
matrices. The erratum \cite{CRSe} requires nonzero diagonal entries
in their Theorem~4.4. Here we derive an entrywise rate comparison
from Theorem~\ref{thm:twocritical} and determine the additional
arithmetic test when scalar coordinates share the signal.

\begin{theorem}\label{thm:line}
For this invertible planar pair \(F(\A)<L(\A)\) if and only if,
after possibly exchanging the two letters,
\begin{equation}\label{eq:cross}
 \begin{gathered}
 |h_0|>\max(|h_1|,|d_0|),\qquad |d_1|>\max(|d_0|,|h_1|),\\
 A_0A_1\ne A_1A_0,\qquad \min_i\det A_i<0 .
 \end{gathered}
\end{equation}
When ordering the modes of \(\mathcal D\) in Section~\ref{sec:split},
keep each planar block together with all its scalar multipliers.
For \(r_{ij}>0\), we have \(F(\mathcal D)<L(\mathcal D)\) if and
only if one ordering satisfies \eqref{eq:cross} and, for every \(j\),
\begin{equation}\label{eq:arith}
      \log y\,\log(|d_0|/r_{0j})
      +\log x\,\log(|d_1|/r_{1j})>0,\qquad
      x=|h_0/d_0|,\quad y=|d_1/h_1|.
\end{equation}
\end{theorem}

\begin{proof}
By \eqref{eq:uppertri}, strict improvement in the plane requires
the two nonconstant lines to cross at an interior minimum, exactly
the first two inequalities in \eqref{eq:cross}. Under this condition
the frequency is \(p_*=\log x/(\log x+\log y)\).
If the matrices commute, letter counts determine the product,
so \(h=1\) and Proposition~\ref{prop:volume} gives \(F=L\).
Otherwise the affine maps on the coordinate \(t\) of
\((t,1)^{\mathsf T}\) have distinct fixed points. After translating
and rescaling \(t\), they are
\[
            t\longmapsto(h_0/d_0)t,\qquad
            t\longmapsto(h_1/d_1)t+1 .
\]
When both linear coefficients are positive, multiplying the
individual matrices by suitable signs gives nonnegative matrices
without changing either rate. Hence \(F=L\). With a negative
coefficient take
\(X=00,Y=11\) in Theorem~\ref{thm:twocritical}. The row
\(\lambda=(1,0)\) is nonzero on the vector
\(v=(1/(1-h_1/d_1),1)^{\mathsf T}\), giving strict improvement.

With the scalar coordinates included, strict improvement of \(\mathcal D\)
requires \(F(\B)<1\) by Theorem~\ref{thm:split}. Under this
condition the planar test just proved, applied to \(\B\), gives
\(x,y>1\) in a suitable order. We use this order also for
the scalar multipliers. For a word of frequency \(p\),
\[
           \frac{\log\|B_w\|}{|w|}
           \ \ge\ \tfrac12|(1-p)\log x-p\log y|
\]
by its diagonal entries. Thus \(\bal=\{p_*\}\).
The function \(T\) is affine and \eqref{eq:split} requires
precisely strict improvement of \(\A\) and
\(\max_j b_j(p_*)<a(p_*)\). Conversely, strict improvement in the plane
already implies \(F(\B)<1\). Since
\(a(p_*)=(1-p_*)\log|d_0|+p_*\log|d_1|\), this proves
\eqref{eq:arith}.
\end{proof}

For rational planar input we can find a common real invariant
line whenever the matrices do not commute and such a line exists.
Indeed, put \(J=A_0A_1-A_1A_0\). If \(J=0\) then \(F=L\).
If \(J\ne0\), any common line is contained in \(\ker J\).
When \(J\ne0\) and \(\det J=0\), this kernel is a rational line.
Taking the commutator of the Cayley--Hamilton identity for \(A_i\)
with the other matrix gives \(A_iJ+JA_i=(\operatorname{tr}A_i)J\).
Thus both matrices preserve the kernel, and \eqref{eq:cross}
can be checked in a rational basis.

The arithmetic in \eqref{eq:arith} is intrinsic to this class.
Consider the strict comparison
\begin{equation}\label{eq:logs}
        \frac{\log u}{\log x}<\frac{\log v}{\log y},
             \qquad x,y,u,v\in\Q,\quad x,y,u,v>1 .
\end{equation}

\begin{prop}\label{prop:arithmetic}
A decision procedure for \eqref{eq:logs} decides strict improvement
on the rational block pairs of Theorem~\ref{thm:line}, using at
most one comparison per scalar coordinate. Conversely the block
problem with just one scalar coordinate and planar determinants
of modulus one suffices to decide \eqref{eq:logs}.
\end{prop}

\begin{proof}
If the two terms of \eqref{eq:arith} have opposite signs, invert
the rational argument with negative logarithm and divide by
\(\log x\log y\). This gives \eqref{eq:logs}, up to an exchange
of roles. All other signs are immediate. Conversely put
\[
 A_0=\diag(-x,1/x),\qquad
 A_1=\begin{pmatrix}1/y&y\\0&y\end{pmatrix},
 \qquad r_{01}=u,\quad r_{11}=1/v .
\]
Here \eqref{eq:cross} holds, and the \(x,y\) of \eqref{eq:arith}
are the squares of the inputs. The two terms involving
\(\log x\log y\) cancel, leaving exactly \eqref{eq:logs}.
\end{proof}

Proposition~\ref{prop:arithmetic} reduces the decision problem
to a comparison whose delicate case is exact equality. We use
the following external result of OpenAI \cite{FE}. If the pairs
\((\xi_0,\xi_1)\) and \((\eta_0,\eta_1)\) in \(\mathbb C\)
are each linearly independent over \(\Q\), at least one of the
four numbers \(e^{\xi_i\eta_j}\) is transcendental over \(\Q\).
Only the case of real pairs is needed here.

Sutherland \cite[FourExponentials]{FS} reports independent checks
of the Lean proof of this statement. The exact declaration in
the solution module linked in \cite{FE} is
\nolinkurl{OAI.NumberTheory.Transcendence.Exponential.four_exponentials_conjecture}.
These checks cover the external theorem alone.

\begin{cor}\label{cor:algorithm}
Using this four-exponentials result, equality and strict improvement
are decidable on the rational block pairs of Theorem~\ref{thm:line}.
\end{cor}

\begin{proof}
Proportionality of the prime exponent vectors determines whether
\(\log x/\log y\) is rational and gives its value in that case.
If it is \(a/b\), equality of the ratios in \eqref{eq:logs}
is equivalent to \(u^b=v^a\). Otherwise \(\log x,\log y\)
are linearly independent over \(\Q\). If the two ratios had
a common irrational value \(\alpha\), then \(1,\alpha\) would
also be independent over \(\Q\), yet
\[
    \exp(\log x)=x,\quad\exp(\log y)=y,\quad
    \exp(\alpha\log x)=u,\quad\exp(\alpha\log y)=v
\]
would all be rational. Thus by four exponentials a common value
must be rational.
We can therefore test equality by the same prime vector method
on \(u,x\) and \(v,y\). In the unequal case rational interval
approximations to the logarithms eventually separate the ratios.
\end{proof}

\subsection{An optimal pair inside a larger planar family}

A third mode can give a strict advantage even when every pair
has equal rates. Suppose we are given a noncommuting pair
attaining the full open-loop rate \(L\) at an interior diagonal
crossing. Under this hypothesis we can test whether the other
modes change the answer by solving linear inequalities in one
real variable.

\begin{prop}\label{prop:raycone}
Suppose an invertible upper triangular planar family has two
noncommuting modes satisfying the diagonal inequalities of
\eqref{eq:cross}, whose lower spectral radius equals that of the
family. If either of the two determinants is negative, then
\(F<L\). Otherwise use the coordinate change in the proof of
Theorem~\ref{thm:line} to write the two affine maps as
\(E(t)=x t,\ C(t)=t/y+1\), \(x,y>1\).
Write every mode in this coordinate as
\(t\mapsto\lambda_i t+d'_i\). Then \(F=L\) exactly when all
these maps preserve a common half-line \([r,\infty)\), that is,
when some \(r\in\R\) satisfies
\[
       \lambda_i>0,\qquad(\lambda_i-1)r+d'_i\ge0
                    \quad\text{for all }i .
\]
\end{prop}

\begin{proof}
If one determinant is negative, the specified pair has feedback
rate below \(L\) by Theorem~\ref{thm:line}. All its signals are
available to the full family.
An invariant half-line gives, after choosing individual signs,
the common invariant proper cone
\(\{(u,v):v\ge0,\ u\ge rv\}\), hence equality.
Suppose there is no such half-line. Every finite \(t\) can be
sent below zero. Indeed, in the presence of a decreasing map,
any \(t\ge0\) can first be made arbitrarily large by
\(C\) followed by powers of \(E\). If all maps are increasing,
a finite infimum of the forward orbit would be the endpoint of
an invariant half-line by continuity.

Once \(t<0\), write \(w=-t\). The maps \(E,C\) now act by
\(w\mapsto xw\) and \(w\mapsto w/y-1\). From \(w<1\) iterate
\(E\) until \(w\ge1\). Thereafter choose \(E\) for \(w<2y\),
\(C\) otherwise. This enters and preserves \([1,2xy]\).
Within this interval the runs of \(E\) have bounded length.
At each use of \(C\),
\((w/y-1)/w\le y^{-1}(1-1/(2x))\). Thus after \(n\) steps,
of which \(N_C\) use \(C\),
\[
  \frac{1}{2xy}\le\frac{w_n}{w_0}
   \le x^{n-N_C}y^{-N_C}\big(1-1/(2x)\big)^{N_C}.
\]
Since \(N_C\) grows at least linearly, the product
\(x^{n-N_C}y^{-N_C}\) of the linear coefficients grows exponentially.
After normalization to \(L=1\), \eqref{eq:balance} gives exponential
decay of the second coordinate. On the invariant line the mode inducing \(C\) contracts
by the factor \(y^{-\beta}\). The finite entrance transient may depend on
the initial state.
\end{proof}

For instance take
\[
       \diag(2,1/2),\qquad
       \begin{pmatrix}1/2&2\\0&2\end{pmatrix},\qquad
       M\begin{pmatrix}1&-1\\0&1\end{pmatrix}
                 \quad(M\ge1).
\]
All determinants are at least one and the first pair has \(L=1\).
All pairs give equality by Theorem~\ref{thm:line}, yet the translation
\(t\mapsto t-1\) preserves no such half-line. Thus even an arbitrarily
expensive mode, used only during entry, can give a strict advantage.

\subsection{A decision procedure in dimension three}\label{sec:threepositive}

Under the hypotheses of Theorem~\ref{thm:twocritical}, we can
decide \eqref{eq:signs} for a rational upper triangular pair of
order three with positive diagonals. The relevant words
distribute the zeros between successive ones as evenly as possible,
or put all zeros together. In the first case the limiting ratio
of zeros to ones can be irrational. The cost then involves an infinite
series for which we will need an arithmetic separation result.

\begin{theorem}\label{thm:threepositive}
For two rational upper triangular matrices of order three with
positive diagonals, equality and strict improvement are decidable.
The procedure uses four exponentials as in Corollary~\ref{cor:algorithm}
only to recognize a possible tie of the three diagonal rates.
Given two nonconstant critical lines at a unique interior minimum
with the third line strictly below, the procedure needs no such input.
\end{theorem}

\begin{proof}
We reduce the question to the signs of an affine function on an
interval, first for rational ratios of zeros to ones and then
for irrational ratios. We finish with the decision procedure.

\textbf{Step 1. The intervening coordinate.}
At an interior minimum with no constant critical line there must
be two critical lines of opposite slopes. If two such indices
are adjacent, their planar block has equal rates by
Theorem~\ref{thm:line}, with the same \(L\) as the whole pair.
Indeed one may set the coordinates after this block to zero and
project away earlier coordinates, giving \(F\) at least that of
the block. In particular a triple tie gives equality, since among three
nonzero slopes of both signs there is an adjacent pair of
opposite signs. The endpoint, nonunique and constant-line cases
give equality by \eqref{eq:uppertri}.

Only a crossing of the first and third lines with the second
strictly below can therefore give \(F<L\). Write \(h_i,d_i\)
for the original first and last diagonal entries. Check just
the two inequalities in the first line of \eqref{eq:cross},
allowing a permutation of the letters. They specify one
interior crossing at which the first line decreases and the
last increases. The determinant and commutator conditions
of the planar test do not apply to this coupled block.
If the crossing is absent, \(F=L\). Otherwise divide each
matrix by \(d_i\) to obtain the normalized diagonal triples
\[
             (a,r,1),\quad (b,s,1),\qquad
 a>1>b>0,\quad \nu=\frac{\log(1/b)}{\log a},\quad R=s r^\nu .
\]
At the crossing, the ratio of zeros to ones is
\(\nu=(1-p_*)/p_*\), where \(p_*\) is the frequency of ones.
The second line is below the other two precisely when \(R<1\).
Indeed the expression on the left of \eqref{eq:arith}, evaluated
with \(x=a,\ y=1/b\) and the original middle entries as the
scalar multipliers, is
\[
     \log(1/b)\log(1/r)+\log a\log(1/s)=-(\log a)\log R .
\]
When the terms have opposite signs we compare log ratios as in
the proof of Corollary~\ref{cor:algorithm}. For \(R\ge1\)
we have equality by the preceding alternatives. We henceforth
assume \(R<1\).

We can assume \(r\ne a\). Otherwise reverse the coordinate order
after transposing both matrices, and interchange the letters.
The new \(a,r\) are \(1/b,s/b\), distinct since \(s<b\).
To see why the comparison is preserved here, let \(J\) reverse
the coordinates. Each normalized product becomes
\(J T_w^{\mathsf T}J/H_w\) on the word read backwards with letters
exchanged. The new dominant words can be taken from \(Y,X\)
respectively, reversing and exchanging their letters. The new row
and column in \eqref{eq:limits} are \(v^{\mathsf T}J,J\lambda^{\mathsf T}\).
Thus the signs in \eqref{eq:signs} are unchanged.

In the affine chart \((t,y,1)^{\mathsf T}\) take coordinates so
that the maps are
\begin{equation}\label{eq:threechart}
 \begin{aligned}
          0:\quad &(t,y)\longmapsto (a t,\ r y+c),\\
          1:\quad &(t,y)\longmapsto (b t+u y+v_0,\ s y+d).
 \end{aligned}
\end{equation}
When \(r\ne1\) translate \(y\) to get \(c=0\). When \(r=1\)
we have \(s<1\), so translate to get \(d=0\).
The first coordinate can be taken to be a left eigenvector for
\(a\) in the first normalized mode, with leading coefficient one,
since \(a\ne r,1\). These changes are rational on rational inputs.
Set \(h=d\) for \(r\ne1\) and \(h=c\) otherwise.

\textbf{Step 2. The two numbers to compare.}
In a periodic word, count the zeros in a window of consecutive
groups \(0^{n_i}1\). We will express the translation of \(t\)
in terms of these counts. Distributing the zeros as evenly as
possible gives one endpoint \(M_*\). Putting all zeros in a
single run and letting the period grow gives the other,
\(M_\infty\). For a count \(n\ge0\) define
\[
   P(n)=
   \begin{cases}
     r^n,&r\ne1,\\
     (1-s)n,&r=1.
   \end{cases}
\]
Let \(G\) be the piecewise affine interpolant on \([1,\infty)\)
with knots \((a^n,P(n))\), affine between consecutive knots.
Put
\begin{equation}\label{eq:mechanical}
 \begin{aligned}
    M_*&=\sum_{j=1}^{\infty}s^{j-1}G(b^{-j}),\\
    M_\infty&=
     \begin{cases}
       0,&r=1,\\
       1/(1-s),&r\ne1,\ r<a,\ s<1,\\
       +\infty,&\text{otherwise}.
     \end{cases}
 \end{aligned}
\end{equation}
The knots used at \(j\) have indices within one of \(j\nu\).
The summand is \(O(R^j)\) for \(r\ne1\) and \(O(j s^j)\)
for \(r=1\), so the series converges. Let \(I\) be the closed
interval between these values, unbounded above if necessary.
Our test is
\begin{equation}\label{eq:bothends}
         F<L\quad\Longleftrightarrow\quad
       D(M)=v_0+uh M\ \text{takes both signs for finite } M\in I .
\end{equation}
In particular a zero at a finite endpoint alone does not give a
strict improvement.

\textbf{Step 3. Periodic words.}
Suppose \(\nu\) is rational. Consider words containing \(m_1>0\)
ones and \(\nu m_1\) zeros. Their multiplier on \(t\) is one and
their multiplier on \(y\) is \(R^{m_1}<1\). Start \(y\) at its
unique periodic value. The sign of the net translation of \(t\)
is independent of the position chosen to start the period, as a
cyclic permutation rescales the translation by a positive factor.

Strict improvement is equivalent to having translations of both
signs among these periods. Indeed, on repeating such a period \(n\)
times from the vector \(v\) of \eqref{eq:limits}, the middle component
approaches its periodic orbit geometrically. The value of the row
\(\lambda\) is \(n\) times the translation plus \(O(1)\).
Conversely the words \eqref{eq:tune3} can be taken with exact
multiplier one when \(\nu\) is rational, by using multiples of
the denominators in both choices. The middle coordinate has a
fixed point in the ball used in Step~2 of
Theorem~\ref{thm:twocritical}, since its affine map preserves the
ball and has slope less than one. Formula~\eqref{eq:steer3} gives
the two required signs there.

End the period at a one and number the ones \(1,\ldots,m_1\).
Let \(n_i\) count the zeros immediately preceding the \(i\)th one,
and let \(y_i\) be the value of \(y\) just before that one.
The suffix following it multiplies \(t\) by \(W_i\), where
\[
      W_i=\prod_{\ell=i+1}^{m_1}(b a^{n_\ell}),\qquad W_{m_1}=1 .
\]
Extend \(n_i,y_i,W_i\) periodically. The number of zeros in
the last \(j\) groups ending at the \(i\)th one is
\(N_{ij}=\sum_{l=0}^{j-1}n_{i-l}\).
With \(\langle z_i\rangle=\sum_i W_i z_i/\sum_i W_i\) over one period,
\begin{equation}\label{eq:weighted}
     \frac{W_{i-j}}{W_i}=b^j a^{N_{ij}},\qquad
                \langle a^{N_{ij}}\rangle=b^{-j}.
\end{equation}
Iteration of the middle coordinate gives
\begin{equation}\label{eq:middle}
        y_i=h\sum_{j\ge1}s^{j-1}P(N_{ij}).
\end{equation}
For \(r\ne1\) use \(y_i=r^{n_i}(s y_{i-1}+d)\).
For \(r=1\) use \(y_i=s y_{i-1}+c n_i\) and sum the geometric
tails of the partial sums \(N_{ij}\).
By \eqref{eq:threechart} the translation divided by \(\sum_i W_i\)
is \(D(M)\), with
\(M=M(w)=\sum_{j\ge1}s^{j-1}\langle P(N_{ij})\rangle\)
for the periodic word with period \(w\).

The interpolant \(G\) is convex for \(r<1\) or \(r>a\),
and concave for \(1\le r<a\). Indeed its successive slopes
are proportional to \((r/a)^n(r-1)\) for \(r\ne1\), and to
\(a^{-n}\) otherwise. Jensen's inequality in \eqref{eq:weighted}
gives \(M\ge M_*\) in the convex case and \(M\le M_*\) in the
concave case. The other bound follows from \(P(n)\le1\) for
\(r<1\), \(P(n)\ge1\) for \(r>1\), and \(P(n)\ge0\) for \(r=1\),
whenever \(M_\infty\) is finite.

The sequence
\begin{equation}\label{eq:even}
       n_i=\lfloor i\nu\rfloor-\lfloor(i-1)\nu\rfloor
\end{equation}
attains \(M_*\), since \(N_{ij}\) takes only the two neighboring
integer values at \(j\nu\). For \(w=0^{\nu m_1}1^{m_1}\) we have
\(M(w)\to M_\infty\) as \(m_1\to\infty\) through multiples of
the denominator of \(\nu\). Indeed \(W_i=b^{m_1-i}\) for
\(1\le i\le m_1\). For fixed \(j<m_1\), only the first \(j\)
ones have \(N_{ij}\ne0\), with value \(\nu m_1\) there.
For \(r<a\) their weighted contribution tends to zero as
\(m_1\to\infty\), since \(b r^\nu<1\), also with a linear
factor in the case \(r=1\). If \(s<1\) the series is dominated
by the summable bounds \(s^{j-1}\) for \(r<1\) or
\(s^{j-1}G(b^{-j})\) for \(1\le r<a\).
If \(s\ge1\), then \(r<1\) and even the limits of the partial
sums are unbounded as their length grows. For \(r>a\) the first
term alone diverges. This proves \eqref{eq:bothends} at rational
\(\nu\).

\textbf{Step 4. An irrational ratio of zeros to ones.}
Suppose \(\nu\) is irrational and \(D\) has one weak sign on
\(I\). Perturb \(v_0\) slightly in that direction, choosing
either sign if \(D\) vanishes identically. For each fixed
perturbation choose rational \(\nu_j\) sufficiently close to
\(\nu\) and put \(b_j=a^{-\nu_j}\). The sign persists since
\(M_\infty\) is unchanged and \(M_*\) is continuous by locally
uniform convergence of the series for \(s r^\nu<1\).
If \(I\) is unbounded the coefficient of \(M\) in \(D\)
is unchanged. Let the perturbations tend to zero and
\(\nu_j\to\nu\).

These approximating matrices need only be real. Step~3 uses
rationality of the frequency ratio alone. Restore the last
diagonal multipliers by \eqref{eq:balance}, keeping \(\beta\)
fixed. The resulting pairs have \(L_j=1\) and \(F_j=1\)
by Step~3, and converge to the pair scaled to \(L=1\).
By \eqref{eq:finite}, \(F\ge\limsup_j F_j=1\), giving equality.

Conversely suppose \(D\) takes both signs. We show that both
occur in \eqref{eq:signs}, taking the row and column there in the
coordinates of \eqref{eq:threechart}. Since \(D\) is affine and takes
both signs, \(D(M_*)\ne0\). To obtain its sign, let \(w\) be the
first \(m_1\) groups \(0^{n_i}1\) of \eqref{eq:even}. The full
multiplier on \(t\) and the suffix multipliers \(W_i\) are in
\([1/a,a]\). On the two-sided sequence \eqref{eq:even},
\(|N_{ij}-j\nu|\le1\), so uniformly in \(i,m_1\),
\[
  s^{j-1}P(N_{ij})\le
  \begin{cases}
     s^{-1}\max(r,1/r)R^j,&r\ne1,\\
     (1-s)(1+j\nu)s^{j-1},&r=1 .
  \end{cases}
\]
These bounds are summable since \(R<1\) and \(s=R\) when \(r=1\).
Thus \eqref{eq:middle} gives a bounded solution on the two-sided
sequence. The error from the actual initial
condition in \(v\) is \(O(R^{i-1})\) just before the \(i\)th one,
because the multiplier is \(s^{i-1}r^{\lfloor i\nu\rfloor}\). For each fixed \(j\),
\(\langle a^{N_{ij}}\rangle\to b^{-j}\) over these groups.
Indeed the first identity in \eqref{eq:weighted} holds on extending
the suffix weights by the same ratios to all integer indices.
These extended weights are still bounded between \(1/a\) and \(a\),
and shifting the summation by \(j\) changes only \(2j\) boundary
terms. The two possible values of \(N_{ij}\) thus give
\(\langle P(N_{ij})\rangle\to G(b^{-j})\).
The same summable bounds hold for the weighted averages because
the weights are positive. Passing to the limit in the sum gives
\[
              \lambda T_w v\Big/\sum_i W_i\ \longrightarrow\ D(M_*).
\]
Indeed the accumulated error in \(y_i\), the initial first
coordinate and the final middle coordinate contribute only
\(O(1)\) to the numerator, while \(\sum_i W_i\ge m_1/a\).

For the sign opposite to \(D(M_*)\), use \(w=0^l1^n\) with \(l=\lfloor n\nu\rfloor\),
taking \(n\to\infty\) along a sequence with \(H=a^l b^n\to1\)
from below. The affine map induced by \(w\) on the middle
coordinate has multiplier \(s^n r^l\to0\). Starting at its
fixed point \(y^\circ\), write \(Y_i\) for the middle coordinate
just before the \(i\)th one, \(1\le i\le n\). For \(r\ne1\) we have
\[
        y^\circ=\frac{d\sum_{j=0}^{n-1}s^j}{1-s^n r^l},
 \qquad Y_i=s^{i-1}r^l y^\circ+d\sum_{j=0}^{i-2}s^j .
\]
For \(r=1\), \(Y_i=c l s^{i-1}/(1-s^n)\).
The translation starting at \(t=0\) and \(y=y^\circ\) is
\[
                    Z=\sum_{i=1}^n b^{n-i}(v_0+uY_i).
\]
If \(M_\infty\) is finite, \(y^\circ\) stays bounded and
\(Z\to D(M_\infty)/(1-b)\). In fact
\(r^l\sum b^{n-i}s^{i-1}\le n r^l\max(b,s)^{n-1}\to0\)
by \(r<a\) and \(R<1\), even with a further factor \(l\) when
\(r=1\). If \(M_\infty=\infty\), then \(ud\ne0\) and all \(Y_i\)
have the sign of \(d\). For \(r>a\) the term \(b^{n-1}Y_1\)
diverges in modulus. For \(s\ge1\), \(Y_n\) diverges in modulus.
Thus \(|Z|\to\infty\) with sign \(ud\), and
\(|y^\circ|=O(1+|Z|)\) since \(y^\circ=sY_n+d\).
For each fixed such word, its iterates from \(v\) converge in
the chart to \((Z/(1-H),y^\circ)\). The row \(\lambda\) there has value \(Z/(1-H)+O(1+|Z|)\)
since \(\lambda e=1\). For large \(n\) the first term has
the required sign and dominates, as \(H\uparrow1\) along a
subsequence. Fix such a word and then repeat it sufficiently
often to obtain that sign in \eqref{eq:signs}.
Theorem~\ref{thm:twocritical} proves \eqref{eq:bothends}.

\textbf{Step 5. Exact data.}
Return now to rational matrix entries. Proportionality of the
prime exponent vectors of \(1/b,a\) detects rational \(\nu\). If
\(\nu=p/q\) in lowest terms, grouping by residues modulo \(q\)
gives geometric series of ratio \(s^q r^p\) in \eqref{eq:mechanical},
with an additional linear factor in the summation index when
\(r=1\). Thus both endpoints are rational or infinite.
For irrational \(\nu\), Lemma~\ref{lem:irrational} in
Appendix~\ref{sec:arithmetic} shows \(M_*\notin\Q\). If \(uh=0\)
then \(D\) is constant and \(F=L\). Otherwise \(D(M_*)\ne0\),
so rational interval estimates eventually give its sign. At
a finite \(M_\infty\) we use rational arithmetic, including
the possibility of zero. At an infinite endpoint the eventual
sign is that of \(uh\). The knot indices are found by comparison of
rational powers. For \(r\ne1\) each summand is at most
\(s^{-1}\max(r,1/r)R^j\), and for \(r=1\) use
\(s^{j-1}(1-s)(1+j\nu)\). A rational upper bound for \(R\)
strictly below one is found by successive approximation.
This completes the decision procedure.
\end{proof}

For a rational pair satisfying the hypotheses of
Theorem~\ref{thm:twocritical}, suppose exactly one coordinate
intervenes between the two critical indices and the three
corresponding diagonal entries have the same sign within each
mode. The comparison is then decidable as well. Multiplying
each mode by its common sign on these three entries leaves the
rates unchanged, and \eqref{eq:signs} uses only this rational
three-dimensional block.

We illustrate the distinction between the two types of frequency
by varying the upper right entry of the second matrix.

\begin{example}\label{ex:endpoints}
In Example~\ref{ex:positive} replace \(3/2\) by \(z\).
Here \(a=4,\ b=1/4,\ r=1/2,\ s=1/8\).
Translating the fixed point \(2\) of \(y\mapsto y/2+1\)
to zero gives \(d=-7/4,\ u=-4,\ v_0=z/2-8\).
The two endpoint values in \eqref{eq:mechanical} are \(8/15\)
and \(8/7\). Hence \(F<L\) exactly for \(0<z<128/15\).

In contrast, for
\[
 A_0=\diag(4,1/3,1),\qquad
 A_1=\begin{pmatrix}1&-1&z\\0&1/4&1\\0&0&3\end{pmatrix}
\]
we have \(\nu=\log 3/\log 4,\ r=1/3,\ s=1/12\).
Now \(D(M)=z/3-M/9\) and \(M_\infty=12/11\).
Since \(G(b^{-1})<1\), one has \(M_*<12/11\).
Thus \(F<L\) exactly for \(M_*/3<z<4/11\).
The left endpoint is irrational by Lemma~\ref{lem:irrational}.
\end{example}

\section{Undecidability with fixed positive diagonals}\label{sec:trihard}

Theorem~\ref{thm:threepositive} settles the first assertion of
Theorem~\ref{thm:tri}. To prove the remaining assertions, we
encode signs in triangular products. For any finite family of
invertible upper triangular matrices with diagonal entries
\(a_{ij}=(A_i)_{jj}\), the argument for \eqref{eq:uppertri} gives
\[
       \log L=\min_{p\in\Delta}\max_j\sum_i p_i\log|a_{ij}|,
\]
where \(\Delta\) is the probability simplex of letter frequencies.
For rational input we can compute \(L\) to arbitrary precision
using a finite mesh and a Lipschitz bound from the diagonal logarithms.

The rational constructions below start with \(L=1\).
In Section~\ref{sec:six} we also scale a family to integer
entries, giving \(L=D\) for a fixed integer \(D>1\).
In both cases \(F<L\) is c.e.\ by Section~\ref{sec:complexity}. For the lower bounds
we use squares of integer differences in dimension six and
polynomials in subsequence counts for two modes.

\subsection{An encoding in six dimensions}\label{sec:six}

Rote \cite[Sections~8.1.1 and~8.3, (17)--(20)]{Rote} describes
a six-dimensional construction due to Claus. It tests equality
of two strings by the sign of one minus the square of an integer
difference. We use a negative sign for equality and include the
boundary strings in the test. To compare rates, we must also
preserve the sign restriction in the absence of a solution under
arbitrary interleavings with two control matrices. We scale the
matrices to keep \(L=1\) and confine all input dependence to two
entries without changing the diagonals.

\begin{theorem}\label{thm:positive}
For a fixed finite number of invertible upper triangular rational
matrices of order six with fixed positive diagonals and \(L=1\),
strict improvement is c.e.-complete. All entries can be fixed
except two in one column of one mode. There is also a fixed
integer \(D>1\) for which the same hardness holds on integer
matrices with \(L=D\).
\end{theorem}

\begin{proof}
\textbf{Step 1. A scalar sign.}
Use a fixed machine that accepts exactly when \(\varphi_e(0)\)
halts, so the input problem is \(\mathrm{Halt}_0\).
In the encoding \eqref{eq:history} omit the initial tile
\((Z,C_e)\) and start at the configuration \(C_e\) of this machine.
All remaining tiles are fixed. We use the digit convention in
\eqref{eq:tiles} without the replacement \eqref{eq:reset}.
Splitting at separators as in \eqref{eq:history}, an accepting
history exists exactly when
\[
                         X(w)\#H=\# C_eY(w)
\]
for some word of tiles. Write \(b=B^2\), \(a=[\#H]\), and set
\[
 \begin{gathered}
     V(x,y)=(x^2,xy,x,y^2,y,1)^{\mathsf T},\qquad
     v=V(1,N(\# C_e)),\\
     \lambda V(x,y)=\big((b x-y+a)^2-1/2\big)/b^2 .
 \end{gathered}
\]
Here \(\lambda\) is the row of polynomial coefficients in this
basis. For each ordinary tile let \(D_i\) act by
\[
 D_i V(x,y)=
 V\big(B^{|x_i|}x+[x_i],B^{|y_i|}y+[y_i]\big).
\]
Expansion gives an upper triangular integer matrix with positive
diagonal, first entry \(b^{|x_i|}\) and last entry one. Thus
\(\lambda D_wv<0\) exactly on accepting histories, and otherwise
\(\lambda D_wv\ge1/(2b^2)\). In particular \(\lambda v>0\).

\textbf{Step 2. Preserving the sign on all words.}
Let \(e_1\) be the first basis vector and \(\omega\) the last
coordinate row. In addition to the \(D_i\) use
\[
       X=I+(b-1)e_1\lambda,\qquad
       Y=b^{-1}I+(1-b^{-1})v\omega .
\]
For each normalized matrix \(T\), let \(H(T)\) be its first
diagonal entry. We have \(T e_1=H(T)e_1\)
and \(\omega T=\omega\), with \(H(T)>0\). Use the actual
matrices \(H(T)^{-1/2}T\), rational since each \(H(T)\) is an
integer power of \(b=B^2\). This rule respects products. The first
and last diagonal entries of each actual product have product
one. Since \(H(X)H(Y)=1\), the actual product for \(XY\) equals
\(XY\) itself, with diagonal \((1,1/b,1/b,1/b,1/b,1)\).
Its spectral radius is one, so \(L=1\) by \eqref{eq:spectral}.

In the absence of a history, the convex set
\[
       \operatorname{conv}\{D_wv:w\text{ a tile word}\}
                          +[0,\infty)e_1
\]
is invariant under every normalized matrix. The \(D_i\) preserve
it by construction. On this set \(X\) adds a nonnegative multiple
of \(e_1\), since \(\lambda e_1=1\). The matrix \(Y\) takes a convex
combination with \(v\). Thus \(\lambda T v>0\) for every mixed
product \(T\). On \(e_1+v\) the two functionals \(\lambda,\omega\)
after actual scaling have values at least \(\sqrt{H(T)}\) and
\(1/\sqrt{H(T)}\), respectively. This gives \(F=1\).

\textbf{Step 3. Feedback given an accepting word.}
Take \(P_+=I\) and \(P_-=D_w\) for an accepting word. For
\(P=P_\pm\) write \(H(P)=b^s\), \(s\ge0\). Use
\[
                      W_P=X^n P Y^{n+s},\qquad H(W_P)=1 .
\]
On \((t,\xi,1)^{\mathsf T}\) for bounded \(\xi\) its first
coordinate is \(t+b^n\lambda P v+O(1)\) and its middle coordinates
are those of \(P v\) up to \(O(b^{-n})\), uniformly in \(t\).
Indeed \(Y^j=b^{-j}I+(1-b^{-j})v\omega\) and
\(X^n=I+(b^n-1)e_1\lambda\). Choose a ball containing the
middle coordinates of \(v,P_+v,P_-v\) in its interior.
For large \(n\) both corrections map this ball into itself,
and \(X\) leaves the middle coordinates unchanged.
The two corrections have translations of opposite signs, with
moduli between \(c b^n\) and \(C b^n\) for fixed \(0<c<C\).
After one \(X\) from \(|t|\le2Cb^n\), we have \(|t|\le4Cb^{n+1}\).
We choose the translation with sign opposite to that of \(t\)
whenever \(|t|>2Cb^n\). Each correction moves the first coordinate
toward zero by at least \(c b^n\) without crossing it.
The return length is bounded, the actual last multiplier is
\(b^{-1/2}\), and \((t,\xi)\) stays bounded at returns. Repeating
\(Y\) brings the state into the prescribed region if its last
coordinate is nonzero. The same repetition gives rate \(b^{-1/2}\)
on the hyperplane \(\ker\omega\). Thus \(F<1\).

Only the last column of \(Y\) varies. In \(v\) the second and fifth
components coincide. Conjugating all matrices by the fixed upper
triangular shear subtracting the fifth coordinate from the second
leaves only the fourth and fifth entries of that column variable.
This proves hardness at \(L=1\). The denominators of the actual
matrices divide a common integer \(D>1\) independent of \(e\).
Multiplying all modes by \(D\) gives integer matrices with
open-loop rate \(D\) and feedback rate \(DF\), preserving the
comparison. The search for a finite cover at the prescribed
open-loop rate gives c.e.\ membership in either version.
\end{proof}

\subsection{Two upper triangular generators}

When \(H_0,H_1>0\) in Theorem~\ref{thm:twocritical}, testing
whether \(\lambda T_wv\) takes both signs in \eqref{eq:signs}
still involves arbitrary words.
We now show that in sufficiently large fixed order this search
cannot be replaced by a decision algorithm. The proof also gives
a distinction between integer and rational parameters even when
the input is a single exact number.

\begin{theorem}\label{thm:binarysign}
There are two invertible upper triangular rational matrices of
fixed order, with fixed positive diagonals and \(L=1\), for which
strict improvement is c.e.-complete as two integer entries of one
row vary. There are just two critical indices, both with nonconstant
lines at a unique interior minimum. For every fixed
invertible upper triangular pair with this type of minimum, varying just
one off-diagonal entry over the integers gives a decidable set
of parameters. The latter assertion is nonuniform in the fixed
entries.
\end{theorem}

\begin{proof}
We first encode a polynomial test by counting subsequences. We
then show how a product with a prescribed sign can be detected
by two triangular matrices. Finally we treat the one-entry case.

\textbf{Step 1. A sign invariant under end padding.}
By the Davis--Putnam--Robinson--Matiyasevich theorem \cite{DPRM}
each c.e.\ relation on nonnegative integers is the projection
of the zeros of an integer polynomial over the same domain.
In particular there is a fixed polynomial \(p\) in \(k\ge2\)
variables such that
\[
  e\in\mathrm{Halt}_0\quad\Longleftrightarrow\quad
       \exists n_2,\ldots,n_k\in\N,\quad p(e,n_2,\ldots,n_k)=0 .
\]
For binary words \(\xi,w\), let \(N_\xi(w)\) count occurrences of
\(\xi\) as a subsequence of \(w\) at strictly increasing positions.
Put \(C=N_{(10)^k}(w)\), \(D=N_{(10)^{k+1}}(w)\) and
\(C_i=N_{(10)^i\,0\,(10)^{k-i}}(w)\) for \(1\le i\le k\).
The pattern for \(C_i\) doubles the \(i\)th zero of \((10)^k\).
Leading zeros and trailing ones leave \(C,D,C_i\) unchanged.

After deleting such end letters the word has the form
\(1^{b_1}0^{a_1}\cdots1^{b_r}0^{a_r}\), with positive lengths,
allowing \(r=0\). When \(r=k\) a copy of \((10)^k\) must choose
one position from each run. Thus
\[
           C=\prod_{i=1}^k a_i b_i,\qquad 2C_i=C(a_i-1).
\]
Set \(h=\max(1,\deg p)\). Expand
\(Q=C^h p(2C_1/C,\ldots,2C_k/C)\) as a polynomial before
evaluation, so that it is defined even at \(C=0\). Put
\begin{equation}\label{eq:subsequence}
 f_e(w)=Q^2+(2C_1-eC)^2+C^2 D^2-C^2/2 .
\end{equation}
If \(r<k\) then \(C=0\), and if \(r>k\) then \(D\ge1\).
Consequently a negative value is possible precisely at \(r=k\)
with \(a_1-1=e\) and \(p(a_1-1,\ldots,a_k-1)=0\).
Indeed any nonzero integer error at \(r=k\) contributes at least
\(C^2\). Every choice of these nonnegative arguments is possible.
Positive values always occur by taking \(r>k\).

There are fixed upper unitriangular integer matrices \(U_0,U_1\),
a fixed column \(u\) and a row \(\rho_e=\rho_0+e\rho'+e^2\rho''\)
such that \(f_e(w)=\rho_e U_wu\).
To evaluate \eqref{eq:subsequence} we keep one count for each
prefix of the patterns defining \(C,D,C_i\).
We have \(N_\varnothing(w)=1\) and \(N_\xi(\varnothing)=0\) for \(\xi\ne\varnothing\).
For bits \(a,b\), we update the count of each prefix \(\xi a\)
from the old counts by
\[
 N_{\xi a}(wb)=N_{\xi a}(w)+\mathbf1_{\{a=b\}}N_\xi(w).
\]
With longer prefixes first, the updates are upper unitriangular.
Tensor products represent products of counts, and direct
sums represent linear combinations with coefficients in the final
row. This proves the stated representation with rational rows.
For a related use of polynomial encodings in probabilistic automata
on restricted languages see \cite[Section~3.1]{Bell}. Here \eqref{eq:subsequence}
tests the sign on unrestricted binary words.

\textbf{Step 2. The two modes.}
Use \(A_0=T_0/4\), \(A_1=4T_1\), where
\begin{equation}\label{eq:twobits}
 T_0=\begin{pmatrix}
 16&0&0\\0&2U_0&u\\0&0&1
 \end{pmatrix},\qquad
 T_1=\begin{pmatrix}
 1/16&\rho_e&0\\0&U_1/4&0\\0&0&1
 \end{pmatrix}.
\end{equation}
The two exterior diagonal rates meet at frequency \(1/2\) and
value one. The interior diagonal entries are \(1/2,1\) in the
two modes, giving rate \(1/\sqrt 2\) there. Thus \eqref{eq:uppertri}
gives \(L=1\) and the asserted critical indices.

Write \(e_1,e_d\) for the first and last basis vectors. We show that
the numbers \(s(w)=e_1^{\mathsf T}T_w e_d\) take both signs exactly
when \(f_e\) does. Write
\(H(w)=(T_w)_{11}=16^{\#0(w)-\#1(w)}\) and
\(b(w)=2^{\#0(w)}4^{-\#1(w)}\), using the letter counts in \(w\).
In any contribution to \(s(w)\), the
passage from the last coordinate to the middle occurs at a zero,
and that from the middle to the first at a later one. Hence
\begin{equation}\label{eq:substring}
             s(w)=\sum_{w=l\,0\,v\,1\,r} H(r)b(v)f_e(v).
\end{equation}
All weights are positive. Conversely for any fixed \(w\),
\begin{equation}\label{eq:padding}
 \lim_{n\to\infty}\frac{s(0^n w1^n)}{2^n4^{-n}}
                          =\frac{16}{3}\, b(w) f_e(w).
\end{equation}
Indeed choosing the zero and one in the two padding runs gives
\(b(w)f_e(w)\) times
\[
         \sum_{i=0}^{n-1}2^i
                \sum_{j=0}^{n-1}4^{-j}16^{-(n-1-j)}
\]
before division, by end invariance. The factors divided by
\(2^n\) and \(4^{-n}\) tend to one and \(16/3\), respectively.
Choosing the zero in \(w\) and the one in the final run gives
\(O_w(4^{-n})\). Choosing the one in \(w\) gives
\(O_w(2^n16^{-n})\). Indeed, with \(e,w\) fixed, padding
invariance leaves only the values of \(f_e\) on factors of \(w\).
The two errors after division are \(O_w(2^{-n})\) and
\(O_w(4^{-n})\), respectively.

If every \(s(w)\) is nonnegative, \(e_1+e_d\) stays bounded away from zero
under every actual product, by its exterior coordinates. If \(s\)
takes both signs, use \(\lambda,v\) from Theorem~\ref{thm:twocritical}.
The simple dominant eigenvalues of \(T_0,T_1\) give
\[
      16^{-n}\lambda T_0^n T_w T_1^n v
                       \longrightarrow e_1^{\mathsf T}T_w e_d .
\]
Indeed \(16^{-n}T_0^n\to e_1e_1^{\mathsf T}\) and
\(T_1^n\to e_de_d^{\mathsf T}\).
Thus \eqref{eq:signs} holds and \(F<1\).

A fixed rational upper triangular change of basis in the middle
block confines the varying row to two positions. In the matrix
with rows \(\rho',\rho''\) retain successively the first linearly
independent columns and subtract their combinations from each
dependent column to its right. This is right multiplication by an upper unitriangular matrix,
so the corresponding similarity leaves all diagonal entries
intact. Rescale the first coordinate by a fixed positive integer
clearing the denominators of the polynomial coefficients in
the two varying off-diagonal positions of \(A_1\). These entries
are now integers for every integer \(e\). This proves hardness
by reduction from \(\mathrm{Halt}_0\). Since the diagonal entries
still give \(L=1\), strict improvement is c.e.

\textbf{Step 3. One variable entry.}
Fix all entries except one strictly above the diagonal and let
its value be \(t\in\R\). The diagonal data and the choice of
\(X,Y\) in \eqref{eq:dominance} are independent of \(t\).
Each product entry is affine in \(t\), since a nondecreasing
index path in triangular multiplication visits this strict
transition at most once. For the critical block the same is true
of \(\lambda T_wv\). Indeed by \eqref{eq:limits} it is the limit
of the top right entries of
\[
                   H_X^{-n} T_X^n T_w T_Y^n .
\]
A pointwise limit of affine functions is affine, as seen by
evaluating at zero and one. By \eqref{eq:signs}, equality holds on
the union of the two closed intervals where all these functions
are nonnegative or all are nonpositive, respectively. Either
interval may be empty or unbounded. Restricted to the integers
each such set is decidable by fixed integer bounds. This argument
does not compute those bounds from the other entries.
\end{proof}

The integer domain in the last assertion is essential.
For any \(0<\alpha<1\) computably approximable from below, we can
encode \(t<\alpha\) on \(t\in\Q\cap[0,1]\) by varying one entry
as a nonconstant affine function of \(t\).

\begin{cor}\label{cor:onecut}
Let \(0<\alpha<1\) be the limit of a computable increasing
sequence of rationals. There is a fixed pair of the form
\eqref{eq:twobits}, up to fixed rational similarity, with a
single off-diagonal entry depending nontrivially and affinely
on \(t\), such that
for \(t\in\Q\cap[0,1]\)
\[
                             F<L\quad\Longleftrightarrow\quad t<\alpha .
\]
For some such pair the comparison is undecidable. For any fixed pair satisfying
the hypotheses of Theorem~\ref{thm:twocritical}, strict improvement
as a function of one rational off-diagonal entry cannot be
many-one complete for the c.e.\ sets.
\end{cor}

\begin{proof}
The relation \(a/(b+1)<\alpha\) on nonnegative integers is
computably enumerable. By the polynomial representation of
c.e.\ relations in \cite{DPRM}, there is a fixed integer polynomial
\(p\) such that the relation holds exactly when
\(p(a,b,n_3,\ldots,n_k)=0\) for some nonnegative integers
\(n_3,\ldots,n_k\). In Step~1 of Theorem~\ref{thm:binarysign} replace
\eqref{eq:subsequence} by
\[
 (1+2C_1)^2(Q^2+C^2D^2)+C\big(t(C+2C_2)-2C_1\big).
\]
If \(C=0\) this is nonnegative. Suppose \(C>0\).
When \(r=k\) the first two arguments of \(p\) are
\(a=2C_1/C=a_1-1\) and \(b=2C_2/C=a_2-1\).
If \(r>k\), or if \(r=k\) and \(p(a_1-1,\ldots,a_k-1)\ne0\),
the first term strictly dominates \(2CC_1\).
For \(r=k\) and \(p(a_1-1,\ldots,a_k-1)=0\),
the value is \(C^2(t(b+1)-a)\).
Negative values therefore occur exactly for \(t<\alpha\) by
density of rationals, and positive values always occur.
The new polynomial in the counts still has the same invariance
under end padding. Thus the sign transfer in
\eqref{eq:twobits}--\eqref{eq:padding} applies for each \(t\).
Now the coefficient row is affine in \(t\). The column operations
in Step~2 of the proof of Theorem~\ref{thm:binarysign}, applied
to its linear part, leave just one varying rational entry.
Its dependence on \(t\) is nonconstant since both answers occur.

For an undecidable cut take
\(\alpha=\sum_{i\in K}4^{-i-1}\) with \(K\) a nonempty undecidable
computably enumerable set. A decision procedure would compute
\(\alpha\) by bisection. Its base-four digits zero and one are
then computable successively because the tail after a digit has
size at most one third of its place value.

Finally, by Step~3 of the proof of Theorem~\ref{thm:binarysign},
the equality set in one variable is the intersection of \(\Q\)
with a union of at most two intervals. To see the resulting
obstruction to many-one completeness, enumerate all partial
programs for rational outputs. At stage \(s\), we simulate each
program \(j\le s\) for \(s\) steps on each of
\(5j,\ldots,5j+4\). We process a group just once, when all
five outputs are available and are valid rational parameters.
We sort the inputs by their outputs, breaking ties by input index,
and enumerate the second and fourth inputs in this order into a
set \(E\).

This gives one c.e.\ set even if some groups never complete.
Any total reduction of \(E\) to strict improvement would occur
at some index \(j\). On that group the answers in sorted order
would have to alternate, starting and ending with equality.
A tie cannot give opposite answers, and three separated parts
of the equality set cannot lie in just two intervals.
\end{proof}

Together with Theorem~\ref{thm:threepositive}, Theorems~\ref{thm:positive}
and~\ref{thm:binarysign} and Corollary~\ref{cor:onecut} give
Theorem~\ref{thm:tri}.

\section{Attaining the full range of advantages}\label{sec:range}

Theorem~\ref{thm:twocritical} used bounded returns to obtain
\(F<L\). To approach the upper bound \(L/F<m\) of
Theorem~\ref{thm:range} we must control the cost of a return.
For our invertible upper triangular \(2\times2\) matrices, each
word \(W\) acts affinely on \(t=x/y\) for \(y\ne0\). We will keep \(W(t)\)
bounded while the modulus of its linear coefficient grows by
almost a factor \(m\) per letter. This same construction will
give the sharp coefficient in \eqref{eq:ray}.

\subsection{Affine maps and the rate of return}

Dettmann \cite[Section~2, (7)--(11)]{Dett} obtains an affine
control problem by a small-angle approximation for a rotation
and a diagonal map. Here the affine map is the exact projective
action of a triangular matrix. For \(f(t)=\lambda t+d_f\), with
\(\lambda=\lambda(f)\ne0\), let
\begin{equation}\label{eq:lift}
 D_p(f)=|\lambda|^{p-1}
       \begin{pmatrix}\lambda&d_f\\0&1\end{pmatrix},
 \qquad 0\le p\le1.
\end{equation}
We have \(D_p(fg)=D_p(f)D_p(g)\), with \(fg=f\circ g\), and
\(D_p(f)(t,1)^{\mathsf T}=|\lambda|^{p-1}(f(t),1)^{\mathsf T}\).
Writing \(s=|\lambda(W)|\), the diagonal moduli of the lift
of \(W\) are \(s^p,s^{p-1}\). If the family contains two maps
with linear coefficients of moduli \(a>1>b>0\), then \(L=1\).
Indeed, every product has spectral radius at least one. For the
reverse bound we choose \(u,v\to\infty\) by rounding so that
\(u\log a+v\log b=O(1)\) and apply \eqref{eq:spectral}.

Fix \(m\ge2\). Take \(K>m^2\) an integer coprime to \(m\)
and put
\begin{align}
 a=mK,\qquad b=m/K,\qquad & S(t)=-bt,\quad T(t)=at+1 ,
          \label{eq:slopes}\\
 f_0=S,\qquad f_1=T,\qquad & f_i(t)=mt+i\quad(2\le i<m).
          \label{eq:alphabet}
\end{align}
Write \(\A_{K,p}=\{D_p(f_i):0\le i<m\}\).
The next estimate concerns the affine maps alone, independently
of \(p\).

\begin{prop}\label{prop:affine}
For all sufficiently large \(K\) there are an integer \(n\ge1\)
and constants \(c_*,C_*>0\), \(u_K=O_m(\log\log K/\log K)\),
\(u_K\ge0\), such that for every \(N\ge1\) and \(t\in[-1,1]\)
some word \(W\) in \eqref{eq:alphabet} satisfies
\begin{equation}\label{eq:length-goal}
 \begin{gathered}
 W(t)\in[-1,1],\qquad |\lambda(W)|\ge c_* m^{nN},\\
 nN\le |W|\le(1+u_K)nN+C_* .
 \end{gathered}
\end{equation}
In particular the length estimate is uniform in \(N\) and in
the starting point \(t\) at each return.
\end{prop}

The proof in Appendix~\ref{sec:steer} uses many length-\(n\)
maps of the form \(t\mapsto R(t-x)\), with \(R=m^n\).
The preimages of zero under \(N\) such maps are
\(\sum_{j=0}^{N-1}R^{-j}x_j\). We use shorter compositions to
translate these preimages at the same successive scales.
On most levels Lemma~\ref{lem:net}, proved in
Appendix~\ref{sec:cover}, gives the required approximation on
a small interval. The count in \eqref{eq:badcount} limits the
extra cost of treating the exceptional levels by
Lemma~\ref{lem:exception}.

\begin{lemma}\label{lem:rates}
Let \(K\) be sufficiently large as in Proposition~\ref{prop:affine}
and \(0\le p\le1\). For \(\A_{K,p}\) one has \(L=1\) and
\begin{equation}\label{eq:decay}
       \max\{b^p,m^{p-1}\}\le F\le
             \max\{b^p,m^{-(1-p)/(1+u_K)}\}.
\end{equation}
\end{lemma}

\begin{proof}
On the first axis the optimal rate is \(b^p\).
For \(p<1\) consider all vectors \((t,1)\) with \(|t|\le1\).
If a lifted word \(W\) sends such a vector into the maximum-norm
ball of radius \(z>0\), then \(s=|\lambda(W)|\) satisfies
\(s^{p-1}\le z\).
The bound on the first coordinate of the image restricts \(t\)
to an interval of length
at most \(2zs^{-p}\le2z^{1/(1-p)}\). At length \(j\) we have
at most \(m^j\) intervals. Taking \(z=b_j\) from
\eqref{eq:finite} in this norm gives \(F\ge m^{p-1}\).
For \(p=1\) the second coordinate is fixed.

For the upper bound take \(p<1\) and any finite \(t\).
We iterate \(S\) until \(t\) enters \([-1,1]\). We then fix a
large \(N\) and concatenate returns from Proposition~\ref{prop:affine}. At each return the
modulus of the second coordinate decreases by a factor at most
\(h_N=(c_*m^{nN})^{p-1}<1\) and equals the maximum norm there.
The lengths are at most \(l_N=(1+u_K)nN+C_*\). Thus by step \(j\)
after entry at least \(j/l_N-1\) returns have occurred, with a
bounded cost in between for fixed \(N\). Taking \(N\to\infty\)
in \(h_N^{1/l_N}\) proves \eqref{eq:decay}.
\end{proof}

\subsection{Sharpness and changes of scale}

The lower bounds in \eqref{eq:decay} agree at
\(p_K=\log m/\log K\). As \(K\to\infty\) through the indicated
integers, \(u_K\to0\), \(p_K\to0\) and
\begin{equation}\label{eq:sharp}
       F(\A_{K,p_K})\longrightarrow 1/m,\qquad
       F(\A_{K,1/2})\longrightarrow 1/\sqrt m .
\end{equation}

\begin{proof}[Proof of the range assertions in Theorem~\ref{thm:range}]
The strict upper bound \(L/F<m\) follows from
Proposition~\ref{prop:volume}. If all planar determinants have
modulus one, Corollary~\ref{cor:unit} gives \(L/F\le\sqrt m\).
The lifts have this normalization at \(p=1/2\), so
\eqref{eq:sharp} proves both suprema.
At \(p=0\) one has \(F=1\). For fixed maps the log rate
is Lipschitz in \(p\), with constant
\(\max_i|\log|\lambda(f_i)||\), by comparing products.
Continuity therefore gives every intermediate value.

For rational entries approximate each linear coefficient by
\(\operatorname{sign}(\lambda(f_i))\,r_{i,l}^{\,l}\), with
\(r_{i,l}>0\) rational and \(l\to\infty\), retaining the
integer translations. At \(p=j/l\), \(0\le j\le l\), the
factor in \eqref{eq:lift} is \(r_{i,l}^{j-l}\) and \(L=1\)
for large \(l\), since the first two coefficient moduli still
straddle one. At the grid point nearest \(p_K\) the limit
superior of \(F\) is at most \(F(\A_{K,p_K})\) by
\eqref{eq:finite}. From zero to this point successive log rates
differ by \(O_{m,K}(1/l)\). Starting at \(F=1\) and using the
first limit of \eqref{eq:sharp} gives density.

For even \(l\), take separately the point \(j=l/2\) of the
full grid. The determinants have modulus one there, and a
second application of \eqref{eq:finite} bounds the limit
superior by \(F(\A_{K,1/2})\). The second limit in
\eqref{eq:sharp} now gives the rational supremum \(\sqrt m\)
under this restriction. The affine maps remain distinct by
their translations.
Since \(F\ge 1/m\), repeated application of \eqref{eq:common}
shows that adjoining \((2m)^{-1}I_{d-2}\) preserves both rates.
\end{proof}

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:ray}]
Rescale the parameter to take \(t=1\) and use
\(\A_{K,p_K}\) there. Its determinant normalization is
\(\A_{K,1/2}\), so at \(s\) the exponent is
\(p=(1-s)/2+sp_K\). For \(s<1\), \(b^p\to0\). Hence
\eqref{eq:decay} and \eqref{eq:sharp} give, for every \(0\le s\le1\),
\[
                      g(s)\longrightarrow \tfrac12(1+s)\log m .
\]
Multiplying all matrices at parameter \(1\) by \(m^{2-p_K}K\)
adds the same constant to all costs, leaving every gap unchanged.
Since \(K^{p_K}=m\), the matrices at \(1\) become
\begin{equation}\label{eq:integer}
 \begin{pmatrix}-mK&0\\0&K^2\end{pmatrix},\quad
 \begin{pmatrix}m^3K&m^2\\0&m^2\end{pmatrix},\quad
 \begin{pmatrix}m^2 K&i mK\\0&mK\end{pmatrix}\quad(2\le i<m).
\end{equation}
\end{proof}

\section{What can be decided at a prescribed separation}\label{sec:accuracy}

The strict instances in \eqref{eq:longest} can approach equality.
We now prescribe a positive relative gap. We first fix \(L\) and
let the gap approach the upper endpoint from Section~\ref{sec:range}.
Then we allow both radii to vary over a bounded interval.

\subsection{An optimal uniform error}

We want \(L=1\) throughout. A planar block will have feedback
rate below a prescribed \(c\in(1/m,1)\), and a scalar block
will set a lower bound \(c\). A third block can prevent this gain by
retaining a nonzero integer trajectory under every signal.
When the computation accepts, a finite prefix annihilates that
block and the gain becomes available.

Use a fixed interpreter that accepts on a single specified
event, for instance \(\varphi_e(0)\) halting. Take the digit
matrices \(M_i\) and boundary vectors \(u,v\) of
\eqref{eq:tiles}, including the initial tile with the replacement
row \eqref{eq:reset} for this interpreter. Cassaigne et al.\
\cite[Lemma~6]{CHHN} convert a vanishing scalar between a row
and a column into a zero product by adjoining their outer product
(column times row). Here \(v^{\mathsf T}u=-1\), so we take the
negative of that matrix to obtain a projection in dimension three,
\[
          P=-uv^{\mathsf T},\qquad
          P^2=P,\qquad P M_w P=-(v^{\mathsf T}M_wu)P .
\]
When the event occurs some product is zero. Otherwise every product
takes \(u\) to a nonzero integer vector. Indeed each \(M_i\),
including the special tile, preserves the last coordinate. Between
two applications of \(P\) the relevant coefficient is nonzero
by \eqref{eq:scalar}.

Use the code \eqref{eq:code} with two additional identity maps,
assigned to \(0\) and \(1^{k-1}\) in the list of \(k\) maps.
Denote the bit matrices by \(Q_0,Q_1\), of fixed order \(d_0=3(k-1)\).
Then
\begin{equation}\label{eq:idle}
        Q_0^2=Q_0,\qquad Q_1^{k-1}=I .
\end{equation}
Bit \(0\) acts as the identity at the root and bit \(1\)
cycles the copies. An encoded zero product preceded by \(0\)
is a zero operator on the full space. In the absence of the event
the initial vector \(u\) in the root still has a nonzero integer
orbit. The unique varying entry belongs to \(Q_0\).

\begin{theorem}\label{thm:fixedL}
There is an absolute \(D\) such that for every \(d\ge D\),
\(m\ge2\) and rational \(1/m<c<1\), distinguishing
\[
                 (F,L)=(c,1)\qquad\text{from}\qquad (1,1)
\]
is undecidable on rational input. The first alternative is
c.e.-complete. Hardness holds when all entries
are fixed except one integer in a single mode.
\end{theorem}

\begin{proof}
Use the rational grids in the proof of Theorem~\ref{thm:range}
in Section~\ref{sec:range}. Choose lifts \(D_i\) as in
\eqref{eq:lift} with \(F<c\) and with the first two affine
coefficients satisfying \(|\lambda_0|<1<|\lambda_1|\).
These inequalities give \(L=1\). The first limit of
\eqref{eq:sharp} and upper semicontinuity ensure existence.
To find the modes, enumerate rational grid data with these
coefficient inequalities and search in parallel for a finite
cover at \(c\). Use the modes
\[
            Q_0\oplus D_0\oplus[c],\qquad
            Q_1\oplus D_i\oplus[c]\quad (1\le i<m).
\]
Thus \(D=d_0+3\) suffices, with zero blocks in higher dimension.
Use halting as the event.

The planar block gives \(L\ge1\). Use two runs \(0^{u'}1^{v'}\)
with \(u',v'\to\infty\) and
\(u'\log|\lambda_0|+v'\log|\lambda_1|=O(1)\),
by rounding as after \eqref{eq:lift}. The planar spectral
radius is bounded, and so is the norm on the first block by
\eqref{eq:idle}.
Equation~\eqref{eq:spectral} gives \(L=1\).
If the program never halts, the integer orbit gives \(F\ge1\).
If it halts, a fixed prefix annihilates the first block.
Since the scalar \(c\) is the same in every mode,
\eqref{eq:common} gives the two rates of the remaining system,
\[
 F(\{D_i\oplus[c]\})=\max\{F(\{D_i\}),c\}=c,\qquad
 L(\{D_i\oplus[c]\})=\max\{L(\{D_i\}),c\}=1 .
\]
The prefix costs only finitely many steps, so \(F\le c\) for the
full family. The scalar coordinate gives \(F\ge c\).
The event \(\mathrm{Halt}_0\) gives c.e.\ hardness of the
first alternative. The finite cover search at one gives
c.e.\ membership.
\end{proof}

\begin{proof}[Proof of the error assertion in Theorem~\ref{thm:range}]
The range gives the stated error for the constant estimate.
For an error bound \(e<(m-1)/2\) choose rational \(c>1/m\)
with \(1/c>1+2e\). Comparing the estimate to \((1+1/c)/2\)
would decide the promise in Theorem~\ref{thm:fixedL}.
\end{proof}

The dimension in Theorem~\ref{thm:fixedL} is independent of the
separation. If one fixes the entries other than the variable one,
the choice of the planar block and the last scalar can depend on
\(m,c\). At \(L=1\) integrality of \emph{all} entries would force
equality. Indeed an integer trajectory tending to zero must reach
zero. If every integer vector admits such a trajectory, one can
annihilate the columns of the identity in turn, applying a suitable
word to the current image of each column. This contradicts \(L=1\).

\subsection{A bounded interval of rates}

When neither rate is known, the searches may certify strict upper
bounds for the two rates at different stages. To measure the resulting uncertainty,
call a property \(n\)-c.e.\ if a computable sequence of guesses in
\(\{0,1\}\), starting at zero, converges to its indicator with
at most \(n\) changes on each input. On a promise we require these
bounds and correctness on the promised inputs. A reduction to such
a problem must always produce promised inputs.

Fix positive rationals \(a\le b\) and rational \(1<\gamma<m\).
Consider the promise
\begin{equation}\label{eq:gap}
   a\le F\le L\le b,\qquad F=L\quad\text{or}\quad L\ge\gamma F.
\end{equation}
Set \(k=\lfloor\log_\gamma(b/a)\rfloor\), computed by comparing
rational powers. For \(k=0\) the strict side is empty, as it is
for \(\gamma\ge m\) by Theorem~\ref{thm:range}.

\begin{theorem}\label{thm:changes}
If \(k\ge1\), strict improvement under \eqref{eq:gap} is
\(2k\)-c.e.-complete on rational families of \(m\) modes.
Hardness holds in a fixed dimension at most \(C_{m,\gamma} k\),
with both rates in \(\{a,a\gamma,\ldots,a\gamma^k\}\).
Only one of the \(m\) matrices needs to vary.
\end{theorem}

\begin{proof}
For the upper bound we use \(k\) thresholds. For hardness we
encode the successive changes of any approximation. To keep the
dimension linear in \(k\), we reuse the same plane operations on
levels sufficiently far apart.

\textbf{Step 1. The thresholds.}
Put \(t_j=a\gamma^j\) for \(1\le j\le k\). Under \eqref{eq:gap},
\[
     F<L\quad\Longleftrightarrow\quad
     \bigvee_{j=1}^k (F<t_j\ \text{and}\ L\ge t_j).
\]
Indeed, in the strict case \(F\le b/\gamma<t_k\) and the first
\(t_j>F\) satisfies \(t_j\le\gamma F\le L\). Let \(U_j(s),V_j(s)\)
indicate whether by stage \(s\) the parallel searches of
Section~\ref{sec:complexity} have certified \(F<t_j\) and
\(L<t_j\), respectively. Both start at zero and are nondecreasing.
Our guess is
\[
               \max_{1\le j\le k} U_j(s)(1-V_j(s)).
\]
Each term changes at most twice. The maximum therefore changes
at most \(2k\) times and has the required limit.

\textbf{Step 2. Instructions at each level.}
Conversely, take a computable sequence of guesses starting at
zero with at most \(2k\) changes on each input. Event \(i\) is
the occurrence of change \(i\). The events are nested. Each
successive pair of changes will first lower \(F\) and then
lower \(L\) to match it.

Use levels \(r_j=a\gamma^{k-j}\), \(0\le j\le k\).
At each \(j<k\) take the direct sum
\[
 \underbrace{\R^3}_{\text{event }2j+1}
             \ \oplus\
 \underbrace{\R^3\otimes\R^2}_{\text{event }2j+2}.
\]
At level \(k\) use a permanent scalar. The first component at
level \(j<k\) will obstruct both rates from falling below \(r_j\)
until event \(2j+1\) occurs. The tensor component will then keep
\(L\) at least \(r_j\) until event \(2j+2\) occurs.

Each event factor \(\R^3\) uses the matrices
\eqref{eq:tiles}--\eqref{eq:reset} and \(P=-uv^{\mathsf T}\)
as in the construction preceding Theorem~\ref{thm:fixedL}.
One fixed interpreter reads the program, its input and the event
number on its tape and accepts when that event occurs.
Each tile instruction applies the corresponding matrix on
every event factor, with the initial tile using the data of
that factor. One shared projection instruction applies \(P\)
to all event factors. Both types act as the identity on the
planes. When an event occurs, \eqref{eq:scalar} gives a tile
word \(w\) with \(P M_w P=0\) on its factor. Such instruction
strings can be concatenated to annihilate all components
whose events occurred.

Choose \(p\ge1\) integral with \(\gamma^{1+1/p}<m\). Let \(\ell\ge2\)
be a large multiple of \(p\) and set
\(q=\gamma^\ell,\ B=\gamma^{\ell/p},\ D=Bq\).
For each \(j\in\{0,\ldots,p\}\) supply a separate set of
instructions applying the following matrices to the planes
at levels \(l\equiv j\pmod{p+1}\), with identity on all other
factors,
\begin{equation}\label{eq:digits}
       C=\diag(q^{-1},q^p),\qquad
       E_z=\begin{pmatrix}B&z/q\\0&1/q\end{pmatrix}.
\end{equation}
Use \(\lceil D\rceil\) equally spaced values of \(z\) from
\(1-D\) to \(D-1\). Every plane product \(U\) satisfies
\(|U_{11}|^p|U_{22}|=1\), so \(\|U\|\ge1\).
Repeating \(C\) gives rate \(1/q\) on the horizontal axis.
For a finite \(t=x/y\) use \(C\) to enter \([-1,1]\), then choose
\(z\) so that \(Dt+z\in[-1,1]\). The spacing is at most two.
The second coordinate then decays by \(1/q\) per instruction.

\textbf{Step 3. Coding on \(m\) symbols.}
Use as codewords all words of length \(\ell\) except \(1^\ell\),
and all one-symbol extensions of \(1^\ell\). As in
\eqref{eq:code}, take a copy of the entire space at each unfinished
prefix, including the root. A completed codeword of length \(h\)
executes its instruction, scales every component at level \(j\)
by \(r_j^h\) for each \(j\), and returns to the root. An incomplete
prefix only moves the vector.

Among the \(m^\ell-1\) short codewords reserve \(0^\ell\) for
the identity. Assign distinct remaining short words to every
tile (including the initial tile), to the one shared projection
\(P\), and to each plane instruction in each residue class.
All unused words, including the long ones, act as the identity
apart from scaling. With \(t_0\) equal to the number of tiles
plus one for \(P\), the required capacity is
\[
          1+t_0+(p+1)(1+\lceil D\rceil)\le m^\ell-1 .
\]
Since \(D=(\gamma^{1+1/p})^\ell\) and the interpreter is fixed,
a sufficiently large multiple \(\ell\) of \(p\) depending only
on \(m,\gamma\) suffices.
All input-dependent blocks belong to the one initial-tile
instruction. It acts only on completion of its codeword, so
only the matrix for the final symbol of that codeword varies. Distinct symbols lead to
distinct prefixes from the root. The dimension is
\[
             (9k+1)(1+m+\cdots+m^{\ell-1}+1).
\]

A fixed prefix brings every vector to the root. After
\(0^{\ell+1}\) every occupied vertex is a zero prefix of depth
\(0\le j<\ell\). From the root, the block \(1^\ell0^{\ell+1}\)
completes a long word and \(0^\ell\). From depth \(j>0\)
the first word is completed after \(\ell-j\) ones, and the
remaining \(j\) ones meet a zero before reaching depth \(\ell\).
The new prefix consists of zeros and has depth \(j+1\bmod\ell\).
Thus \(\ell-1\) repetitions of this block bring every copy to the root.

\textbf{Step 4. The two rates.}
Let \(i\) be the actual number of changes. After synchronization,
concatenate the annihilating strings for events \(1,\ldots,i\),
then execute the short word for \(P\). This common prefix sends
every remaining tensor component into
\(\operatorname{span}\{u\}\otimes\R^2\), even for an initial sum
of simple tensors. Exactly the components for events numbered
above \(i\) survive, in the sense that the prefix is nonzero
on each such component. Indeed, starting at the root with \(u\)
on its event factor, no string of instructions can give zero.
Before scaling, the event factor sends \(u\) to a nonzero
integer vector, and the plane maps are invertible.

For a word of length \(n\) from the root, let \(\tau\) count the
symbols since the last completed instruction, or all \(n\)
symbols if none has been completed. Then \(0\le\tau\le\ell\).
The scale at level \(j\) is \(r_j^{n-\tau}\). The permanent
scalar therefore gives \(F\ge a\) on a root vector.
If \(i=2k\) the common prefix leaves only this scalar at the
root, so \(L\le a\) and \(F=L=a\). Otherwise put
\(j=\lfloor i/2\rfloor\). The highest surviving
level is \(r_j\), so repeating \(0^\ell\) gives \(L\le r_j\).
For a lower bound on \(L\) start at the root in a surviving
component there. Before scaling, the event factor sends \(u\) to a vector of norm
at least one, and each plane product has operator norm at least one.
Since the unfinished prefix just moves the vector to one copy,
the operator norm is at least
\(r_j^{n-\tau}/\|u\|\ge r_j^n\min(1,r_j^{-\ell})/\|u\|\).
In the tensor case we may maximize over unit plane vectors
separately for each product.

If \(i=2j\), the component for event \(2j+1\) gives
the same lower bound on a single vector, hence \(F=L=r_j\).
If \(i=2j+1\), only the tensor component remains at level \(j\).
Its plane vector can use \eqref{eq:digits} at rate \(1/q\)
per instruction. Each instruction costs \(\ell\) symbols, giving
rate \(r_j q^{-1/\ell}=r_{j+1}\) per symbol.
Lower levels outside the residue class of \(j\) are idle apart
from scaling. At a lower level \(l\equiv j\pmod{p+1}\), any
product \(P_s\) of \(s\) such plane instructions satisfies
\[
                    \|P_s\|\le C_0(s+1)q^{ps}.
\]
Each diagonal factor is at most \(q^p\), and each of the \(s\)
summands in the upper right entry contains one bounded off-diagonal
factor and \(s-1\) diagonal factors. Since \(l\ge j+p+1\), the
rate per symbol is at most \(r_l q^{p/\ell}=r_l\gamma^p\le r_{j+1}\).
The polynomial factor has no effect on the infimum in \eqref{eq:feed}.
The component for event \(2j+3\) at level \(j+1<k\), or the
permanent scalar if \(j+1=k\), gives the opposite inequality. Thus \(F=r_{j+1}\), \(L=r_j\).
Strict improvement holds exactly when the final guess is one.
\end{proof}

The change bound cannot be reduced. For \(n\ge1\) enumerate
programs for approximations starting at zero. At input \(e\)
start at zero, change to one and then follow the complement of
program \(e\) on input \(e\), in order, allowing at most \(n-1\)
further changes. Bounded simulation at each stage gives a total
approximation even for partial programs. It disagrees in the limit
with every candidate using at most \(n-1\) changes at its own
index. A computable reduction preserves any such smaller bound.

For two possible values of the rates we can distinguish the
effect of knowing one of them. A set is co-c.e.\ if its
complement is computably enumerable.

\begin{cor}\label{cor:two}
Fix \(m\ge2\) and a rational \(1/m<c<1\). On rational families
of \(m\) modes with \(F,L\in\{c,1\}\), the following hold.
\begin{enumerate}
\item Strict improvement is \(2\)-c.e.-complete. Neither side
is semidecidable.
\item With \(L=1\) specified, strict improvement is c.e.-complete.
With \(F=c\) specified, equality is c.e.-complete and strict
improvement is co-c.e.-complete.
\end{enumerate}
\end{cor}

\begin{proof}
\textbf{(1)}
Take \(a=c,\ b=1,\ \gamma=1/c\), so \(k=1\).
The upper bound in Theorem~\ref{thm:changes} applies, and its
reduction already uses only rates in \(\{c,1\}\).
The \(2\)-c.e.\ sets are exactly the differences of two c.e.\ sets.
The first and second changes enumerate two nested sets, and
membership in any difference can be approximated with at most
two changes starting at zero.

Both \(\mathrm{Halt}_0\) and its complement are \(2\)-c.e.\
and reduce to strict improvement. A semidecision for strict
improvement would enumerate the complement of \(\mathrm{Halt}_0\)
by the second reduction, and one for equality would do so by
the first.

\textbf{(2)}
For \(L=1\) apply Theorem~\ref{thm:fixedL}. For \(F=c\), equality
is certified by \(L<1\). For hardness, prescribe the first
change unconditionally and the second precisely on halting.
The construction with \(k=1\) gives \((c,1)\) if the program
never halts and \((c,c)\) if it halts. Taking complements gives
the co-c.e.\ classification of strict improvement.
\end{proof}

\section{The remaining comparison for two modes}\label{sec:end}

For rational inputs the searches leading to \eqref{eq:hier}
give computable decreasing upper bounds converging to \(F\) and
\(L\). The decision problem is whether
the \emph{limits} satisfy \(F<L\). By \eqref{eq:hier} and
Theorem~\ref{thm:decision} this problem is \(\Sigma^0_2\)-complete.
Table~\ref{tab:promises} records how the answer changes with
the information supplied.

\begin{table}[htbp]
\centering
\caption{Complexity of deciding strict improvement for exact rational data.}\label{tab:promises}
\begin{tabular}{@{}lll@{}}
\toprule
Information supplied & Complexity & Reference\\
\midrule
No rate, or \(F=1\) & \(\Sigma^0_2\)-complete & Theorem~\ref{thm:decision}\\
\(L=1\) & c.e.-complete & Lemma~\ref{lem:cover}, Theorem~\ref{thm:fixedL}\\
\(F=c,\ L\in\{c,1\}\) & co-c.e.-complete & Corollary~\ref{cor:two}(2)\\
\(F,L\in\{c,1\}\) & \(2\)-c.e.-complete & Corollary~\ref{cor:two}(1)\\
Interval and separation \eqref{eq:gap} & \(2k\)-c.e.-complete & Theorem~\ref{thm:changes}\\
\bottomrule
\end{tabular}
\end{table}

Here \(1/m<c<1\) is rational. The last row assumes the rational
parameters in \eqref{eq:gap}, \(1<\gamma<m\) and
\(k=\lfloor\log_\gamma(b/a)\rfloor\ge1\).
Each lower bound holds for fixed \(m\ge2\) in a sufficiently
large fixed dimension. For the first row add distinct multiples
of the fixed matrix for bit \(1\) in Section~\ref{sec:bitcode},
using integer factors greater than one. Replacing each added
letter by bit \(1\) can only decrease the norm of the product.

What remains of this difficulty for a rational planar pair?
A singular mode gives equality by Section~\ref{sec:invariant}.
Theorem~\ref{thm:line} handles a common real invariant line.
For invertible modes write \(A_i=e^{a_i}B_i\) as in
Section~\ref{sec:extremal}, ordering \(a_0\le a_1\). If \(a_0=a_1\),
Corollary~\ref{cor:unit} reduces strict improvement to
\(F(\B)<1\). For \(a_0<a_1\), the condition \(F(\B)<1\) is
again necessary. On that promise put \(c=(0,a_1-a_0)\).
By Theorem~\ref{thm:costs} and \eqref{eq:endcost} the remaining test is
\[
                  K(c)<H(c)=(a_1-a_0)p_- .
\]
For the left side, the simultaneous cover search in the proof of
Proposition~\ref{prop:cuts} uses \(B_i\) and \(e^{-a_0}A_i\),
both algebraic. It semidecides \(K(c)<\log r\) for each positive
rational \(r\), giving effective upper approximations.
For the right side use \eqref{eq:penalty}. Even computing
\(p_-\) to arbitrary precision would leave the possibility of
exact equality. Proposition~\ref{prop:cuts} links that computation
to a semidecision problem in dimension three.

Neither the separate fixed-size hardness results in
Theorem~\ref{thm:decision} nor the triangular algorithm in
Theorem~\ref{thm:threepositive} settles the general case.
Whether there is a decision algorithm for all rational pairs
of order two or for all rational pairs of order three remains open.

\appendix
\section{Affine words with almost maximal expansion}\label{sec:steer}

We prove Proposition~\ref{prop:affine}. The final part of each word
consists of \(N\) expanding maps from a large set. Before applying
them we use contracting maps whose translations we can choose.
The following interval estimate tells us how closely we can
match these translations to preimages of zero.

\subsection{An interval estimate for the translations}

For finite sets, sums and differences allow independent choices of
one point in each summand. An \(r\)-net of an interval is a set
within distance \(r\) of each point of the interval. The set may
extend outside the interval. We use the following estimate with
many different sets \(Y\) but a common choice of dilations. Its
proof is in Appendix~\ref{sec:cover}.

\begin{lemma}\label{lem:net}
Fix \(M\ge2\) and \(0<\gamma\le1/2\). Put
\begin{equation}\label{eq:scales}
 \delta=\gamma^2/1000,\qquad \eta=R^{-\gamma/4},\qquad
 J=\left\lceil\frac{\log(4/\delta)}{\log(3/2)}\right\rceil .
\end{equation}
Suppose \(X,Y\subset[-M,M]\) are finite, \(\#X\ge R^{1-\delta}\),
and distinct points of \(X\) have distance at least \(1/(MR)\).
Suppose \(Y\) contains two points at distance at least \(1/M\)
and supports a probability measure \(\nu\) satisfying
\begin{equation}\label{eq:mass}
             \nu(I)\le M(|I|+R^{-1})^\gamma
               \quad\text{for every interval }I .
\end{equation}
Choose independent random variables \(\alpha_0,\ldots,\alpha_J\),
with \(\alpha_0\) uniform on \([1,2]\) and the others uniform on
\([w,2w]\), where \(w=\eta/(100MJ)\).
For all sufficiently large \(R\), with probability at least
\(1-O_{M,\gamma}(R^{-\delta/2})\), the set
\begin{equation}\label{eq:net}
               X-\alpha_0Y-\alpha_1Y-\cdots-\alpha_J Y
\end{equation}
is an \(\eta/(50R)\)-net of some interval of length \(\eta/2\).
\end{lemma}

\subsection{Adjusting the linear coefficient and the initial value}
We use \(S,T\) from \eqref{eq:slopes} to approximate
a prescribed dilation and also to reach a prescribed interval.
In fact \(\log a/\log(1/b)\) is irrational. A rational relation would
give \(m^{u+v}=K^{v-u}\) for positive integers \(u,v\), contrary to
coprimality. We use that the multiples of an irrational number are
dense modulo one, also after removal of a finite initial segment.
This follows by the pigeonhole principle, which gives a nonzero
multiple arbitrarily close to an integer, and then taking successive
multiples of that small step.

\begin{lemma}\label{lem:adjust}
Fix \(K\) as in \eqref{eq:slopes}.
\begin{enumerate}
\item For fixed \(D>1\) and \(\epsilon>0\), suppose \(H_0\ge1\),
\(1/(D H_0)\le \sigma\le D/H_0\), and \(1/D\le z\le D\).
There is a word \(G=S^{2v}T^u\) with \(u,v\ge0\) such that
\[
   |\sigma\lambda(G)-z|<\epsilon,\qquad
   |\sigma G(0)|\le C,\qquad
   |G|\le\frac{\log H_0}{\log a}+C
\]
with \(C\) depending only on \(m,K,D,\epsilon\).
\item Given \(D>0\) and \(\epsilon>0\), from any \(t\in[-1,1]\)
one can reach within \(\epsilon\) of any \(z\in[-D,D]\) by a word
of bounded length depending only on \(m,K,D,\epsilon\).
\end{enumerate}
\end{lemma}

\begin{proof}
\textbf{(1)}
To make \(a^u b^{2v}\) approximate \(z/\sigma\) with a prescribed
small relative error, choose \(u\) close to
\[
          \frac{\log(z/\sigma)}{\log a}
                  +v\frac{2\log(1/b)}{\log a}.
\]
Fix \(\tau>0\) with \(a^\tau-1<\epsilon/D\).
Since the first term is bounded below by \(-2\log D/\log a\),
we can start \(v\) far enough along the progression to ensure
that the nearest integer is nonnegative. By density modulo one
and compactness there is a finite set of such \(v\)'s whose
second terms form a \(\tau\)-net modulo one. For any first term
choose \(v\) from this set so that the sum is within \(\tau\) of
an integer \(u\). Thus \(u=\log H_0/\log a+O(1)\), \(v=O(1)\),
\(|\sigma\lambda(G)-z|<\epsilon\), and
\[
          0\le\sigma G(0)=\frac{\sigma b^{2v}(a^u-1)}{a-1}
                      \le\frac{z+\epsilon}{a-1}.
\]

\textbf{(2)}
A fixed even power of \(S\) first brings \(t\) to \(t'\) with
\(t'+1/(a-1)>0\). Now
\[
   S^vT^u(t')=(-b)^v
        \left(a^u(t'+1/(a-1))-1/(a-1)\right).
\]
For either parity of \(v\), the values \(a^u b^v\) are dense in the
positive half-line with \(u,v\) arbitrarily large, by the same
irrationality. Thus we can approximate every
real number. The strict approximation inequality for each word
defines an open set of pairs \((t,z)\). A finite subcover of
\([-1,1]\times[-D,D]\) gives the uniform length bound.
\end{proof}

\subsection{Many separated preimages}
To construct \(X\) for Lemma~\ref{lem:net} we need at least
\(R^{1-\delta}\) preimages of zero separated on the scale \(1/R\).
First fix \(K\) large enough that
\[
                q=ab^4=m^5/K^3<1/4,\qquad
                \gamma=\log 2/\log(1/q)<1/2 .
\]
Use \(\delta,J\) from \eqref{eq:scales}. We will choose \(n\)
large with \(R=m^n\), and then \(\eta\) is as in \eqref{eq:scales}.
All estimates in \(R\) may depend on \(m,K\).

Choose a multiple \(h\) of \(2m\) so large that
\[
                    \frac{h!}{((h/m)!)^m}\ge m^{(1-\delta)h}.
\]
Indeed the balanced multinomial coefficient is maximal and there
are at most \((h+1)^m\) coefficients summing to \(m^h\).
Let \(n\) be a multiple of \(h\). Concatenate \(n/h\) blocks of
length \(h\), each containing exactly \(h/m\) copies of every letter.
The linear coefficient of each block is \(m^h\), since the powers of \(K\) cancel
and the number of copies of \(S\) is even. Write the resulting maps as
\begin{equation}\label{eq:Xmap}
                  t\longmapsto R(t-x),\qquad x\in X .
\end{equation}

\begin{lemma}\label{lem:X}
The set \(X\) lies in a fixed bounded interval independent of \(n\).
It has at least \(R^{1-\delta}\) elements with pairwise distances at
least \(K^{-h}/R\).
\end{lemma}

\begin{proof}
Indexing the maps from the outside in, we write the composition
as \(f_{i_1}\cdots f_{i_n}\). Its translation is
\begin{equation}\label{eq:alphabetdigits}
        -Rx=\sum_{l=1}^n i_l\prod_{j<l}\lambda(f_{i_j}).
\end{equation}
Each product in this sum is \(\pm m^{l-1}K^v\) with
\(|v|\le h\), since completed blocks have zero imbalance.
Thus \(|x|\le K^h\) and \(-K^hRx\) is integral.
To see that all translations are different, reduce \eqref{eq:alphabetdigits}
modulo \(m\) in \(\Z[1/K]\). This reduction is well defined because
\(K\) is invertible modulo \(m\), and the residue is \(i_1\).
Subtracting \(i_1\) and dividing by \(\lambda(f_{i_1})\) recovers the
translation of the remaining composition. Induction determines
the whole word. The multinomial count and integrality prove the bounds.
\end{proof}

\subsection{Translations at successive scales}
We next construct a smaller family of words with strong contraction
per letter. Each of
\[
                TS^4(t)=qt+1,\qquad S^4T(t)=qt+b^4
\]
has length five. For \(0\le j\le N\) set
\[
       k_j=\lfloor j\log R/\log(1/q)\rfloor,\qquad
       c_j=R^j q^{k_j}\in[1,1/q).
\]
At level \(j<N\) use \(l_j=k_{j+1}-k_j\) of these length-five maps,
and set
\begin{equation}\label{eq:Y}
       Y_j=c_j\left\{\sum_{r=0}^{l_j-1} q^r d_r
                                    \ \middle|\ d_r\in\{b^4,1\}\right\}.
\end{equation}
Taking level zero outermost, the resulting words have exactly the form
\begin{equation}\label{eq:Yword}
       t\longmapsto q^{k_N}t+\sum_{j=0}^{N-1}R^{-j} y_j,
                \qquad y_j\in Y_j .
\end{equation}
The \(y_j\) are freely selectable, and the total length is \(5k_N\).

\begin{lemma}\label{lem:Y}
For \(R\) large, a single \(M\), depending only on \(m,K\), works in
Lemma~\ref{lem:net} for \(X\) and all \(Y_j\), for every \(N\).
\end{lemma}

\begin{proof}
Lemma~\ref{lem:X} handles \(X\). The sets \(Y_j\) are uniformly bounded,
and changing just \(d_0\) gives separation at least \(1-b^4\).
Use independent fair choices of the \(d_r\) for \(\nu\).
If two strings first differ at position \(r\), their values in
\eqref{eq:Y} differ by at least
\[
         c_j q^r (1-b^4)\left(1-\frac q{1-q}\right).
\]
Consequently an interval of length at most \(q^s\), \(0\le s\le l_j\),
meets only a bounded number of prefixes of length \(s\), each of
mass \(2^{-s}=q^{s\gamma}\).
Taking \(s\) with \(q^{s+1}<|I|\le q^s\) when possible, and using
\(s=l_j\) for smaller intervals, gives \eqref{eq:mass} since
\(q^{l_j}=R^{-1}c_{j+1}/c_j\). Lengths above one are immediate.
\end{proof}

Choose a \emph{single} tuple \(\alpha_0,\ldots,\alpha_J\) with the
distributions of Lemma~\ref{lem:net}. Linearity of expectation and
Lemma~\ref{lem:Y} show that some choice has at most
\begin{equation}\label{eq:badcount}
                         C_{m,K}R^{-\delta/2}N
\end{equation}
exceptional levels, where the conclusion of Lemma~\ref{lem:net}
fails for \(X,Y_j\). Fix that choice for this \(N\).
There is no independence assumption between levels.

\subsection{A word for the exceptional levels}
We will use one more collection of translations, with no choice
needed at ordinary levels. The next construction permits longer words
where the net estimate failed, without changing the later scales
by more than a bounded factor.

\begin{lemma}\label{lem:exception}
For any set of \(B_0\) exceptional levels among \(0,\ldots,N-1\),
there are words of the form
\begin{equation}\label{eq:extra}
            t\longmapsto s_* t+\sum_{j=0}^{N-1}R^{-j} z_j,
              \qquad z_j\in Z_j ,
\end{equation}
realizing all independent choices of \(z_j\). Here \(1\le R^N s_*
\le C_{m,K}\), the sets \(Z_j\) are uniformly bounded, and \(Z_j=\{0\}\)
at ordinary levels. At each exceptional level, \(Z_j\) is an
\(\eta/(50R)\)-net of an interval of length \(\eta/2\).
The length of each word is at most
\begin{equation}\label{eq:extra-length}
             N\left(\frac{\log R}{\log(1/b)}+C_{m,K}\right)
                       + C_{m,K} B_0\log R .
\end{equation}
\end{lemma}

\begin{proof}
Fix \(u,v\ge1\) such that \(\theta=a^u b^{2v}\in(1/2,1)\),
using irrationality as in Lemma~\ref{lem:adjust}.
The two words \(T^u S^{2v}\) and \(S^{2v}T^u\) have this common
linear coefficient and distinct translations. The interval \(I\) between their
fixed points is the union of its two images, since each has length
\(\theta|I|\) and they share the respective endpoints with \(I\).
For any \(l\), the images of \(I\) by length-\(l\) compositions
of the two words therefore cover \(I\). Their translations form
a \(C_{m,K}\theta^l\)-net of \(I\), by comparing the image of each
point of \(I\) with the corresponding image of zero.

We build \eqref{eq:extra} from the outside in. Before level \(j\) let
\(d_j\) be \(R^j\) times the linear coefficient of the current
composition, initially \(d_0=1\).
At each level we maintain \(1\le d_j\le D_0=\max(b^{-2},a)\).
At an ordinary level choose a power \(S^{2r}\) such that
\(1\le R d_j b^{2r}< b^{-2}\). This costs at most
\(\log R/\log(1/b)+O_{m,K}(1)\) letters and adds zero translation.

At an exceptional level take \(l=O_{m,K}(\log R)\) large enough that
the net error multiplied by \(D_0\) is at most \(\eta/(50R)\) and
\(R D_0\theta^l<1\). On the input side of each such composition
place the same \(T^z\), where \(z\ge0\) is minimal with
\(R d_j\theta^l a^z\ge1\). Then
\(1\le d_{j+1}=R d_j\theta^l a^z<a\), and \(z=O_{m,K}(\log R)\).
This changes each translation by the same quantity
\(\theta^l(a^z-1)/(a-1)\), bounded by \(a/(R d_j(a-1))\).
After multiplying by \(d_j\) we obtain \(Z_j\). These translations
approximate a translate of \(d_j I\), whose length is at least
\(\eta/2\) for \(R\) large. All choices have the same linear coefficient, so
they leave later digit sets unchanged. The length bound follows by summing the two costs.
\end{proof}

\subsection{Composition and length of the steering word}
At level \(j\) we add the translation \(z_j\) from \eqref{eq:extra}
to a weighted sum of digits from \(Y_j\), with weights approximating
the \(\alpha_i\) in \eqref{eq:net}. We subtract this total translation
from a digit \(x_j\in X\). Adjusting the initial value of \(t\)
will cost only a bounded number of letters as \(N\) increases.

\begin{proof}[Proof of Proposition~\ref{prop:affine}]
Use \(X,Y_j\) and the tuple \((\alpha_0,\ldots,\alpha_J)\)
chosen to satisfy \eqref{eq:badcount} for this \(N\).
Apply Lemma~\ref{lem:exception} to the exceptional levels.

\textbf{Step 1. Combining the translations.}
Write \(Z\) for a word of the form \eqref{eq:extra} and
\(Y^{(i)}\), \(0\le i\le J\), for independent copies of
\eqref{eq:Yword}. Use the composition
\begin{equation}\label{eq:prefix}
        P= Z\,G_0 Y^{(0)}G_1 Y^{(1)}\cdots G_J Y^{(J)}G_{J+1}.
\end{equation}
Choose \(G_0,\ldots,G_{J+1}\) from left to right as written in
\eqref{eq:prefix}. Let \(\beta_i\) be the linear coefficient of
the part from the left end up to and including \(G_i\), so
\[
 \beta_0=\lambda(ZG_0),\qquad
 \beta_i=\beta_{i-1}\lambda(Y^{(i-1)}G_i)
 \quad(1\le i\le J+1).
\]
We require
\begin{equation}\label{eq:tune}
             |\beta_i-\alpha_i|<
              \frac{\eta}{100 M(J+1)R},\quad 0\le i\le J,
              \qquad \tfrac12<\beta_{J+1}<2.
\end{equation}
Before each \(G_i\) the linear coefficient is between constant multiples
of \(R^{-N}\), initially by Lemma~\ref{lem:exception} and subsequently
because \(q^{k_N}=R^{-N}c_N\) and the \(\alpha_i\) are bounded above
and away from zero for fixed \(K,n\). Hence Lemma~\ref{lem:adjust}(1)
with \(H_0=R^N\) realizes \eqref{eq:tune}, targeting one at the last
step. Each \(G_i\) costs at most \(N\log R/\log a+O_{m,K,n}(1)\)
letters and contributes a bounded translation after multiplication
by the preceding linear coefficient. In particular
\begin{equation}\label{eq:P}
 P(t)=\beta_{J+1}t+d+\sum_{j=0}^{N-1}R^{-j}
      \left(z_j+\sum_{i=0}^{J}\beta_i y_{ij}\right),
   \qquad |d|\le C_{m,K,n},
\end{equation}
where \(z_j\in Z_j\), \(y_{ij}\in Y_j\).
The number \(d\) and all the \(\beta_i\) are independent of these
digit choices. In \eqref{eq:prefix} the factors lie in this order
because in \(fg\) the coefficient \(\lambda(f)\) multiplies the translation
of \(g\).

\textbf{Step 2. Choosing the digits.}
At every level the set
\[
                X-Z_j-\sum_{i=0}^{J}\beta_iY_j
\]
is an \(\eta/(20R)\)-net of an interval of length \(\eta/2\).
At an ordinary level this follows from \eqref{eq:tune}, since the
total displacement from \eqref{eq:net} is at most \(\eta/(100R)\).
For an exceptional level, only \(z_j\) needs to vary by
Lemma~\ref{lem:exception}. Write \(a_j\) for the center of the
corresponding interval. These centers are bounded independently
of \(N\).

For \(t\in[-1,1]\), Lemma~\ref{lem:adjust}(2) gives a word \(G\)
of length \(O_{m,K,n}(1)\) such that
\begin{equation}\label{eq:start-error}
     e_0=\beta_{J+1}G(t)+d-\sum_{j=0}^{N-1} R^{-j}a_j,
                      \qquad |e_0|\le\eta/8 .
\end{equation}
Indeed the target for \(G(t)\) is bounded by \eqref{eq:P},
\eqref{eq:tune} and the geometric series. Approximating it to
within \(\eta/16\) suffices.
When \(|e_j|\le\eta/8\), choose
\[
       v_j=x_j-z_j-\sum_{i=0}^J\beta_i y_{ij},
             \qquad |e_j+a_j-v_j|\le\eta/(20R)
\]
using the net, and put \(e_{j+1}=R(e_j+a_j-v_j)\).
This gives \(|e_{j+1}|\le\eta/8\) at every step. Using
\eqref{eq:start-error} and \eqref{eq:P} yields
\begin{equation}\label{eq:terminal}
        e_N=R^N\left(PG(t)-\sum_{j=0}^{N-1}R^{-j}x_j\right).
\end{equation}
We can realize all these choices independently. We apply \(G\),
then \(P\), then the \(N\) words in \eqref{eq:Xmap} in time order
\(x_0,\ldots,x_{N-1}\). The resulting word \(W\) has value
\(e_N\in[-1,1]\). Its linear coefficient satisfies
\(|\lambda(W)|=R^N\beta_{J+1}|\lambda(G)|\ge c_* R^N\),
since \(G\) has bounded length and the letters have nonzero
linear coefficients.

\textbf{Step 3. Counting the letters.}
The final \(N\) words use exactly \(nN\) letters.
For \eqref{eq:prefix}, use \eqref{eq:extra-length},
\eqref{eq:badcount}, the lengths \(5k_N\) of the \(J+1\) words
\eqref{eq:Yword}, and the bounds for the \(J+2\) words \(G_i\).
Including \(G\), we obtain
\begin{align}
 \frac{|W|-nN}{nN}
 &\le \log m\left(
       \frac1{\log(1/b)}
       +\frac{5(J+1)}{\log(1/q)}
       +\frac{J+2}{\log a}\right) \notag\\
 &\quad +O_{m,K}\left(n^{-1}+R^{-\delta/2}\right)
              +\frac{O_{m,K,n}(1)}{nN}. \label{eq:total}
\end{align}
For fixed \(m,K\), choose \(n\) a sufficiently large multiple of
\(h\) so that all net estimates hold and the first error term is
bounded by \(1/\log K\). This choice works for every \(N\).
The three logarithms in parentheses have order \(\log K\) as
\(K\to\infty\), and \eqref{eq:scales} gives
\(J=O_m(\log\log K)\).
The last term in \eqref{eq:total} contributes only an additive
constant to \(|W|\). This proves \eqref{eq:length-goal} and completes
the proof.
\end{proof}

\section{Proof of the interval estimate}\label{sec:cover}

It remains to prove Lemma~\ref{lem:net}. With high probability
the first random dilation gives a subinterval in which only a
small fraction remains uncovered. Each further dilation uses
two points of \(Y\) to produce a random shift. Conditional on
the preceding dilations, the expected uncovered length, measured
in units of \(\eta\), is at most a constant times the square of
the preceding length in the same units.

\begin{proof}[Proof of Lemma~\ref{lem:net}]
All constants in the proof may depend on \(M,\gamma\).

\textbf{Step 1. Averaging over the first dilation.}
Write \(u_r=(2r)^{-1}\mathbf 1_{[-r,r]}\), let
\(\epsilon_0=\eta/(200R)\), and define probability densities
\[
 f(t)=\frac1{\#X}\sum_{x\in X} u_{\epsilon_0}(t-x),
 \qquad g(t)=\int f(t+\alpha_0 y)\,d\nu(y).
\]
Separation of \(X\) gives
\begin{equation}\label{eq:fmass}
 \int_I f\le C R^\delta(|I|+R^{-1}),\qquad
 \norm{f}_\infty\le C R^\delta/\eta .
\end{equation}
Indeed, at most \(1+MR(|I|+2\epsilon_0)\) summands meet \(I\).
These bounds also hold for any average of translates of \(f\).

Set \(\psi=f-f*u_\eta\) and \(\bar g=g*u_\eta\), where \(*\)
denotes convolution. Expanding the square and translating the
integration variable gives
\begin{equation}\label{eq:pair-int}
 \Exp\norm{g-\bar g}_2^2
   =\iint\int_{\R}\psi(t)
     \left(\int_1^2\psi(t+\alpha(y'-y))\,d\alpha\right)
           dt\,d\nu(y)\,d\nu(y').
\end{equation}
Here the norms are for Lebesgue measure on the line.
For \(h=|y'-y|\), the inner integral has absolute value at most
\begin{equation}\label{eq:three}
 C R^\delta
 \begin{cases}
       \eta^{-1},&h<R^{-1},\\
       1,& R^{-1}\le h<\sqrt\eta,\\
       \sqrt\eta,& h\ge\sqrt\eta .
 \end{cases}
\end{equation}
The first bound is the supremum estimate in \eqref{eq:fmass}.
When \(h>0\), this integral is an average of \(\psi\) on an
interval of length \(h\). For \(h\ge R^{-1}\), \eqref{eq:fmass}
bounds the average of \(f+f*u_\eta\) by \(C R^\delta\).
For the last case, the integral of \(f-f*u_\eta\) on any interval
is bounded in modulus by the \(f\)-mass within \(\eta\) of the
two endpoints. This is at most \(C R^\delta\eta\), which we divide by
\(h\ge\sqrt\eta\).

Since \(\norm{\psi}_1\le2\), equations
\eqref{eq:mass}, \eqref{eq:pair-int} and \eqref{eq:three} imply
\begin{equation}\label{eq:l2}
 \Exp\norm{g-\bar g}_2^2
   \le C R^\delta\bigl(R^{-\gamma}/\eta
                       +\eta^{\gamma/2}+\sqrt\eta\bigr)
   \le C R^{-124\delta}.
\end{equation}
Indeed \(\eta^{\gamma/2}=R^{-\gamma^2/8}=R^{-125\delta}\)
and the other two terms in parentheses are no larger.
By Markov's inequality, except with probability \(O(R^{-116\delta})\),
\(\norm{g-\bar g}_2^2\le R^{-8\delta}\).

\textbf{Step 2. Locating an interval.}
Fix a first dilation with \(\norm{g-\bar g}_2^2\le R^{-8\delta}\).
Partition the line into cells of length \(\eta\).
The cells meeting the support of \(g\) have total length at most
\(6M+4\). Those with \(g\)-average at least
\(\kappa=1/(2(6M+4))\) carry at least half its mass.
By \eqref{eq:fmass} their total length is at least \(c_1 R^{-\delta}\)
for some \(c_1>0\). At every point of each such cell,
\(\bar g\ge\kappa/2\), since the averaging interval contains the cell.
The total length on these cells where \(g=0\) is at most
\(4\kappa^{-2}R^{-8\delta}\). Hence one cell \(I_0\) satisfies
\begin{equation}\label{eq:hole}
              |I_0\setminus G_0|\le \eta R^{-\delta},
              \qquad G_0=\operatorname{supp} g ,
\end{equation}
for large \(R\). The set \(G_0\) is within \(\epsilon_0\) of
\(X-\alpha_0Y\). We can use the leftmost qualifying cell among
those of average at least \(\kappa\). The choice is measurable,
since \(G_0\) is a finite union of closed intervals with endpoints
depending continuously on the dilation.

\textbf{Step 3. Reducing the uncovered length.}
Choose \(y_1>y_0\) in \(Y\) with \(d_0=y_1-y_0\ge1/M\).
At stage \(i=1,\ldots,J\), form
\[
 G_i=G_{i-1}\cup(G_{i-1}+\alpha_i d_0)
\]
and trim \(\eta/(10J)\) from each end of \(I_{i-1}\) to obtain
\(I_i\). The translate of \(G_i\) by \(-y_1\sum_{l=1}^i\alpha_l\)
lies within \(\epsilon_0\) of the sum through \(-\alpha_iY\)
in \eqref{eq:net}. The shift \(\alpha_i d_0\) is at most
\(\eta/(10J)\) and has density bounded by \(C/\eta\).

Write \(r_i=|I_i\setminus G_i|/\eta\). For a point \(t\in I_i\)
to remain uncovered, both \(t\) and \(t-\alpha_i d_0\) must lie in
\(I_{i-1}\setminus G_{i-1}\). Given the previous choices, the second
condition has probability at most \(C r_{i-1}\). Integrating over
the points satisfying the first gives
\[
           \Exp(r_i\mid\alpha_0,\ldots,\alpha_{i-1})\le C r_{i-1}^2.
\]
Put \(a_i=\delta(3/2)^i\). Whenever \(r_{i-1}\le R^{-a_{i-1}}\),
the conditional probability that \(r_i>R^{-a_i}\) is at most
\(C R^{-a_{i-1}/2}\) by Markov's inequality.
Starting from \eqref{eq:hole} and adding the failure probabilities,
we obtain \(r_J\le R^{-4}\) except with probability
\(O(R^{-\delta/2})\).

The interval \(I_J\) has length \(4\eta/5\). Every point of its
central subinterval of length \(\eta/2\) is at distance at most
\(\eta R^{-4}\) from \(G_J\), since the total uncovered length is at
most that much. Translate this subinterval by
\(-y_1\sum_{i=1}^J\alpha_i\). Adding \(\epsilon_0\) to the distance
proves the asserted net bound.
\end{proof}

\section{Separating the endpoint from rational numbers}\label{sec:arithmetic}

The comparison in Theorem~\ref{thm:threepositive} at irrational
frequency involves a sum of interpolated values. A single
Hecke--Mahler series has well-studied transcendence properties
\cite{BL,HM}. Here interpolation combines two different geometric
terms of the same exponential order. We use the Subspace Theorem
to rule out rationality of the combination.

We recall the rational case of Schlickewei's Subspace Theorem
\cite[Theorem~2.3$'$]{Bilu}. Let \(S\) be a finite set of
places of \(\Q\) containing the real place \(\infty\).
Use the ordinary absolute value there. At a prime \(p\) put
\(|0|_p=0\) and \(|z|_p=p^{-\operatorname{ord}_p(z)}\) for
\(z\in\Q^\times\), where the order is the exponent of \(p\)
in the numerator minus that in the denominator.
An \(S\)-integer has denominator supported on the finite primes
of \(S\). An \(S\)-unit is nonzero with both numerator and
denominator so supported. By unique factorization,
\(\prod_v|z|_v=1\) for \(z\in\Q^\times\).

For \(m\ge2\) and \(x\in\Q^m\setminus\{0\}\), put
\(\mathcal H(x)=\prod_v\max_i|x_i|_v\), taking \emph{all} places.
At each \(v\in S\) fix \(m\) linearly independent rational
linear forms \(L_{iv}\) in \(m\) variables. For each \(\epsilon>0\)
the nonzero \(S\)-integer vectors satisfying
\begin{subequations}
\begin{equation}\label{eq:subspace}
       \prod_{v\in S}\prod_{i=1}^m |L_{iv}(x)|_v
                                  \le\mathcal H(x)^{-\epsilon}
\end{equation}
lie in finitely many proper rational linear subspaces.
The height is projective, equal to the maximum modulus of
the coordinates of a primitive integer representative. In
particular, the vectors of height one lie on finitely many
rational lines, which are proper since \(m\ge2\).

We derive a consequence for a sequence \(u_n\) of vectors of
\(S\)-units in \(\Q^d\). Suppose that for each pair \(i\ne j\) and each rational
\(a\), the equality \(u_{n,i}/u_{n,j}=a\) holds for only finitely
many \(n\). Then
\begin{equation}\label{eq:units}
   \text{for each }c\in\Q^d\setminus\{0\},\qquad
      c^{\mathsf T}u_n\ne0\quad\text{for all sufficiently large }n .
\end{equation}
\end{subequations}
Indeed, take a relation with the least number of terms on an infinite
subsequence. It has at least three terms, since two terms would
give a fixed ratio. Solve for the last coordinate as a linear
form \(L(x)\) in the remaining \(m\ge2\) coordinates. At each
\(v\in S\) replace a coordinate form of greatest local value
in modulus by \(L\). Independence is preserved since all
coefficients of \(L\) are nonzero. Pass to a subsequence
with all these choices fixed. The product in \eqref{eq:subspace}
equals
\[
       \prod_{v\in S}\frac{|L(x)|_v}{\max_i|x_i|_v}
                   =\mathcal H(x)^{-1},
\]
since \(L(x)\) and each \(x_i\) are \(S\)-units.
Applying \eqref{eq:subspace} with \(\epsilon=1\) yields a
proper subspace containing infinitely many of these vectors.
A relation on fewer terms follows, a contradiction.

\begin{lemma}\label{lem:irrational}
Let \(a>1>b>0,\ r,s>0\) be rational with \(r\ne a\),
\(\nu=\log(1/b)/\log a\) irrational and \(R=s r^\nu<1\).
Then \(M_*\) in \eqref{eq:mechanical} is irrational.
\end{lemma}

\begin{proof}
We first form a difference that vanishes except near the knots.
We then use \eqref{eq:subspace} twice, first to express a rational
remainder in terms of the exceptional summands, then to exclude
such an expression.

\textbf{Step 1. A difference of constant weak sign.}
Set \(z_n=s^n G(b^{-n})\) for \(n\ge1\).
Take lower continued fraction convergents \(p/q\) to \(\nu\)
in lowest terms with \(q>2\). There are infinitely many and
\(0<\delta=q\nu-p<1/q\). Put
\[
        A=s^q r^p,\qquad B=A a^\delta=A b^{-q}a^{-p}.
\]
Extend the affine piece of \(G\) starting at \(a^k\) to the
whole line, writing
\begin{subequations}
\begin{equation}\label{eq:knot-affine}
        g_k(x)=P(k)+
        \frac{P(k+1)-P(k)}{a-1}(x/a^k-1).
\end{equation}
When \(k\) increases by \(p\) and \(n\) by \(q\), the constant
and linear parts of \(s^n g_k(b^{-n})\) acquire multipliers
\(A,B\), respectively, if \(r\ne1\). For \(r=1\) the constant
part also receives the summand \(s^{n+q}(1-s)p\).
Thus the second difference with multipliers \(A,B\)
has an extra term \(s^n(1-s)pA(A-B)\) when \(r=1\).
The corrected difference
\begin{equation}\label{eq:defect}
  D_n=z_{n+2q}-(A+B)z_{n+q}+AB z_n
       -\bbone_{\{r=1\}}s^n(1-s)pA(A-B)
\end{equation}
vanishes whenever the three successive knot indices increase
by \(p,p\).

Write \(k=\lfloor n\nu\rfloor,\ x=b^{-n}\).
An extra knot is crossed precisely for
\(\{n\nu\}>1-2\delta\), with braces denoting fractional part.
Irrationality excludes the endpoints. If the crossing occurs
on the second step, we extrapolate from the first two pieces
with increments \(p,p\). If it occurs on the first step, we
extrapolate backwards from the last two pieces.
Writing \(t=\{n\nu\}\), we obtain
\begin{equation}\label{eq:branches}
 D_n=
 \begin{cases}
 s^{n+2q}(g_{k+2p+1}-g_{k+2p})(b^{-n-2q}),
                              &1-2\delta<t<1-\delta,\\
 ABs^n(g_k-g_{k+1})(x),       &1-\delta<t<1 .
 \end{cases}
\end{equation}
For \(1-2\delta<t<1-\delta\) we have \(b^{-n-2q}>a^{k+2p+1}\).
For \(1-\delta<t<1\) we have \(x<a^{k+1}\). By \eqref{eq:knot-affine},
\[
 \begin{gathered}
 g_{l+1}(X)-g_l(X)=c_l(X/a^{l+1}-1),\\
 c_l=
 \begin{cases}
  r^l(r-1)(r-a)/(a-1),&r\ne1,\\
  -(1-s),&r=1 ,
 \end{cases}
 \end{gathered}
\]
Thus all nonzero \(D_n\) have the same sign. There are infinitely
many for each \(q\) by density of the irrational rotation.

Fix \(S\) to consist of \(\infty\) and the primes occurring
in the numerators or denominators of the nonzero numbers among
\[
                 a,\ b,\ r,\ s,\ a-1,\ r-1,\ r-a,\ 1-s .
\]
For either branch in \eqref{eq:branches}, set
\[
 (U,l,X)=
 \begin{cases}
    (s^{n+2q},k+2p,b^{-n-2q}), & 1-2\delta<t<1-\delta,\\
    (ABs^n,k,b^{-n}),           & 1-\delta<t<1 .
 \end{cases}
\]
Up to sign, \(D_n\) is the difference of the positive \(S\)-units
\begin{equation}\label{eq:unit-pair}
       U|c_l|\, X/a^{l+1},\qquad U|c_l|.
\end{equation}
\end{subequations}
Indeed \(A,B\) are monomials in the fixed bases.
Both units are between fixed positive multiples of \(R^{n+2q}\)
since \(|k-n\nu|<1\) and \(|p-q\nu|<1\).
The ratio in \eqref{eq:unit-pair} is \(a^{t+2\delta-1}\)
for \(1-2\delta<t<1-\delta\) and \(a^{t-1}\) for \(1-\delta<t<1\).
It tends uniformly to one as \(q\to\infty\) without attaining one.
In particular \(|D_n|\le C R^{n+2q}\).

\textbf{Step 2. A gap in the exceptional indices.}
Suppose \(Z=\sum_{n\ge1}z_n=s M_*\) is rational, and enlarge
\(S\) to include its primes. Then \(V_q=\sum_{n\ge1}D_n\)
is a nonzero rational \(S\)-integer. Its numerator and denominator
are bounded by \(\exp(C_0 q)\) for a constant \(C_0\).
Indeed summing \eqref{eq:defect} gives
\[
 V_q=(1-A)(1-B)Z-\sum_{n=1}^{2q}z_n
        +(A+B)\sum_{n=1}^q z_n
        -\bbone_{\{r=1\}}spA(A-B).
\]
The displayed finite sums have common denominators dividing
a fixed integer to a power \(O(q)\), by \eqref{eq:knot-affine}.
The same bound applies to the other factors and the real sizes
are at most exponential.

Call \(n\) exceptional if \(D_n\ne0\), equivalently if
\(\{n\nu\}>1-2\delta\). Choose a fixed large integer \(M\)
with \(e^{C_0}R^M<1\). There are \(O_M(1)\) exceptional
indices up to \(2Mq\).
Indeed, for \(0\le j<q\) the points \(\{(n+j)\nu\}\)
are within \(1/q\) on the circle of \(\{n\nu+jp/q\}\).
Since \(\gcd(p,q)=1\), the latter form a translated grid
of mesh \(1/q\). Only a bounded number can be within \(1/q\)
of an arc of length \(2\delta<2/q\).
The exceptional indices and the endpoints divide
\([Mq,2Mq]\) into \(O_M(1)\) gaps. Taking an integer near
the midpoint of a longest gap gives \(N_q\) with no exception
within \(cq\), for a fixed \(c>0\) and large \(q\). Moreover the minimum
distance between any two exceptional indices tends to infinity.
A bounded difference would give a fixed positive multiple of
\(\nu\) arbitrarily close to an integer.

Pass to an infinite subsequence on which the number of exceptional
indices through \(N_q\) is fixed. List the units in \eqref{eq:unit-pair}
as \(x_1,\ldots,x_m\), in increasing order of exceptional index and
larger first within each pair.
For fixed signs \(\epsilon_i\),
\begin{equation}\label{eq:sparse-tail}
     0<\left|V_q-\sum_i\epsilon_i x_i\right|
                           \le C' R^{N_q+cq+2q}.
\end{equation}
Strict positivity follows from the common sign of the remaining
terms. If the list were empty, \eqref{eq:sparse-tail}
would contradict \(|V_q|\ge e^{-C_0 q}\) for large \(q\),
since \(N_q\ge Mq\) and \(e^{C_0}R^M<1\). In particular
\(m\ge2\), as each exceptional index gives two units. Ratios
of units from different indices tend to zero or infinity because
the indices become arbitrarily far apart. Within a pair the ratio
tends to one without attaining it. By \eqref{eq:units} no fixed
nontrivial rational linear relation among \(x_1,\ldots,x_m\)
holds infinitely often.

\textbf{Step 3. Two applications of the Subspace Theorem.}
First use \(m+1\) variables, taking the coordinate forms on
\((V_q,x_1,\ldots,x_m)\) at every finite place
in \(S\). At infinity replace the first coordinate by the form in
\eqref{eq:sparse-tail}. The product in \eqref{eq:subspace} is
at most \(e^{C_0 q} C'R^{N_q+cq+2q}\), since the units cancel
and the finite factors for \(V_q\) are at most its denominator.
All entries have numerators and denominators at most exponential
in \(q\), by the fixed bases and \(N_q\le2Mq\). Clearing the
fixed number of denominators gives height at most \(e^{C_M q}\).
The product is at most \(C'(e^{C_0}R^M)^q\), so
\eqref{eq:subspace} holds for large \(q\) with any sufficiently
small fixed \(\epsilon>0\). A fixed rational relation holds
on an infinite subsequence. It must involve \(V_q\), since
\eqref{eq:units} applies to the units alone by Step~2.

Substituting this relation into \eqref{eq:sparse-tail} gives
a fixed linear form on the units alone, nonzero on the subsequence.
Replace a coordinate with nonzero coefficient by this form at
infinity, keeping all other coordinate forms. The product is
now at most \(C''R^{2cq}\), since each listed unit has size
at least a fixed positive multiple of \(R^{N_q-cq+2q}\).
Again the height is at most \(e^{C_M q}\). Decreasing
\(\epsilon>0\) if necessary so that
\(\epsilon C_M<-2c\log R\), we can apply \eqref{eq:subspace}
in \(m\ge2\) variables. A fixed nontrivial rational linear
relation among the units would then hold infinitely often,
contrary to \eqref{eq:units}.
\end{proof}

\section*{Use of AI}
OpenAI GPT-6.3 Astra, used through Codex, assisted in developing mathematical arguments, checking calculations, drafting and editing the manuscript, and preparing reproducibility materials. The author remains responsible for the mathematical conclusions and the contents of this manuscript.

\end{document}